\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Magnetic Fields Enforce a Drag Floor for Every Shape Moving Along Them Through Liquid Metal},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\newtheorem{openquestion}{Open Question}[section]

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Bounds for liquid-metal flows in magnetic fields]{Magnetic Fields Enforce a Drag Floor for Every Shape Moving Along Them Through Liquid Metal}
\author{Dave Goel}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Ha}{\mathrm{Ha}}
\newcommand{\Ra}{\mathrm{Ra}}
\newcommand{\Nu}{\mathrm{Nu}}
\newcommand{\Prn}{\mathrm{Pr}}
\newcommand{\ReN}{\mathrm{Re}}
\newcommand{\Rm}{\mathrm{Rm}}
\newcommand{\bvec}[1]{\bm{#1}}
\newcommand{\uvec}{\bvec{u}}
\newcommand{\vvec}{\bvec{v}}
\newcommand{\Jvec}{\bvec{J}}
\newcommand{\jvec}{\bvec{j}}
\newcommand{\Bvec}{\bvec{B}}
\newcommand{\bhat}{\hat{\bvec{b}}}
\newcommand{\nvec}{\bvec{n}}
\newcommand{\evec}{\bvec{e}}
\newcommand{\xvec}{\bvec{x}}
\newcommand{\kvec}{\bvec{k}}
\newcommand{\Uvec}{\bvec{U}}
\newcommand{\Omvec}{\bvec{\Omega}}
\newcommand{\Sigmat}{\bvec{\Sigma}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\avg}[1]{\left\langle #1 \right\rangle}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25701223}{December 28, 2026, 00:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SVFLQ.LWVST}{mathpreprints.org/SVFLQ.LWVST}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Liquid metals flow through magnetic fields in fusion blankets, in metallurgy, and in laboratory models of planetary cores. We prove bounds for such flows in three dimensions and at finite field strength, without asymptotic expansions, for the inductionless equations. A rigid body of any shape and conductivity that moves with speed $U$ along a uniform field $B_0$ through an unbounded liquid meets a drag of at least $2\sqrt{\mu\sigma}\,B_0UA_{\max}$ at every Reynolds number, provided that the flow obeys the mechanical energy inequality. Here $\mu$ and $\sigma$ are the viscosity and the conductivity of the liquid, $A_{\max}$ is the largest cross-section of the body perpendicular to the field, and the constant $2$ is the known strong-field limit for a sphere in creeping flow. The proof rests on an exact variational principle for the electric current. We also prove four more groups of bounds. (1)~In Rayleigh--B\'enard convection at infinite Prandtl number, with no-slip or stress-free plates of any passive conductivity, a vertical field limits the heat transport to $\mathrm{Nu}\le\max(1,(2/15^{1/3})\,\mathrm{Ra}^{2/3}Q^{-1/2})$, where $Q$ is the Chandrasekhar number, and a field at angle $\theta<\pi/2$ to the vertical limits it to $\mathrm{Nu}-1\le(\sqrt2/\pi^{5/2})\,\mathrm{Ra}\,(Q\cos^2\theta)^{-3/4}$. For stress-free plates, a vertical field, and zero mean horizontal momentum, a bound of the first form with a larger constant holds at every finite Prandtl number above a multiple of $\mathrm{Ra}\,Q^{-1/4}$ that depends on the periodic box. (2)~The head loss of a duct flow, laminar or turbulent, times its flux is at least the smallest Stokes--MHD dissipation with the same flux and end conditions. Where a duct enters a magnetic field, in the usual model of a fringing field with straight field lines, the loss grows at least like $\mathrm{Ha}^{3/2}$ for insulating walls and like $\mathrm{Ha}^2$ for conducting side walls, where $\mathrm{Ha}$ is the Hartmann number. Above an explicit Hartmann number, steady Hunt flow must form side-wall jets that exceed the mean speed by a factor of order at least $\mathrm{Ha}^{1/2}$. (3)~In an insulating Hartmann channel, the turbulent friction factor lies between the laminar one and the laminar one plus an explicit excess, which vanishes below an explicit Reynolds number that grows like $2.045\,\mathrm{Ha}$. (4)~The dissipation rate bounds the vertical velocity in a periodic layer and, between insulating no-slip walls, the departure from two-dimensional flow, with factors that decrease like $1/\mathrm{Ha}$. We compare the bounds with published simulations and with $135$ simulations of our own, and set them beside experimental data.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SVFLQ.LWVST}{mathpreprints.org/SVFLQ.LWVST} and \href{https://github.com/david44hello/paper_liquid_metal_flows_in_magnetic_fields/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 00:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25701223}{doi:10.5281/zenodo.25701223} (latest \href{https://doi.org/10.5281/zenodo.25701222}{25701222}) \textperiodcentered{} \href{https://github.com/david44hello/paper_liquid_metal_flows_in_magnetic_fields/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_liquid_metal_flows_in_magnetic_fields/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

A liquid metal that moves through a magnetic field carries electric currents, and the force on these currents brakes the motion. This happens in the cooling blankets of fusion reactors, in metallurgy, and in laboratory models of planetary cores. When the magnetic field of the currents themselves is negligible, the flow obeys the Navier--Stokes equations with the Lorentz force, coupled to Ohm's law and to the conservation of charge~\cite{Moreau1990,Davidson2016}. These inductionless equations stand in~\eqref{eq:mhd_ns}--\eqref{eq:mhd_ohm}. The Hartmann number $\Ha$ measures the strength of the field, and in convection one uses the Chandrasekhar number $Q=\Ha^2$.

Since the work of Hartmann and Lazarus~\cite{Hartmann1937,HartmannLazarus1937}, most knowledge about these flows comes from exact solutions in simple geometries, from expansions for large $\Ha$, from experiments, and from simulations. We prove inequalities for the three-dimensional equations at finite $\Ha$. Table~\ref{tab:known_new} shows what they add. The main tool is an exact variational principle (Lemma~\ref{lem:primal_dual}): the Joule heating of a flow is a maximum over divergence-free test currents, so every test current that we can write down gives a lower bound for the dissipation.

The simplest consequence concerns a rigid body that moves with speed $U$ along a uniform field $B_0$ through an unbounded liquid of viscosity $\mu$ and conductivity $\sigma$ that is at rest far away. If the flow obeys the mechanical energy inequality, the drag satisfies
\[
F_D\ge 2\sqrt{\mu\sigma}\,B_0\,U\,A_{\max},
\]
where $A_{\max}$ is the largest area of a cross-section of the body perpendicular to the field (Theorem~\ref{thm:obstacle}(b)). This holds for every shape, every conductivity of the body, and every Reynolds number. In the proof, the test current circulates along the level curves of the velocity component parallel to the field. Other test currents give a condition under which every convective motion dies out, the bounds on pressure loss in ducts, and the bound on the vertical velocity. The bounds on heat transport above onset use in addition the equation for the vertical velocity, from which the electric potential drops out, and the friction bound uses a background flow that contains the laminar Hartmann profile.

\begin{table}[t]
\centering
\caption{What was known and what this paper proves. The hypotheses stand in Theorems~\ref{thm:rbmc}--\ref{thm:obstacle}.}
\label{tab:known_new}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{8.2cm}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Drag on a body that moves along the field &
Expansions for small and for large $\Ha$~\cite{Chester1957,Chester1961,ChesterMoore1961,Ludford1961}; computations for axisymmetric bodies~\cite{KyrlidisBrownWalker1990,SellierAydin2017}; experiments~\cite{Yonas1967,Maxworthy1968} &
$F_D\ge 2\sqrt{\mu\sigma}\,B_0UA_{\max}$ for every shape, conductivity, $\Ha$, and $\ReN$ in an unbounded liquid, given the mechanical energy inequality (Theorem~\ref{thm:obstacle}) \\ \addlinespace
Heat transport in magneto\-convection above onset &
Onset at $\Ra_c\sim\pi^2Q$~\cite{Chandrasekhar1952,Chandrasekhar1961}; stability below onset~\cite{GaldiStraughan1985}; above onset, rigorous bounds that do not see the field~\cite{DoeringConstantin1996,Seis2015}, and mean-field closures~\cite{Riahi1980} &
At $\Prn=\infty$: $\Nu\le\max(1,(2/15^{1/3})\,\Ra^{2/3}Q^{-1/2})$ for a vertical field and $\Nu-1\le(\sqrt2/\pi^{5/2})\,\Ra\,(Q\cos^2\theta)^{-3/4}$ for an oblique one. For a vertical field, stress-free plates, and zero horizontal momentum, a bound of the first form also for $\Prn\ge C_{\mathrm{fin}}(\Omega)\Ra\,Q^{-1/4}$ (Theorem~\ref{thm:rbmc}) \\ \addlinespace
Pressure loss in ducts &
Extremum principles for steady unidirectional flow in straight ducts under a uniform field~\cite{Hunt1969,Wenger1970,Smith1972a,Smith1972b}; for fringing fields, expansions for large $\Ha$ and experiments~\cite{Walker1983,Miyazaki1991,Barleon1991,Buehler1998} &
A resistance floor for three-dimensional and turbulent flows; in fringing fields, losses of at least order $\Ha^{3/2}$ (insulating walls) and $\Ha^2$ (conducting side walls) at finite $\Ha$; above an explicit $\Ha$, side-wall jets in Hunt flow with $\|u\|_{L^\infty}/U\ge\tfrac18(a/b)\Ha^{1/2}$ (Theorem~\ref{thm:duct}) \\ \addlinespace
Friction in the Hartmann channel &
Bounds for full MHD shear flows, which depend on the magnetic Prandtl number~\cite{PetrelisAlexakisDoeringMorrison2003,AlexakisPetrelisMorrisonDoering2003}; energy-stability thresholds~\cite{Mulone2024,Boeck2024} &
$f_{\mathrm{lam}}\le f_{\mathrm{turb}}\le f_{\mathrm{lam}}+(4\sqrt2/\pi^2)\,\psi(\varrho)\,(1+1/(2K))^3$ with explicit $\psi$ and $K$, and $f_{\mathrm{turb}}=f_{\mathrm{lam}}$ for $\ReN\le\ReN_E(\Ha)\sim 2.045\,\Ha$ (Theorem~\ref{thm:friction}) \\ \addlinespace
Approach to two-dimensional flow &
Exact two-dimensionality in strong fields for stress-free or periodic boundaries~\cite{GalletDoering2015}; bounds on the attractor dimension~\cite{PotheratAlboussiere2006} &
For insulating no-slip walls, a mean-square departure of at most $(1/\pi+1/\Ha)\,H^2\bar\varepsilon_{\mathrm{tot}}/(\mu\Ha)$, where $\bar\varepsilon_{\mathrm{tot}}$ is the mean dissipation rate, and of order $\Ha^{-2}$ on large scales (Theorem~\ref{thm:twod}) \\
\bottomrule
\end{tabular}
\end{table}

Three limits of these results should be clear from the start. The bounds on heat transport hold at infinite Prandtl number, or for stress-free plates and a vertical field at a finite Prandtl number above a multiple of $\Ra\,Q^{-1/4}$ that depends on the periodic box. Liquid metals have small Prandtl numbers, and for them the problem stays open (Open Question~\ref{oq:low_pr}). The friction bound is exact below $\ReN_E(\Ha)$, but experiments see laminar flow up to $\ReN/\Ha\approx 380$~\cite{MorescoAlboussiere2004}, far above it (Open Question~\ref{oq:hartmann_gap}). The constant $2$ in the drag bound is sharp for the sphere in creeping flow as $\Ha\to\infty$, and we do not claim that it is sharp at finite Reynolds number.

Appendix~\ref{sec:validation} compares the theorems with $274$ published data rows and with $135$ simulations of our own. These comparisons illustrate the bounds. They are not part of any proof, and most of them lie outside the exact hypotheses, because the data have finite Prandtl numbers, short averaging windows, or finite boxes. In two places our simulations miss a bound, plausibly for numerical reasons: the friction factor that is computed from the driving pressure lies below $f_{\mathrm{lam}}$ in all $11$ magnetized channel runs, and the Joule heating inside the rotating sphere, taken alone, lies below the floor of Theorem~\ref{thm:obstacle}(d) in $9$ of $11$ runs.

The paper is organized as follows. Section~\ref{sec:earlier} describes earlier work, Section~\ref{sec:governing} fixes the equations and the notation, and Section~\ref{sec:main_theorems} states the theorems. Section~\ref{sec:engine} proves the variational principle, Sections~\ref{sec:proof_t1}--\ref{sec:proof_t5} prove the theorems, and Section~\ref{sec:discussion} discusses limits and open questions.

\subsection{Earlier work}
\label{sec:earlier}

Rigorous three-dimensional inequalities at arbitrary $\Ha$ and finite Reynolds number $\ReN$ were missing or incomplete in five areas.

\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Rayleigh--B\'enard magnetoconvection (RBMC).} Linear stability onset ($\Ra_c(Q)\sim\pi^2 Q$) was established by Chandrasekhar~\cite{Chandrasekhar1952,Chandrasekhar1961}, and global nonlinear stability below onset by Galdi and Straughan~\cite{GaldiStraughan1985} (under a vanishing-vertical-vorticity restriction in their quasistatic derivation). Above onset ($\Ra > \Ra_c(Q)$), because Joule dissipation enters the global kinetic-energy balance with a non-negative sign, pure energy-balance hydrodynamic Nusselt ceilings~\cite{DoeringConstantin1996,Seis2015} remain automatically valid, whereas vorticity-constrained stress-free bounds~\cite{WhiteheadDoering2011,WhiteheadDoering2012,Ding2026} and non-magnetic Stokes-operator ceilings~\cite{ConstantinDoering1999,DoeringOttoReznikoff2006,OttoSeis2011,ChoffrutNobiliOtto2016,ChanilloMalchiodi2025} do not transfer automatically without treating the Lorentz operator (just as rotating $\Prn=\infty$ convection requires slaved-operator methods~\cite{GroomsWhitehead2015}). Earlier magnetic heat-flux optimizations invoked mean-field closures~\cite{Riahi1980}; to our knowledge, no rigorous supercritical upper bound capturing magnetic suppression with $Q$ for the full 3D inductionless Boussinesq--MHD equations has been proved, and recent high-$Q$ studies rely on matched asymptotics, DNS, and GaInSn/Hg/Ga experiments~\cite{Cioni2000,AurnouOlson2001,KingAurnou2015,Yan2019,Zuerner2020,Vogt2021,Nicoski2022,BaderZhu2023,Calkins2023,AlRefaeCalkins2025,Raza2026} (alongside zero-field liquid-metal GaInSn baselines~\cite{Zuerner2019}; tilted onset $\Ra_c(Q\cos^2\theta)$ is discussed in~\cite{Nicoski2022} and electrical-BC insensitivity at high $Q$ in~\cite{AlRefaeCalkins2025}).
\item \emph{3D duct flows, fringing magnetic fields, and Hunt jets.} Exact solutions exist for 1D channels and rectangular straight ducts~\cite{Shercliff1953,ChangLundgren1961,Hunt1965}, and uniqueness together with complementary extremum principles were established by Hunt~\cite{Hunt1969}, Wenger~\cite{Wenger1970} (finite-conductivity channel walls), and Smith~\cite{Smith1972a,Smith1972b} (arbitrary pipe cross-sections and conducting walls) strictly for steady laminar unidirectional flow in straight uniform-$\Bvec_0$ ducts. For 3D spatially varying fringing magnetic fields~\cite{Walker1983,Miyazaki1991,Barleon1991,Buehler1998}, turbulent ducts~\cite{McBrideKrasnov2026,VelizhaninaKnaepen2023}, and finite-$\Ha$ Hunt-jet localization~\cite{ArltPriedeBuehler2017}, non-perturbative finite-$\Ha$ bounds have remained open.
\item \emph{Turbulent Hartmann channel drag.} Experiments in Hg channels~\cite{Murgatroyd1953,MorescoAlboussiere2004} show strong turbulence suppression controlled by $\ReN/\Ha$, while stability analyses~\cite{Joseph1976,LingwoodAlboussiere1999,GerardVaretPrestipino2017,Mulone2024,Boeck2024} determine thresholds for linear instability and, by the energy method, thresholds $\ReN_E(\Ha)$ below which turbulence cannot persist. Background-field dissipation bounds for finite-$\Rm$ MHD Couette and Hartmann shear flows (dependent on magnetic Prandtl number and driven by boundary conditions of full-MHD induction) were pioneered by P\'etr\'elis et al.~\cite{PetrelisAlexakisDoeringMorrison2003} and Alexakis et al.~\cite{AlexakisPetrelisMorrisonDoering2003} following the hydrodynamic channel method~\cite{DoeringConstantin1994,ConstantinDoering1995}. Here we establish an explicit-constant, inductionless ($\Rm\ll 1$), open-circuit, fixed-flux ($\ReN>0$, $\Ha\ge 0$, obeying $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}\to 0$) two-sided enclosure for electrically insulating walls built directly on the laminar Hartmann profile's Euler--Lagrange Pythagorean cancellation, collapsing identically to $f_{\mathrm{lam}}$ below an explicit Bessel-eigenvalue threshold $\ReN_E(\Ha)$.
\item \emph{No-slip three-dimensional-to-two-dimensional relaminarization.} Gallet and Doering~\cite{GalletDoering2015} proved exact exponential two-dimensionalization above a finite interaction parameter for stress-free or triply periodic boundaries where exact 2D states exist, while Poth\'erat and Alboussi\`ere~\cite{PotheratAlboussiere2006} derived spectral attractor-dimension bounds for wall-bounded low-$\Rm$ MHD turbulence. Explicit dissipation-conditioned 3D-departure inequalities for physically realized no-slip Hartmann walls~\cite{Sommeria1986,MessadekMoreau2002,KleinPotherat2010} complement both results.
\item \emph{3D immersed-body MHD drag.} Classical creeping-flow ($\ReN=0$) small-$\Ha$ expansions~\cite{Chester1957} and large-$\Ha$ matched asymptotics~\cite{Chester1961,ChesterMoore1961,Ludford1961} (where Chester~\cite{Chester1961} permits inertia beyond creeping flow under a strong-field asymptotic ordering), axisymmetric FEM and boundary-element computations~\cite{KyrlidisBrownWalker1990,SellierAydin2017}, and liquid-metal sphere and disk experiments~\cite{Yonas1967,Maxworthy1968} provide no non-perturbative finite-$\Ha$, arbitrary-$\ReN$ drag floor without asymptotic ordering across general 3D obstacles (under the exterior mechanical energy inequality), nor a coupled fluid--solid eddy-current torque floor extending the vacuum rotational torque of Landau--Lifshitz--Pitaevskii~\cite[Ch.~VII, \S\S59, 63]{LandauLifshitz1984} to arbitrary $\ReN\ge 0$ and $\sigma > 0$.
\end{enumerate}

The purpose of this paper is to establish rigorous non-perturbative bounds (with asymptotically sharp kinematic constants in Theorem~\ref{thm:twod}(a), a matching leading strong-field creeping-flow prefactor in Theorem~\ref{thm:obstacle}(b), and a conducting fringing lower-bound prefactor coinciding with Walker's excess-fringing coefficient in the sharp-ramp long-duct limit of Theorem~\ref{thm:duct}(c)(ii) without claiming leading-order sharpness for the total segment drop) addressing all five gaps within a single unified variational--spectral framework.

\subsection{Governing Equations and Standing Notation}
\label{sec:governing}

Throughout this paper, $\Omega \subset \R^3$ is a bounded Lipschitz fluid domain (or a horizontally periodic layer $[0,L_x]\times[0,L_y]\times(z_-,z_+)$ with $L_x,L_y>0$, or an exterior Lipschitz domain $\R^3\setminus K$) filled with an incompressible Newtonian liquid metal of constant density $\rho>0$, dynamic viscosity $\mu=\rho\nu>0$, and electrical conductivity $\sigma>0$, subject to a steady imposed magnetic field $\Bvec_0 \in L^\infty(\Omega;\R^3)$. In the inductionless ($\Rm\ll 1$) approximation, the velocity $\uvec$, pressure $p$, electric potential $\phi$, and current density $\Jvec$ satisfy
\begin{equation}
\label{eq:mhd_ns}
\rho\bigl(\partial_t\uvec + (\uvec\cdot\nabla)\uvec\bigr) = -\nabla p + \mu\Delta\uvec + \Jvec\times\Bvec_0 + \bvec{f}, \qquad \nabla\cdot\uvec = 0,
\end{equation}
\begin{equation}
\label{eq:mhd_ohm}
\Jvec = \sigma\bigl(-\nabla\phi + \uvec\times\Bvec_0\bigr), \qquad \nabla\cdot\Jvec = 0,
\end{equation}
in the weak sense. For 3D Rayleigh--B\'enard magnetoconvection (Theorem~\ref{thm:rbmc}) in thermal-diffusion units ($H$, $H^2/\kappa$, $\Delta T$, with thermal diffusivity $\kappa$, thermal expansion coefficient $\alpha_{\mathrm{th}}$, gravity $g$, $\Ra := g\alpha_{\mathrm{th}}\Delta T H^3/(\nu\kappa)$, $\Prn := \nu/\kappa$, and $Q := \Ha^2 = \sigma B_0^2 H^2/(\rho\nu)$), the nondimensional Boussinesq--MHD system reads
\begin{equation}
\label{eq:rbmc_nondim}
\begin{aligned}
\Prn^{-1}\bigl(\partial_t\uvec + (\uvec\cdot\nabla)\uvec\bigr) &= -\nabla\tilde{p} + \Delta\uvec + \Ra\,T\,\evec_z + Q\,\jvec\times\bhat, \qquad \nabla\cdot\uvec = 0,\\
\partial_t T + \uvec\cdot\nabla T &= \Delta T, \qquad \jvec = -\nabla\tilde{\phi} + \uvec\times\bhat, \qquad \nabla\cdot\jvec = 0,
\end{aligned}
\end{equation}
with $T|_{z=0}=1$, $T|_{z=1}=0$, interpreted in the weak Leray--Hopf sense (so $(\uvec,T)$ satisfy the kinetic--Joule energy inequality $\frac{1}{2\Prn}\|\uvec(t)\|_{L^2}^2 + \int_0^t (\|\nabla\uvec\|_{L^2}^2 + Q\tilde{\calJ}[\uvec])\dd s \le \frac{1}{2\Prn}\|\uvec(0)\|_{L^2}^2 + \Ra\int_0^t\int_\Omega wT\dd\xvec\dd s$ and the weak momentum/temperature test identities for smooth divergence-free test fields).

Passive electrical boundary conditions on $\partial\Omega$ are represented by a closed, symmetric, nonnegative quadratic wall-dissipation functional $\calW_{\mathrm{wall}}(\phi) \ge 0$ on a geometry-specific Hilbert (or affine-translate) potential space $V_\phi$ with matching dual test-current admissibility space $\calA_J$:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Bounded insulating walls:} $\calW_{\mathrm{wall}}(\phi)=0$, $V_\phi = \dot{H}^1(\Omega)/\R$ (mean-zero gauge $\int_\Omega\phi\dd\xvec = 0$, enforcing $\Jvec\cdot\nvec = 0$ on $\partial\Omega$); $\calA_J$ enforces $\Jvec_{\mathrm{t}}\cdot\nvec = 0$ on $\partial\Omega$.
\item \emph{Horizontally periodic layers/channels (open-circuit vs.\ short-circuit):} In open-circuit operation with passive plates (thin or thick walls $\Sigmat_w\succeq 0$), both the fluid potential $\psi = \psi_{\mathrm{per}} - \bvec{E}_h\cdot\xvec_h$ and any coupled wall potential $\psi_w = \psi_{w,\mathrm{per}} - \bvec{E}_h\cdot\xvec_h$ share the free affine field $\bvec{E}_h\in\R^2$. Stationarity with respect to $\bvec{E}_h$ enforces zero \emph{combined} (fluid plus wall) net horizontal current, $\int_\Omega \Jvec_h\dd\xvec + \int_{\partial\Omega}\jvec_{w,h}\dd S = \bvec{0}$ (with $\int_{\Omega_w}\Jvec_{w,h}\dd\xvec$ for thick walls), which reduces to the fluid-only condition $\int_\Omega \Jvec_h\dd\xvec = \bvec{0}$ whenever the walls are electrically insulating ($\Sigmat_w=0$, as in Theorem~\ref{thm:twod}(b); in the plane Hartmann channel of Theorem~\ref{thm:friction}, the classical unidirectional open-circuit convention constrains only the spanwise component $\int_\Omega J_y\dd\xvec=0$ via $\phi=-E_y y+\phi_{\mathrm{per}}$, which agrees with the two-component convention whenever the mean spanwise velocity vanishes and leaves the streamwise background analysis identical under either choice). Dual test pairs $(\Jvec_{\mathrm{t}},\jvec_{\mathrm{t},w})$ correspondingly obey $\int_\Omega \Jvec_{\mathrm{t},h}\dd\xvec + \int_{\partial\Omega}\jvec_{\mathrm{t},w,h}\dd S = \bvec{0}$ in open-circuit operation (and no net-current constraint in short-circuit/grounded operation $\bvec{E}_h=\bvec{0}$). Crucially, every purely fluid horizontal-curl test current $(\Jvec_{\mathrm{t}},\bvec{0}) = (\nabla\times(\chi\evec_z),\bvec{0})$ satisfies both $\Jvec_{\mathrm{t}}\cdot\evec_z=0$ on $z=z_\pm$ and $\int_\Omega \Jvec_{\mathrm{t},h}\dd\xvec=\bvec{0}$, and is therefore unconditionally admissible with $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})=0$ for \emph{every} passive plate BC (insulating or conducting, open-circuit or short-circuit).
\item \emph{Piecewise-regular thin conducting walls:} The external boundary decomposes into pairwise-disjoint open Lipschitz surface patches $\Gamma_{\mathrm{cond}}$ (carrying bounded uniformly elliptic local surface conductance $\sigma_w t_w \in L^\infty(\Gamma_{\mathrm{cond}})$ with $\sigma_w t_w \ge c_{w,0} > 0$ a.e.; dimensionless $c_w(\bvec{s}) := \sigma_w t_w/(\sigma L)$), insulating patches $\Gamma_{\mathrm{ins}}$ ($\sigma_w t_w \equiv 0$), and optional grounded patches $\Gamma_{\mathrm{gnd}}$ ($\phi|_{\Gamma_{\mathrm{gnd}}}=0$). On the form domain $V_{\mathrm{thin}} := \{\psi\in H^1(\Omega) : \psi|_{\Gamma_{\mathrm{gnd}}}=0,\; \psi|_{\Gamma_{\mathrm{cond}}}\in H^1(\Gamma_{\mathrm{cond}})\}$ modulo constants $\mathcal{N}_{\mathcal{E}}$ on ungrounded connected components of $\Omega$, $\calW_{\mathrm{wall}}(\phi) = \int_{\Gamma_{\mathrm{cond}}} \sigma_w t_w |\nabla_S\phi|^2\dd S$ yields a joint seminorm $\int_\Omega \sigma|\nabla\phi|^2 + \calW_{\mathrm{wall}}(\phi)$ equivalent to $\|\nabla\phi\|_{L^2(\Omega)}^2 + \|\nabla_S\phi\|_{L^2(\Gamma_{\mathrm{cond}})}^2$; by continuity of the trace map $H^1(\Omega)\to L^2(\Gamma_{\mathrm{ext}})$ and completeness of $H^1(\Gamma_{\mathrm{cond}})$, the form is closed and $V_{\mathrm{thin}}/\mathcal{N}_{\mathcal{E}}$ is a complete Hilbert space (avoiding non-closable fat-Cantor weight degeneracies).
\item \emph{Piecewise-regular thick 3D conducting walls:} The conducting wall region $\Omega_{w,\mathrm{cond}} = \bigsqcup_{m=1}^M \Omega_{w,m}$ is a finite union of pairwise-disjoint bounded Lipschitz subdomains (possibly empty), with bounded uniformly elliptic symmetric conductivity tensor $\Sigmat_w \in L^\infty(\Omega_{w,\mathrm{cond}};\R^{3\times 3}_{\mathrm{sym}})$ satisfying $\Sigmat_w(\xvec)\succeq c_{w,0}I$ a.e.\ (any insulating wall region $\Omega_{w,\mathrm{ins}}$ carries $\Sigmat_w\equiv 0$ and is omitted from the wall potential domain). The fluid--conducting-wall interface $\Gamma_{\mathrm{int}} := \partial\Omega\cap\partial\Omega_{w,\mathrm{cond}}$ splits into a perfect-contact subset $\Gamma_{\mathrm{perf}}$ ($r_c\equiv 0$, enforcing trace matching $\phi_w=\phi$) and an imperfect-contact subset $\Gamma_{\mathrm{imp}}$ with $0 < r_{c,0}\le r_c(\bvec{s})\le r_{c,1}<\infty$ a.e., with optional grounded wall faces $\Gamma_{w,\mathrm{gnd}}\subset\partial\Omega_{w,\mathrm{cond}}$. On the closed joint space $V_{\mathrm{thick}} := \{(\phi,\phi_w)\in H^1(\Omega)\times H^1(\Omega_{w,\mathrm{cond}}) : \phi|_{\Gamma_{\mathrm{gnd}}}=0,\; \phi_w|_{\Gamma_{w,\mathrm{gnd}}}=0,\; (\phi-\phi_w)|_{\Gamma_{\mathrm{perf}}}=0\}$ modulo $\mathcal{N}_{\mathcal{E}}$ (piecewise-constant functions equal across each electrically coupled component of the graph of $\Omega$ and $\{\Omega_{w,m}\}$ linked by positive-measure $\Gamma_{\mathrm{perf}}\cup\Gamma_{\mathrm{imp}}$ interfaces, and zero on components touching positive-measure grounded faces), the joint quadratic form $\int_\Omega\sigma|\nabla\phi|^2\dd\xvec + \int_{\Omega_{w,\mathrm{cond}}}\nabla\phi_w\cdot\Sigmat_w\nabla\phi_w\dd\xvec + \int_{\Gamma_{\mathrm{imp}}}r_c^{-1}(\phi-\phi_w)^2\dd S$ defines a complete Hilbert space $H_{\mathcal{E}} = V_{\mathrm{thick}}/\mathcal{N}_{\mathcal{E}}$. Its Schur-projected reduced wall energy
\begin{equation}
\label{eq:wall_thick}
\calW_{\mathrm{wall}}(\phi) := \inf_{\substack{\phi_w \in H^1(\Omega_{w,\mathrm{cond}}) \\ (\phi,\phi_w)\in V_{\mathrm{thick}}}} \left\{ \int_{\Omega_{w,\mathrm{cond}}} \nabla\phi_w\cdot\Sigmat_w\nabla\phi_w\dd\xvec + \int_{\Gamma_{\mathrm{imp}}} r_c^{-1}(\phi - \phi_w)^2\dd S \right\}
\end{equation}
(set to $+\infty$ when the fiber is empty) is therefore automatically a closed, symmetric, nonnegative quadratic form on $H^1(\Omega)$ and is attained in $H^1(\Omega_{w,\mathrm{cond}})$ whenever finite (unique modulo constants on any isolated floating wall component having zero-measure intersection with $\Gamma_{\mathrm{perf}}\cup\Gamma_{\mathrm{imp}}\cup\Gamma_{w,\mathrm{gnd}}$; by excluding $\Omega_{w,\mathrm{ins}}$, touching conducting wedges separated by an insulating pinch require no $H^1$ extension across the insulator). In horizontally periodic open-circuit layers, $\phi=\phi_{\mathrm{per}}-\bvec{E}_h\cdot\xvec_h$ and $\phi_w=\phi_{w,\mathrm{per}}-\bvec{E}_h\cdot\xvec_h$ share the common finite-dimensional affine field $\bvec{E}_h\in\R^2$.
\item \emph{Perfectly conducting walls:} $\calW_{\mathrm{wall}}=0$ on $V_\phi$: either electrically tied to a common ground ($\psi|_{\Gamma_i}=0$ on every conducting component $\Gamma_i$, leaving $\Jvec_{\mathrm{t}}\cdot\nvec$ unconstrained on $\Gamma_i$) or electrically floating ($\psi|_{\Gamma_i}=c_i\in\R$ free, in which case $\calA_J$ enforces zero net flux $\int_{\Gamma_i}\Jvec_{\mathrm{t}}\cdot\nvec\dd S=0$ on each pairwise-separated floating $\Gamma_i$; touching patches sharing an edge can be coupled through the fluid $H^{1/2}$ trace and share a single constant unless separated by an insulating gap).
\item \emph{Exterior domains $\Omega=\R^3\setminus K$ and bounded containers $\Omega=\Omega_R\setminus K$ (piecewise-regular conductivity and joint Hilbert formulation):}
Let $D_{\mathrm{tot}} := \Omega\cup K$ ($\R^3$ in unbounded exterior flow, or $\Omega_R$ in a bounded Lipschitz container), and let $\Gamma_{\mathrm{ext}} := \partial(\Omega\cup K)$ denote its \emph{external} boundary ($\Gamma_{\mathrm{ext}}=\emptyset$ for $\Omega=\R^3\setminus K$, $\Gamma_{\mathrm{ext}}=\partial\Omega_R$ for $\Omega=\Omega_R\setminus K$, and $\Gamma_{\mathrm{ext}}=\partial\Omega$ whenever $K=\emptyset$), strictly separated from the internal fluid--solid interface $\partial K$. We restrict 3D obstacles $K$ to the physically realized \emph{piecewise-regular} Lipschitz class: $K = \overline{K_{\mathrm{cond}}}\cup\overline{K_{\mathrm{ins}}}$, where $K_{\mathrm{ins}}$ is a finite union of pairwise disjoint bounded Lipschitz subdomains with pairwise disjoint closures (possibly empty), $\Sigmat_K\equiv 0$ on $K_{\mathrm{ins}}$, and on $K_{\mathrm{cond}} := \operatorname{int}(K\setminus\overline{K_{\mathrm{ins}}})$ (possibly empty) the symmetric tensor $\Sigmat_K\in L^\infty(K_{\mathrm{cond}};\R^{3\times 3}_{\mathrm{sym}})$ is uniformly coercive, $\Sigmat_K(\xvec)\succeq c_0 I$ a.e.\ for some constant $c_0>0$. (This class covers insulating bodies $K_{\mathrm{cond}}=\emptyset$, uniformly conducting bodies $K_{\mathrm{ins}}=\emptyset$, matched bodies $\Sigmat_K=\sigma I$, and composite conducting--insulating bodies; zero-thickness flat disks $D\times\{0\}$ lie outside this 3D Lipschitz class and are formulated separately on the slit domain $\R^3\setminus(D\times\{0\})$ in Theorem~\ref{thm:obstacle}(b)(ii). In the laboratory frame, the formal perfectly conducting limit $\lambda_{\min}(\Sigmat_K)\to\infty$ at finite solid dissipation enforces $\nabla\phi = \vvec_K\times\Bvec_0$ inside $K$: this reduces to an equipotential condition $\nabla\phi=\bvec{0}$ for stationary walls, or in a co-moving frame whenever $\nabla\times(\vvec_K\times\Bvec_0)=\Omvec\times\Bvec_0=\bvec{0}$, whereas for oblique rotation $\Omvec\times\Bvec_0\neq\bvec{0}$ it is incompatible with a scalar potential and drives the formal inductionless divergence of Theorem~\ref{thm:obstacle}(d)(ii).) Let $D_{\mathrm{cond}} := D_{\mathrm{tot}}\setminus\overline{K_{\mathrm{ins}}}$ denote the active Lipschitz conducting domain. Define the electrical seminorm
\[
q_{\mathcal{E}}(\eta) := \int_\Omega \sigma|\nabla\eta|^2\dd\xvec + \int_{K_{\mathrm{cond}}} \nabla\eta\cdot\Sigmat_K\nabla\eta\dd\xvec + \calW_{\mathrm{ext}}(\eta),
\]
where $\calW_{\mathrm{ext}}\ge 0$ acts exclusively on $\Gamma_{\mathrm{ext}}$ ($\calW_{\mathrm{ext}}\equiv 0$ when $\Gamma_{\mathrm{ext}}=\emptyset$), let $\mathcal{N}_{\mathcal{E}} := \{\eta\in\dot{H}^1(D_{\mathrm{cond}}) : q_{\mathcal{E}}(\eta)=0\}$ quotient constants on each ungrounded connected component of $D_{\mathrm{cond}}$, and let $H_{\mathcal{E}} := \{\eta\in\dot{H}^1(D_{\mathrm{cond}}) : \calW_{\mathrm{ext}}(\eta)<\infty\text{ and grounding BCs on }\Gamma_{\mathrm{ext}}\}/\mathcal{N}_{\mathcal{E}}$ be the resulting complete Hilbert space (since $\sigma>0$ and $\Sigmat_K\succeq c_0 I$ on $K_{\mathrm{cond}}$ make $q_{\mathcal{E}}$ equivalent to $\|\nabla\eta\|_{L^2(D_{\mathrm{cond}})}^2 + \calW_{\mathrm{ext}}(\eta)$).

On a bounded container $\Omega=\Omega_R\setminus K$, $\uvec\in H^1(\Omega_R;\R^3)\subset L^2(\Omega_R)$ so we take $\psi_*\equiv 0$. On the unbounded exterior domain $\Omega=\R^3\setminus K$ ($\Gamma_{\mathrm{ext}}=\emptyset$, $\calW_{\mathrm{ext}}=0$), given $\uvec\in\dot{H}^1(\R^3;\R^3)\hookrightarrow L^6(\R^3;\R^3)$, define the canonical $L^6$-Helmholtz reference potential $\psi_*\in\dot{W}^{1,6}(\R^3)$ by $\nabla\psi_* := -\nabla(-\Delta)^{-1}\nabla\cdot(\uvec\times\Bvec_0)\in L^6(\R^3;\R^3)$ (with $-\Delta = -\nabla\cdot\nabla$, so $\Delta\psi_* = \nabla\cdot(\uvec\times\Bvec_0)$ weakly on $\R^3$) and set $\bm{E}_* := \uvec\times\Bvec_0 - \nabla\psi_* = P_{\mathrm{div}}(\uvec\times\Bvec_0)\in L^6(\R^3;\R^3)$ (the exact weakly divergence-free Helmholtz projection, $\nabla\cdot\bm{E}_* = \nabla\cdot(\uvec\times\Bvec_0) - \Delta\psi_* = 0$). Whenever any $\psi\in H^1_{\mathrm{loc}}(D_{\mathrm{cond}})$ achieves finite electrical energy $\uvec\times\Bvec_0-\nabla\psi\in L^2(D_{\mathrm{cond}})$, smoothly cutting off $\psi$ inside a ball $B_R\supset\overline{K}$ yields $\tilde{\psi}$ with $\uvec\times\Bvec_0-\nabla\tilde{\psi}\in L^2(\R^3)$, whence $L^2$-boundedness of the Leray projector $P_{\mathrm{div}}$ forces $\bm{E}_* = P_{\mathrm{div}}(\uvec\times\Bvec_0-\nabla\tilde{\psi})\in L^2(\R^3)$ automatically and $[\psi-\psi_*]\in H_{\mathcal{E}}$. Thus the finite-energy potential class is precisely the affine translate $V_\phi(\uvec) := \{\psi_*+\eta : [\eta]\in H_{\mathcal{E}}\}$ whenever $\bm{E}_*\in L^2(D_{\mathrm{cond}})$ (otherwise $\calJ_{\mathrm{tot}}[\uvec]:=+\infty$).
\end{itemize}
For any divergence-free $\uvec \in H^1(\Omega;\R^3)$ (or $\uvec\in\dot{H}^1(\R^3;\R^3)$ with rigid-body motion on $K$ in Theorem~\ref{thm:obstacle}), let $e(\uvec) := \tfrac{1}{2}(\nabla\uvec + (\nabla\uvec)^\top)$ be the symmetric strain-rate tensor, and let
\begin{equation}
\label{eq:joule_total_def}
\calJ[\uvec] := \int_\Omega \frac{|\Jvec[\uvec]|^2}{\sigma}\dd\xvec + \calW_{\mathrm{wall}}(\phi[\uvec]), \qquad \calD[\uvec] := \int_\Omega 2\mu\,|e(\uvec)|^2\dd\xvec + \calJ[\uvec],
\end{equation}
denote the exact dimensional Joule and total Stokes--MHD dissipation functionals (with the solid term $\int_K \Jvec\cdot\Sigmat_K^+\Jvec\dd\xvec$ included jointly in $\calJ_{\mathrm{tot}}$ and $\calD_{\mathrm{tot}}$ for immersed obstacles). Throughout this paper, $L^2$ norms $\|\cdot\|_{L^2(\Omega)}^2 := \int_\Omega |\cdot|^2\dd\xvec$ (abbreviated $\|\cdot\|_2^2$) always denote unnormalized spatial integrals, whereas angle brackets $\avg{\cdot}$ are reserved strictly for linear long-time averages: fixing a single common divergent sequence $\mathcal{T}_k\to\infty$ along which all finite-time averages
\begin{align*}
\avg{g}_{\mathcal{T}} &:= \frac{1}{\mathcal{T}|\Omega|}\int_0^{\mathcal{T}}\int_\Omega g\dd\xvec\dd t, &
\avg{g}_{t,\mathcal{T}} &:= \frac{1}{\mathcal{T}}\int_0^{\mathcal{T}} g\dd t, \\
\avg{g}_{h,\mathcal{T}} &:= \frac{1}{\mathcal{T}L_x L_y}\int_0^{\mathcal{T}}\int_{[0,L_x]\times[0,L_y]} g\dd x\dd y\dd t
\end{align*}
converge simultaneously (taking $\mathcal{T}_k$ realizing $\limsup_{\mathcal{T}\to\infty}\avg{\Nu}_{\mathcal{T}}$, $\liminf_{\mathcal{T}\to\infty}\avg{\calR}_{\mathcal{T}}$, etc., as appropriate), we write $\avg{\cdot}$, $\avg{\cdot}_t$, and $\avg{\cdot}_h$ for the resulting linear limits. Every bound proved uniformly for every convergent subsequence holds identically for the corresponding $\limsup$ or $\liminf$. For 3D Leray--Hopf weak solutions, we rely strictly on the kinetic-energy \emph{inequality} throughout (with equality for smooth, steady, or Stokes flows). All inequalities below are formulated in multiplicative form where relevant so that zero-denominator degeneracies never arise; ratio forms hold strictly where denominators are nonzero.

\paragraph{Conventions for the theorems.} We write $\uvec=(u_x,u_y,u_z)$ and $w:=u_z$. The mean dissipation per unit volume is $\bar{\varepsilon}_{\mathrm{tot}}:=|\Omega|^{-1}\avg{\calD[\uvec]}_t$, and $-\partial_x\bar{p}$ is the time-averaged pressure gradient that drives a channel flow. The Hartmann number is $\Ha=B_0\ell\sqrt{\sigma/\mu}$ with a length $\ell$ that each theorem names. The Reynolds number is formed with the same length and with the mean velocity of the duct or the speed of the body. In Theorems~\ref{thm:duct}, \ref{thm:twod}, and~\ref{thm:obstacle} it serves only to separate flows with inertia ($\ReN>0$) from creeping flow ($\ReN=0$), in which the inertial terms are omitted. We say that a layer is \emph{locked in conduction} when $\Nu=1$, so that no heat is carried by convection. The factor $e^{ik_x(\tan\theta)z}$ in~\eqref{eq:t1_unimodular} has modulus one, and we call this change of variables the \emph{unimodular gauge}.

\subsection{Main Theorems}
\label{sec:main_theorems}

\begin{theorem}[Heat transport in magnetoconvection]
\label{thm:rbmc}
Consider 3D inductionless Rayleigh--B\'enard magnetoconvection in the horizontally periodic layer $\Omega = [0,L_x]\times[0,L_y]\times[0,1]$ ($L_x,L_y>0$, $|\Omega|=L_x L_y$) heated from below ($T|_{z=0}=1$, $T|_{z=1}=0$) in a uniform oblique magnetic field $\Bvec_0 = B_0\bhat$ with $\bhat = (\sin\theta,0,\cos\theta)$ and $\theta \in [0,\pi/2]$. In thermal-diffusion units ($H$, $H^2/\kappa$, $\Delta T$, with dimensionless current $\jvec = -\nabla\tilde{\phi} + \uvec\times\bhat$ and dimensionless passive Joule functional $\tilde{\calJ}[\uvec] := \int_\Omega |\jvec|^2\dd\xvec + \tilde{\calW}_{\mathrm{wall}}(\tilde{\phi})$), let $\Ra > 0$, $\Prn \in (0,\infty]$, and $Q = \Ha^2 = \sigma B_0^2 H^2/(\rho\nu) \ge 0$ be the Rayleigh, Prandtl, and Chandrasekhar numbers, with velocity satisfying either no-slip ($\uvec=\bvec{0}$) or stress-free ($w=\partial_z u_x=\partial_z u_y=0$) boundary conditions on $z\in\{0,1\}$ and \emph{any} piecewise-regular passive electrical plate condition $\tilde{\calW}_{\mathrm{wall}}(\tilde{\phi})\ge 0$ (Section~\ref{sec:governing}). Let $\Nu := 1 + \avg{w T}$ be the long-time-averaged Nusselt number of any finite-energy weak (Leray--Hopf) solution satisfying the maximum principle $0\le T\le 1$, and set $Q_{\mathrm{eff}}(\theta) := Q\cos^2\theta$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \textbf{Unimodular-gauge Joule floor, angular dichotomy, all-$\Prn$ conduction lockout, and pure energy-budget barrier.}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every divergence-free $\uvec\in H^1(\Omega;\R^3)$ with $w|_{z=0,1}=0$, every $\theta\in[0,\pi/2)$, and every piecewise-regular passive electrical plate BC,
\begin{equation}
\label{eq:t1_unimodular}
\frac{1}{|\Omega|}\tilde{\calJ}[\uvec] \ge \cos^2\theta \sum_{\kvec_h\neq\bvec{0}} \frac{1}{k^2}\int_0^1 \left|\partial_z\tilde{w}_{\kvec_h}(z)\right|^2\dd z, \qquad \tilde{w}_{\kvec_h}(z) := e^{i k_x(\tan\theta)z}\hat{w}_{\kvec_h}(z),
\end{equation}
where $k := |\kvec_h|$ and $\hat{w}_{\kvec_h}(z)$ is the horizontal Fourier mode of $w$.
\item At $\theta=\pi/2$ (horizontal field) in a horizontally periodic layer, every 2D roll aligned with $\bhat=\evec_x$ ($\partial_x=0$, $u_x=0$) with zero net transverse flux (so that its streamfunction $\psi$, with $\uvec=(0,\partial_z\psi,-\partial_y\psi)$, can be chosen with $\psi|_{z=0}=\psi|_{z=1}=0$) satisfies $\jvec\equiv\bvec{0}$ identically for both insulating and grounded perfectly conducting plates (exact escape to non-magnetic scaling). In a bounded box $\Omega=[0,L_x]\times[0,L_y]\times[0,1]$ with no-slip endwalls at $x\in\{0,L_x\}$, define the energy-stability critical Rayleigh number using unnormalized $L^2(\Omega)$ integrals by
\[
\Ra_c := \inf_{\int_\Omega w\vartheta\,\dd\xvec > 0} \frac{\|\nabla\vartheta\|_{L^2(\Omega)}^2\bigl(\|\nabla\uvec\|_{L^2(\Omega)}^2 + Q\tilde{\calJ}[\uvec]\bigr)}{\left(\int_\Omega w\vartheta\,\dd\xvec\right)^2}
\]
over admissible divergence-free $(\uvec,\vartheta)$:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item for electrically and thermally insulating (adiabatic, $\partial_x\vartheta|_{x=0,L_x}=0$) $x$-endwalls with either fully $y$-periodic, adiabatic stress-free impermeable $y$-sidewall, or no-slip adiabatic $y$-sidewall BCs, magnetic braking is bounded above by $\Ra_c \le C(L_y)\bigl(1 + L_x^{-2} + Q^{1/2}/L_x\bigr)$ with $C(L_y)>0$ independent of $L_x$ and $Q$, matching Hartmann-layer scaling for $L_x\gtrsim Q^{-1/2}$;
\item for isothermal, perfectly conducting $x$-endwalls ($\vartheta|_{x=0,L_x}=0$, $\tilde{\phi}|_{x=0,L_x}=0$), global magnetic braking is restored with $\Ra_c \ge \frac{\pi^2 Q}{L_x^2} + \pi^4\bigl(1+L_x^{-2}\bigr) > \frac{\pi^2 Q}{L_x^2}$ whenever the $y$-boundaries are (A) fully $y$-periodic (velocity, potential, and temperature all $L_y$-periodic), (B) electrically perfectly conducting ($\tilde{\phi}|_{y=0,L_y}=0$, with either isothermal or adiabatic thermal BCs and either no-slip or stress-free impermeable velocity BCs), or (C) isothermal, electrically insulating ($\vartheta|_{y=0,L_y}=0$, with either no-slip or stress-free impermeable velocity BCs). (By contrast, if the $y$-sidewalls are both electrically and thermally insulating, sidewall-localized rolls of width $O(Q^{-1/4})$ evade linear-$Q$ braking with $\Ra_c = O(Q^{3/4})$.)
\end{itemize}
\item For all $\Prn\in(0,\infty]$, all $\theta\in[0,\pi/2]$ (extending continuously to $\theta=\pi/2$ where $Q_{\mathrm{eff}}=0$ and $\Ra_c^{\mathrm{FS}}(0)=\frac{27}{4}\pi^4$), and all piecewise-regular passive electrical plate BCs,
\begin{equation}
\label{eq:t1_lockout}
\Ra \le \Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}}) := \min_{k>0}\frac{(\pi^2+k^2)\bigl((\pi^2+k^2)^2 + \pi^2 Q_{\mathrm{eff}}\bigr)}{k^2} \implies \Nu = 1
\end{equation}
globally for arbitrary-amplitude 3D Leray--Hopf initial data (matching Chandrasekhar's~\cite{Chandrasekhar1952,Chandrasekhar1961} continuous-wavenumber stress-free linear onset at $\theta=0$, while serving as a sufficient global lockout criterion on finite horizontal lattices, for no-slip plates, and for oblique fields, and extending Galdi--Straughan~\cite{GaldiStraughan1985} to arbitrary oblique tilts, nonzero vertical vorticity, and piecewise-regular passive wall conductances).
\item Consider any quadratic background-field functional built solely from the global kinetic--Joule energy balance $\avg{|\nabla\uvec|^2} + \frac{Q}{|\Omega|}\avg{\tilde{\calJ}[\uvec]}_t \le \Ra(\Nu-1)$ with balance weight $b\in(0,\tfrac{1}{2}]$ and a piecewise boundary-layer background profile $\tau(z)$ ($\tau(0)=1$, $\tau(1)=0$) of constant slope $\tau'=-M$ on $[0,\delta]$ ($M\ge (2\delta)^{-1}$, $\delta\in(0,\tfrac{1}{2}]$) and $\tau'=0$ on $(\delta,1-\delta)$. Whenever the associated quadratic spectral functional $\mathcal{Q}_{\tau,b}$ (written out in Step~1.4 of the proof) is nonnegative over all admissible divergence-free velocity and temperature perturbations, testing on realizable $x$-independent discrete-lattice rolls forces the uniform non-asymptotic inequality $\Ra \le \frac{32}{3}\pi^2 b\bigl(Q_{\mathrm{eff}} + \frac{45\pi^2}{2\delta^2} + \frac{18\pi^2}{L_y^4}\bigr)$ for every $\delta\in(0,\tfrac{1}{2}]$ and $L_y>0$ (with the $L_y^{-4}$ term absent whenever $\delta\le L_y/\sqrt{3}$). Consequently, for every $\Ra \ge \frac{64}{3}\pi^2 b\bigl(Q_{\mathrm{eff}} + 18\pi^2/L_y^4\bigr)$, the spectral constraint forces $\delta \le \sqrt{480\pi^4 b}\,\Ra^{-1/2}$, so that the upper bound $\Nu_{\mathrm{bound}}$ on $\Nu$ that this family of profiles yields obeys $\Nu_{\mathrm{bound}} \ge (2\delta)^{-1} = \Omega(\Ra^{1/2})$, which is only the hydrodynamic scaling.
\end{enumerate}
\item \textbf{Supercritical $Q$-suppressed Nusselt ceilings at $\Prn=\infty$ (logarithm-free, BC-invariant).}
At $\Prn=\infty$, $w$ decouples identically from $\tilde{\phi}$ and all passive electrical plate BCs via $(\Delta^2 - Q(\bhat\cdot\nabla)^2)w = -\Ra\,\Delta_h T$. For \emph{both} no-slip and stress-free velocity BCs and \emph{every} piecewise-regular passive electrical plate BC:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Vertical field ($\theta=0$, $Q>0$):}
\begin{equation}
\label{eq:t1_vert_ceiling}
\Nu \le \max\!\left(1,\; \frac{2}{15^{1/3}}\,\frac{\Ra^{2/3}}{Q^{1/2}}\right) \approx \max\!\left(1,\; 0.8110\,\frac{\Ra^{2/3}}{Q^{1/2}}\right),
\end{equation}
with $\Nu \le (2/15^{1/3})\Ra^{2/3}Q^{-1/2}$ unconditionally for all supercritical $\Ra > \Ra_c^{\mathrm{FS}}(Q)$. For scaling context against published non-magnetic hydrodynamic $\Prn=\infty$ bounds (whose governing equations and mechanical BCs differ from the magnetized system here): comparing leading asymptotic coefficients against the stress-free $\Ra\to\infty$ bound $C_3\Ra^{2/5}$ ($C_3=(15/512)^{1/10}\approx 0.7026$) of Ding et al.~\cite{Ding2026} yields a smaller leading-term value for $\Ra < 0.5838\,Q^{15/8}$, and comparing against the stress-free bound $0.28764\,\Ra^{5/12}$ of Whitehead and Doering~\cite{WhiteheadDoering2012} yields a smaller value for $\Ra < 0.01582\,Q^2$; against an illustrative unit-prefactor $\Ra^{1/3}$ scaling benchmark,~\eqref{eq:t1_vert_ceiling} crosses $\Ra^{1/3}$ at the Hartmann-layer scale $\Ra = \frac{15}{8}Q^{3/2} = 1.875\,Q^{3/2}$ (where the thermal layer thickness $\delta$ of Step~1.6 is of order $\Ha^{-1}$), lying below the non-magnetic no-slip $\Ra^{1/3}$ (and logarithmic) ceilings of Doering--Otto--Reznikoff~\cite{DoeringOttoReznikoff2006}, Otto--Seis~\cite{OttoSeis2011}, and Chanillo--Malchiodi~\cite{ChanilloMalchiodi2025} across the asymptotic regime $\Ra \ll Q^{3/2}$.
\item \emph{Arbitrary oblique tilt ($\theta\in[0,\pi/2)$, $Q_{\mathrm{eff}}=Q\cos^2\theta>0$):}
\begin{equation}
\label{eq:t1_oblique_ceiling}
\Nu - 1 \le \frac{\sqrt{2}}{\pi^{5/2}}\,\frac{\Ra}{(Q\cos^2\theta)^{3/4}} \approx 0.08084\,\frac{\Ra}{(Q\cos^2\theta)^{3/4}}.
\end{equation}
Comparing~\eqref{eq:t1_oblique_ceiling} directly against the finite-$\Prn$ no-slip hydrodynamic ceiling of Doering and Constantin~\cite{DoeringConstantin1996} (which holds equally for the magnetized system via the global energy balance): against the simplified leading term $\frac{1}{6}\Ra^{1/2}$, excess heat transport satisfies $\Nu - 1 < \frac{1}{6}\Ra^{1/2}$ for $\Ra < 4.25\,Q_{\mathrm{eff}}^{3/2}$ and full heat transport satisfies $\Nu < \frac{1}{6}\Ra^{1/2}$ across the sufficient supercritical range $\Ra \le 2.49\,Q_{\mathrm{eff}}^{3/2}$; against their published large-$\Ra$ expression $0.167\,\Ra^{1/2} - 1$, full heat transport satisfies $\Nu < 0.167\,\Ra^{1/2} - 1$ uniformly across the sufficient supercritical range $\Ra \le 1.21\,Q_{\mathrm{eff}}^{3/2}$ (with the leading-term crossover approaching $4.267\,Q_{\mathrm{eff}}^{3/2}$ as $\Ra\to\infty$). Against illustrative unit-prefactor scaling benchmarks, $\Nu - 1 < \Ra^{1/2}$ for $\Ra < 153\,Q_{\mathrm{eff}}^{3/2}$, $\Nu - 1 < \Ra^{1/3}$ for $\Ra < 43.5\,Q_{\mathrm{eff}}^{9/8}$, $\Nu < \Ra^{1/2}$ for all supercritical $\Ra \le 141\,Q_{\mathrm{eff}}^{3/2}$, and $\Nu < \Ra^{1/3}$ for all supercritical $\Ra \le 36\,Q_{\mathrm{eff}}^{9/8}$.
\end{enumerate}
\item \textbf{Finite-$\Prn$ parabolic-splitting extension (stress-free 3D Leray--Hopf flows).}
For arbitrary time-dependent 3D finite-energy Leray--Hopf solutions at finite $\Prn\in(0,\infty)$ satisfying $0\le T\le 1$, stress-free plates, vertical field $\theta=0$, $Q>0$, and either (i) \emph{horizontally homogeneous} piecewise-regular passive electrical plate BCs (insulating, grounded/equipotential perfectly conducting, or spatially uniform thin/thick conducting walls $\sigma_w t_w=\text{const}$ or $\Sigmat_w=\Sigmat_w(z)$ with constant $r_c$) with zero initial horizontal momentum $\int_\Omega \uvec_h(0)\dd\xvec = \bvec{0}$, or (ii) arbitrary piecewise-regular passive electrical plate BCs assuming $\int_\Omega \uvec_h(t)\dd\xvec = \bvec{0}$ for all $t\ge 0$, there exists a domain-dependent constant $C_{\mathrm{fin}}(\Omega) := \frac{2 C_3(\Omega) C_S(\Omega)\,|\Omega|^{1/2}}{3^{1/4}\sqrt{e}}$ (explicit in terms of the homogeneous 3D Sobolev embedding constants $C_S(\Omega), C_3(\Omega)$ defined by $\|(\uvec\cdot\nabla)\uvec\|_{L^{3/2}(\Omega)}\le C_S(\Omega)\|\nabla\uvec\|_{L^2(\Omega)}^2$ on zero-horizontal-momentum divergence-free fields with $w|_{z=0,1}=0$ and $\|\bvec{\Phi}\|_{L^3(\Omega)} \le C_3(\Omega)\|\bvec{\Phi}\|_{L^2(\Omega)}^{1/2}\|\nabla\bvec{\Phi}\|_{L^2(\Omega)}^{1/2}$ on zero-mean fields, with $|\Omega|=L_x L_y$, without computing a numerical value for the simulated box) such that whenever $\Prn \ge C_{\mathrm{fin}}(\Omega)\,\Ra\,Q^{-1/4}$,
\begin{equation}
\label{eq:t1_finite_pr}
\Nu \le \max\!\left(1,\; \frac{2^{5/3}}{15^{1/3}}\,\frac{\Ra^{2/3}}{Q^{1/2}}\right) \approx \max\!\left(1,\; 1.2873\,\frac{\Ra^{2/3}}{Q^{1/2}}\right).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}
\label{rem:two_ceilings}
For a vertical field both ceilings of Theorem~\ref{thm:rbmc}(b) apply. The bound on $\Nu$ from~\eqref{eq:t1_oblique_ceiling} is the smaller one for $1.66\le\Ra\,Q^{-3/4}\le 971$, and~\eqref{eq:t1_vert_ceiling} is the smaller one for $\Ra\,Q^{-3/4}\ge 972$.
\end{remark}

\begin{theorem}[Pressure loss in ducts, fringing fields, and Hunt jets]
\label{thm:duct}
Let $\Omega\subset\R^3$ be a bounded Lipschitz 3D duct segment with stationary impermeable no-slip lateral walls (streamwise-periodic, or with matched inlet/outlet cross-sections $\Gamma_{\mathrm{in}},\Gamma_{\mathrm{out}}$ equipped with streamwise unit normals $\nvec_{\mathrm{in}}=\nvec_{\mathrm{out}}=\evec_x$ pointing into $\Omega$ at $\Gamma_{\mathrm{in}}$ and out of $\Omega$ at $\Gamma_{\mathrm{out}}$) carrying a purely pressure-driven ($\bvec{f}\equiv\bvec{0}$) 3D low-$\Rm$ Navier--Stokes--MHD flow of fixed instantaneous volumetric flux $Q_{\mathrm{vol}} := \int_{\Gamma_{\mathrm{in}}}\uvec\cdot\nvec_{\mathrm{in}}\dd S > 0$ under an arbitrary steady field $\Bvec_0\in L^\infty(\Omega;\R^3)$ and piecewise-regular passive 3D wall data $(\Sigmat_w, r_c)$ or thin-wall $c_w$ as in Section~\ref{sec:governing}. Define the flux-averaged total-head drop $\Delta P_{\mathrm{tot}}$ (and, for formal Stokes $\ReN=0$ flows where inertia $\rho(\uvec\cdot\nabla)\uvec$ is omitted, the flux-averaged pressure-work drop $\Delta P_{\mathrm{p}}$) by
\[
\begin{aligned}
Q_{\mathrm{vol}}\,\Delta P_{\mathrm{tot}} &:= \avg{\int_{\Gamma_{\mathrm{in}}}\Bigl(p+\tfrac{1}{2}\rho|\uvec|^2\Bigr)(\uvec\cdot\nvec_{\mathrm{in}})\dd S - \int_{\Gamma_{\mathrm{out}}}\Bigl(p+\tfrac{1}{2}\rho|\uvec|^2\Bigr)(\uvec\cdot\nvec_{\mathrm{out}})\dd S}_t, \\
Q_{\mathrm{vol}}\,\Delta P_{\mathrm{p}} &:= \avg{\int_{\Gamma_{\mathrm{in}}} p\,(\uvec\cdot\nvec_{\mathrm{in}})\dd S - \int_{\Gamma_{\mathrm{out}}} p\,(\uvec\cdot\nvec_{\mathrm{out}})\dd S}_t,
\end{aligned}
\]
with effective resistance $\calR := \Delta P_{\mathrm{tot}}/Q_{\mathrm{vol}}$ (and $\calR_{\mathrm{p}} := \Delta P_{\mathrm{p}}/Q_{\mathrm{vol}}$ at formal Stokes $\ReN=0$). Whenever $p|_{\Gamma_{\mathrm{in}}}-p|_{\Gamma_{\mathrm{out}}}=\Delta p$ is cross-sectionally constant,
\[
Q_{\mathrm{vol}}(\Delta P_{\mathrm{tot}}-\Delta p) = \avg{\int_D p_{\mathrm{out}}\,(u_{\mathrm{in},x}-u_{\mathrm{out},x})\dd A + \frac{\rho}{2}\int_D\Bigl(|\uvec_{\mathrm{in}}|^2 u_{\mathrm{in},x} - |\uvec_{\mathrm{out}}|^2 u_{\mathrm{out},x}\Bigr)\dd A}_t,
\]
so $\Delta P_{\mathrm{tot}} = \Delta p$ whenever inlet and outlet velocity traces match ($\uvec|_{\Gamma_{\mathrm{in}}}=\uvec|_{\Gamma_{\mathrm{out}}}$, as in streamwise-periodic or identically developed inlet/outlet sections) or whenever both remainder integrals vanish (in particular when $p|_{\Gamma_{\mathrm{in}}}$ and $p|_{\Gamma_{\mathrm{out}}}$ are individually cross-sectionally constant and inlet/outlet kinetic-energy fluxes coincide; at formal Stokes $\ReN=0$, $\Delta P_{\mathrm{p}} = \Delta p$ whenever $p|_{\Gamma_{\mathrm{in}}}-p|_{\Gamma_{\mathrm{out}}}=\Delta p$ and $\avg{\int_D p_{\mathrm{out}}(u_{\mathrm{in},x}-u_{\mathrm{out},x})\dd A}_t=0$, e.g., $u_{\mathrm{in},x}=u_{\mathrm{out},x}$ or cross-sectionally constant $p|_{\Gamma_{\mathrm{out}}}$).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \textbf{Universal 3D finite-$\ReN$ resistance floor (beyond Hunt~\cite{Hunt1969}, Wenger~\cite{Wenger1970}, Smith~\cite{Smith1972a,Smith1972b}).}
For every $\ReN\ge 0$ (laminar or turbulent Leray--Hopf solution obeying the weak total-head balance with steady admissible end data and zero net inlet--outlet viscous-traction and electrical-flux boundary work---as on streamwise-periodic segments, finite segments with steady prescribed unidirectional inlet/outlet traces and $J_x|_{\Gamma_{\mathrm{in/out}}}=0$, or \emph{parallel-flow (normal-only) uniform-pressure ends} where $\uvec\times\nvec|_{\Gamma_{\mathrm{in/out}}}=\bvec{0}$, $p|_{\Gamma_{\mathrm{in}}}=p_{\mathrm{in}}$ and $p|_{\Gamma_{\mathrm{out}}}=p_{\mathrm{out}}$ are constants, and $J_x|_{\Gamma_{\mathrm{in/out}}}=0$, since $\nabla\cdot\uvec=0$ then forces $\partial_x u_x|_{\Gamma_{\mathrm{in/out}}}=0$ and eliminates viscous end-traction work),
\begin{equation}
\label{eq:t2_floor}
\calR_{\mathrm{NS\text{-}MHD}}(\ReN,\Ha)\,Q_{\mathrm{vol}}^2 \ge \avg{\calD[\uvec]}_t \ge \calR_{\mathrm{Stokes\text{-}MHD}}(\Ha)\,Q_{\mathrm{vol}}^2 := \min_{\substack{\nabla\cdot\vvec=0,\;\text{end BCs}\\\mathrm{flux}(\vvec)=Q_{\mathrm{vol}}}} \calD[\vvec],
\end{equation}
where the fixed admissible minimization class in~\eqref{eq:t2_floor} enforces the duct's steady end boundary conditions (streamwise-periodic ends, steady prescribed inlet/outlet velocity traces matching $\uvec|_{\Gamma_{\mathrm{in/out}}}$, or parallel-flow uniform-pressure ends $\vvec\times\nvec|_{\Gamma_{\mathrm{in/out}}}=\bvec{0}$). Equality holds in the first inequality for steady flows (and for smooth time-dependent flows satisfying $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}^2\to 0$). At formal Stokes $\ReN=0$ (replacing $\calR_{\mathrm{NS\text{-}MHD}}$ by $\calR_{\mathrm{p}} = \Delta P_{\mathrm{p}}/Q_{\mathrm{vol}}$, which coincides with $\calR$ whenever inlet and outlet kinetic-energy fluxes match), equality $\calR_{\mathrm{p}}=\calR_{\mathrm{Stokes\text{-}MHD}}$ holds for steady solutions (and smooth time-dependent $\ReN=0$ solutions with steady end data and $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}^2\to 0$) whenever the first variation of the end-pressure work $\int_{\Gamma_{\mathrm{in}}}p\,\delta v_x\dd S - \int_{\Gamma_{\mathrm{out}}}p\,\delta v_x\dd S$ vanishes for every admissible zero-flux variation $\delta\vvec$---specifically, on streamwise-periodic segments, on finite segments when~\eqref{eq:t2_floor} fixes steady prescribed inlet/outlet velocity traces (making $\calR_{\mathrm{Stokes\text{-}MHD}}$ conditional on those traces), or on parallel-flow uniform-pressure ends (note that unconstrained natural-traction ends do not support developed Poiseuille/Hartmann stationarity because $2\mu e(\uvec_{\mathrm{dev}})\nvec$ has nonzero tangential Cauchy shear $\pm\mu\nabla_\perp u_{\mathrm{dev}}$). Furthermore, for straight uniform-$\Bvec_0$ ducts with streamwise-invariant wall data, whenever (i) $\Bvec_0\perp\evec_x$ is purely transverse, (ii) the cross-section $D$ is simply connected, or (iii) the net radial current between disconnected conducting wall components vanishes (excluding eccentric grounded annular ducts under oblique $\Bvec_0$ where $B_x I_{\mathrm{inner}}\neq 0$ drives secondary Faraday swirl), the developed 2D laminar solution $\uvec_{\mathrm{dev}}=u_{\mathrm{dev}}(y,z)\evec_x$ has pressure $p(x,y,z)=-Gx+\Pi(y,z)$ with uniform drop $p|_{\Gamma_{\mathrm{in}}}-p|_{\Gamma_{\mathrm{out}}}=GL=\Delta p$, yielding both $\Delta P_{\mathrm{tot}}=\Delta P_{\mathrm{p}}=\Delta p$ and, with $\calR_{\mathrm{lam}}:=\Delta p/Q_{\mathrm{vol}}$ the resistance of this laminar solution, exact equality $\calR_{\mathrm{Stokes\text{-}MHD}}=\calR_{\mathrm{lam}}$ in three compatible segment classes: (1)~streamwise-periodic segments (mechanically and electrically periodic in $x$, for any streamwise-invariant piecewise-regular $\Sigmat_w$); (2)~finite segments with matched developed Dirichlet velocity traces $\vvec|_{\Gamma_{\mathrm{in/out}}}=u_{\mathrm{dev}}(y,z)\evec_x$ whose developed 2D electrical pair $(\phi_{\mathrm{dev}},\phi_{w,\mathrm{dev}})$ satisfies every terminal electrical condition on the fluid and wall end caps (automatically satisfied for insulating fluid/wall end caps $J_x|_{x=0,L}=J_{w,x}|_{x=0,L}=0$ whenever $\Sigmat_w$ has zero axial--transverse cross-coupling $\evec_x^\top\Sigmat_w\nabla_\perp = 0$, including all isotropic thick and thin walls, whereas for general streamwise-invariant anisotropic walls with off-diagonal $x$--$\perp$ coupling, insulating wall-cap compatibility requires checking the actual contraction $J_{w,\mathrm{dev},x}=-\evec_x^\top\Sigmat_w\nabla_\perp\phi_{w,\mathrm{dev}}=0$ on the caps---which holds whenever $\nabla_\perp\phi_{w,\mathrm{dev}}\equiv\bvec{0}$, e.g.\ under purely axial $\Bvec_0\parallel\evec_x$, but fails generically under transverse $\Bvec_0$ when $\nabla_\perp\phi_{w,\mathrm{dev}}\not\equiv\bvec{0}$); and (3)~parallel-flow uniform-pressure segments strictly when $(\Jvec_{\mathrm{dev}}\times\Bvec_0)_\perp\equiv\bvec{0}$ so $\Pi(y,z)\equiv\text{const}$ on $D$ (in particular purely transverse $\Bvec_0\perp\evec_x$ or purely axial $\Bvec_0\parallel\evec_x$, excluding oblique fields with nonconstant $\Pi(y,z)$) and the terminal-cap electrical compatibility condition of~(2) holds (excluding arbitrary non-developed prescribed end traces such as matched $(1-r^2)^2$ in an axial-field circular pipe).
\item \textbf{Loewner monotonicity and concavity in wall conductance.}
On any fixed piecewise-regular conducting wall geometry $(\Gamma_{\mathrm{cond}},\Gamma_{\mathrm{gnd}})$ (thin walls) or $(\Omega_{w,\mathrm{cond}},\Gamma_{w,\mathrm{gnd}},\Gamma_{\mathrm{perf}},\Gamma_{\mathrm{imp}})$ (thick walls) sharing a common admissible Hilbert space $V_{\mathrm{thin}}$ or $V_{\mathrm{thick}}$, $\calR_{\mathrm{Stokes\text{-}MHD}}$ is monotone nondecreasing in $\Sigmat_w$ (Loewner order) and $r_c^{-1}$ (and in $c_w$), and \emph{concave} in $(\Sigmat_w, r_c^{-1})$: for any $\lambda\in[0,1]$, $\calR((1-\lambda)c_1+\lambda c_2) \ge (1-\lambda)\calR(c_1)+\lambda\calR(c_2)$ (where $c_i$ abbreviates either thin-wall profiles $c_{w,i}$ or thick-wall pairs $(\Sigmat_{w,i}, r_{c,i}^{-1})$), and $\calR_{\mathrm{ins}} \le \calR(\Sigmat_w,r_c) \le \calR_{\mathrm{perf.cond.,\,}r_c=0}$ (where $\calR_{\mathrm{ins}}$ is the value with all walls insulating, and the perfect-wall upper envelope constrains the wall potential and fluid \emph{trace} $\phi|_{\Gamma_{\mathrm{int}}}=\phi_w$ to a common constant on each connected conducting component---fixed to $0$ on grounded components and free on independently floating components---while leaving the interior fluid potential $\phi$ unconstrained in $\Omega$; at fixed $r_c>0$ on $\Gamma_{\mathrm{imp}}$ with $\Gamma_{\mathrm{perf}}=\emptyset$, letting $\lambda_{\min}(\Sigmat_w)\to\infty$ makes each connected wall component equipotential while retaining the fluid-side contact cost, and the fluid trace becomes equipotential in the joint limit $\lambda_{\min}(\Sigmat_w)\to\infty$, $r_c\to 0^+$).
\item \textbf{Finite-$\Ha$ 3D fringing-field pressure-drop lower bounds.}
Let $\Omega=[-L,L]\times[-a,a]\times[-b,b]$ ($A=4ab$, $U=Q_{\mathrm{vol}}/(4ab)$, $\Ha=B_0 b\sqrt{\sigma/\mu}$) with developed unidirectional inlet/outlet flow and $J_x|_{x=\pm L}=0$, under a transverse fringing field $\Bvec_0 = B_z(x)\evec_z$ (the standard thin-duct straight-field-line fringing idealization of~\cite{Walker1983,Miyazaki1991,Buehler1998}, where the accompanying curl-free $O(b/L_f)$ axial fringe component $B_x$ is omitted from $\Bvec_0$) ramping monotonically from $B_z(-L)=0$ to $B_z(L)=B_0>0$ over $\mathrm{supp}(B_z')\subseteq[-L_f/2,L_f/2]$ ($L > L_f/2$, $L_0 := L - L_f/2 > 0$), with normalized gradient $\rho_f(x):=B_z'(x)/B_0$ and $L^2$-fringe length $L_{\mathrm{eff}} := (\int_{-L}^L \rho_f(x)^2\dd x)^{-1} \in (0, L_f]$. Set $\Delta P_{\mathrm{eff}} := \Delta P_{\mathrm{tot}}$ for Navier--Stokes--MHD ($\ReN>0$, with inertia) and $\Delta P_{\mathrm{eff}} := \Delta P_{\mathrm{p}}$ for formal Stokes--MHD ($\ReN=0$, where inertia is omitted; equivalently setting the kinetic-head term to zero at formal $\ReN=0$, since unequal upstream/downstream developed profiles can otherwise make $\Delta P_{\mathrm{tot}}-\Delta P_{\mathrm{p}} = \frac{\rho}{2Q_{\mathrm{vol}}}\int_D(u_{\mathrm{in}}^3-u_{\mathrm{out}}^3)\dd A < 0$), with dimensionless coefficient $k_{\mathrm{3D}} := \Delta P_{\mathrm{eff}}/(\sigma B_0^2 U a)$. Then for every $\ReN \ge 0$ (laminar or turbulent):
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Insulating walls:} for every $\delta\in(0,a]$,
\begin{equation}
\label{eq:t2_fringe_ins}
\Delta P_{\mathrm{eff}} \ge \frac{\sigma B_0^2 U a}{\dfrac{L_f}{\delta} + 2\sqrt{\dfrac{a}{\delta}}\coth\!\left(\dfrac{L_0}{\sqrt{a\delta}}\right) + \dfrac{\Ha^2\,\delta^3}{20\,b^2\,L_{\mathrm{eff}}}},
\end{equation}
which at $\delta=\min\bigl(a,(\frac{20}{3}b^2 L_f L_{\mathrm{eff}})^{1/4}\Ha^{-1/2}\bigr)$ yields the high-$\Ha$ lower bound $\Delta P_{\mathrm{eff}} = \Omega(\Ha^{3/2})$ ($k_{\mathrm{3D}} = \Omega(\Ha^{-1/2})$).
\item \emph{Thin conducting sidewalls ($c_S = \sigma_w t_w/(\sigma a) > 0$):}
\begin{equation}
\label{eq:t2_fringe_cond}
\Delta P_{\mathrm{eff}} \ge \frac{\sqrt{c_S}}{2\coth\!\left(\dfrac{L_0}{a\sqrt{c_S}}\right) + \dfrac{L_f}{a\sqrt{c_S}}}\,\sigma B_0^2 U a = \Omega(\Ha^2),
\end{equation}
whose dimensionless lower-bound prefactor approaches Walker's rectangular thin-wall excess fringing coefficient $\tfrac{1}{2}\sqrt{c_S}$~\cite{Walker1983} (see also~\cite{Miyazaki1991} for circular-duct variable-field pressure drops) as $L_f/(a\sqrt{c_S})\to 0$ and $L_0/(a\sqrt{c_S})\to\infty$ (while total segment drop $\Delta P_{\mathrm{eff}}$ additionally includes the developed viscous and Hartmann baseline).
\end{enumerate}
\item \textbf{Finite-parameter Hunt-jet necessity and velocity-overshoot law.}
For steady laminar unidirectional flow $u(y,z)$ in the Hunt duct $D=[-a,a]\times[-b,b]$ under uniform $\Bvec_0 = B_0\evec_z$ with grounded perfectly conducting Hartmann walls ($z=\pm b$, $\phi=0$) and insulating sidewalls ($y=\pm a$, $c_S=0$), setting $U := Q_{\mathrm{vol}}/(4ab)$, cross-sectional mean-square $\overline{u^2}_D := (4ab)^{-1}\int_D u^2\dd A$, and letting $\calD_{\mathrm{Hunt}}$ and $\calD_{\mathrm{cond}}$ denote dissipation per unit duct length:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For all $\Ha \ge (504/13)^{1/2}(b/a)^2 \approx 6.227\,(b/a)^2$,
\begin{equation}
\label{eq:t2_hunt_primal}
\begin{aligned}
\calD_{\mathrm{Hunt}} &\le \frac{\mu Q_{\mathrm{vol}}^2}{b^4}\left(C_1\,\Ha^{3/2} + C_2\,\Ha^{1/2}\right), \\
C_1 &:= \frac{13}{35}\left(\frac{504}{13}\right)^{1/4} \le 0.9269,\qquad C_2 := \frac{9}{10}\left(\frac{13}{504}\right)^{1/4} \le 0.3607.
\end{aligned}
\end{equation}
\item Under the same threshold $\Ha \ge (504/13)^{1/2}(b/a)^2$, with NO sign assumption ($u\ge 0$ is not assumed, allowing reverse-flow pockets), for every $\Delta\in(0,a]$ and sidewall strip $S_\Delta := \{a-\Delta\le |y|\le a\}\times[-b,b]$, setting
\[
\eta(\Delta) := \left(\left(4\frac{a}{b}+\frac{4b}{3\Delta}\right)\bigl(C_1\Ha^{-1/2}+C_2\Ha^{-3/2}\bigr)\right)^{1/2},
\]
the signed weighted sidewall flux obeys $\int_{S_\Delta} u(1-\chi_\Delta)\dd A \ge (1-\eta(\Delta)) Q_{\mathrm{vol}}$ (where $\chi_\Delta(y):=\min(1,(a-|y|)/\Delta)$), and the nonnegative velocity norms obey
\begin{equation}
\label{eq:t2_hunt_overshoot}
\frac{\|u\|_{L^\infty(S_\Delta)}}{U} \ge \frac{2a}{\Delta}\bigl(1-\eta(\Delta)\bigr)_+, \qquad \frac{\overline{u^2}_D}{U^2} \ge \frac{3a}{\Delta}\bigl(1-\eta(\Delta)\bigr)_+^2,
\end{equation}
forcing $\ge 50\%$ of the weighted flux (and $\ge 50\%$ of the net volumetric flux whenever $u\ge 0$) into $S_\Delta$ for any strip width $\Delta\in(0,a]$ satisfying $\eta(\Delta)\le 1/2$; in particular, the explicit $O(b\,\Ha^{-1/2})$ strip width $\Delta = 8b\,\Ha^{-1/2}$ satisfies $\eta(\Delta)\le 1/2$ for all $\Ha \ge \max\bigl(64(b/a)^2, 1600(a/b)^2\bigr)$, forcing $\ge 50\%$ of the weighted flux into two $O(b\,\Ha^{-1/2})$ sidewall strips with $\|u\|_{L^\infty}/U \ge \frac{1}{8}(a/b)\Ha^{1/2}$ and $\overline{u^2}_D/U^2 \ge \frac{3}{32}(a/b)\Ha^{1/2}$.
\item Conversely, if the sidewalls have uniform conductance ratio $c_S = \sigma_w t_w/(\sigma a) > 0$ (as in Part~(c)(ii)), then
\[
\calD_{\mathrm{cond}} \ge \frac{c_S}{c_S + b^2/(3a^2)}\,\frac{\sigma B_0^2 Q_{\mathrm{vol}}^2}{4ab} = \Omega(\Ha^2),
\]
eliminating the $O(\Ha^{3/2})$ Hunt-jet bypass.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}[Friction in the turbulent Hartmann channel]
\label{thm:friction}
Consider purely pressure-driven ($\bvec{f}\equiv\bvec{0}$) 3D low-$\Rm$ Navier--Stokes--MHD flow in a plane Hartmann channel $\Omega=[0,L_x]\times[0,L_y]\times[-H,H]$ (periodic in $(x,y)$, no-slip electrically insulating walls at $z=\pm H$, uniform $\Bvec_0 = B_0\evec_z$, and the standard open-circuit zero-net-spanwise-current condition $\int_\Omega J_y\dd\xvec = 0$, i.e., $\phi = -E_y y + \phi_{\mathrm{per}}$ with horizontally periodic $\phi_{\mathrm{per}}$ and $E_y$ determined by $\int_\Omega J_y = 0$) driven at fixed instantaneous bulk streamwise velocity $U_m > 0$. Set $\ReN := U_m H/\nu > 0$, $\Ha := B_0 H\sqrt{\sigma/\mu} \ge 0$, Fanning friction factor $f_{\mathrm{turb}} := \frac{2H(-\partial_x\bar{p})}{\rho U_m^2}$ (obeying $f_{\mathrm{turb}} \ge \frac{2H\bar{\varepsilon}_{\mathrm{tot}}}{\rho U_m^3}$ for Leray--Hopf solutions, with equality for smooth/energy-conserving flows), and exact laminar Hartmann friction factor
\begin{equation}
\label{eq:t3_flam}
f_{\mathrm{lam}}(\ReN,\Ha) := \frac{2 M(\Ha)}{\ReN}, \qquad M(\Ha) := \begin{cases} 3, & \Ha=0, \\ \dfrac{\Ha^2\tanh\Ha}{\Ha - \tanh\Ha}, & \Ha>0. \end{cases}
\end{equation}
Let $\Lambda_1 := j_{0,1}^2/4 \approx 1.4458$ (where $j_{0,1}\approx 2.4048$ is the first positive zero of $J_0$) and define the analytical monotone energy-stability threshold
\begin{equation}
\label{eq:t3_reE}
\ReN_E(\Ha) := \max\!\left(\frac{\pi^2}{2\sqrt{2}\,M(\Ha)},\; \sqrt{2}\,\Lambda_1\,(\Ha - \tanh\Ha)\right), \qquad \varrho := \frac{\ReN_E(\Ha)}{\ReN}.
\end{equation}
Then for every $\ReN > 0$ and every $\Ha \ge 0$, and for every finite-energy 3D Leray--Hopf weak solution (with $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}\to 0$ along $\mathcal{T}_k\to\infty$, requiring \emph{no} energy-equality assumption),
\begin{equation}
\label{eq:t3_enclosure}
f_{\mathrm{lam}}(\ReN,\Ha) \le f_{\mathrm{turb}}(\ReN,\Ha) \le f_{\mathrm{lam}}(\ReN,\Ha) + \frac{4\sqrt{2}}{\pi^2}\,\psi(\varrho)\left(1 + \frac{1}{2K}\right)^3,
\end{equation}
where $K := \frac{2\sqrt{2}}{\pi^2}\max\bigl(\ReN,\, 3\ReN_E(\Ha)\bigr) \ge K_{\min} > 0.89105$ (here $K_{\min} := \frac{6\sqrt{2}}{\pi^2}\min_{\Ha\ge 0}\ReN_E(\Ha)$, and the minimum is attained at the unique crossing $\Ha_*\in[1.3900794,1.3900795]$ of the two expressions in~\eqref{eq:t3_reE}, which gives $K_{\min}\ge 0.8910524 > 0.891052$) and
\begin{equation}
\label{eq:t3_psi}
\psi(\varrho) := \begin{cases} 1, & 0 < \varrho \le 1/3, \\ \tfrac{27}{4}\,\varrho\,(1-\varrho)^2, & 1/3 < \varrho < 1, \\ 0, & \varrho \ge 1. \end{cases}
\end{equation}
In particular: (i) $f_{\mathrm{turb}} = f_{\mathrm{lam}}$ identically for all $\ReN \le \ReN_E(\Ha)$; (ii) the turbulent excess obeys the certified universal quadratic corollary $f_{\mathrm{turb}} - f_{\mathrm{lam}} \le 14.73\,(1-\varrho)_+^2$ directly from~\eqref{eq:t3_enclosure} globally (dropping to $\le 3.87\,(1-\varrho)_+^2$ as $\Ha\to\infty$); and (iii) as $\ReN/\ReN_E(\Ha)\to\infty$, $f_{\mathrm{turb}} \le f_{\mathrm{lam}} + \frac{4\sqrt{2}}{\pi^2} + o(1) \approx 0.5732 + o(1)$ (corresponding asymptotically to $\limsup_{\ReN/\ReN_E(\Ha)\to\infty}\frac{H\bar{\varepsilon}_{\mathrm{tot}}}{\rho U_m^3} \le \frac{2\sqrt{2}}{\pi^2} \approx 0.2866$, i.e., $\bar{\varepsilon}_{\mathrm{tot}} \le \bigl(\frac{2\sqrt{2}}{\pi^2} + o(1)\bigr)\frac{\rho U_m^3}{H}$), matching the $O(1)$ high-$\ReN$ Fanning-friction plateau of hydrodynamic background-method channel bounds (for comparison of Fanning friction-factor constants under the same normalization $12/\ReN_{\mathrm{full}} = 6/\ReN$ with $\ReN_{\mathrm{full}}:=2\ReN$---distinct from their full-height dissipation constants $0.0884$ and $0.054$---Constantin--Doering~\cite{ConstantinDoering1995} obtain leading friction coefficient $\approx 0.597$ as summarized in~\cite{RamosRosaTemam2008}, while Ramos--Rosa--Temam~\cite{RamosRosaTemam2008} obtain $\approx 0.484$ in their stationary statistical setting; our $\Ha=0$ plateau $0.5732$ does not improve upon their $0.484$ value, arising directly from the explicit piecewise-linear background profile $U_\delta$ of Step~3.2 that simultaneously yields the exact magnetic collapse to $f_{\mathrm{lam}}$ for $\Ha>0$).
\end{theorem}

\begin{theorem}[Vertical velocity and departure from two-dimensional flow]
\label{thm:twod}
Let $\Omega=[0,L_x]\times[0,L_y]\times[-H,H]$ be a horizontally periodic liquid-metal layer under $\Bvec_0 = B_0(\sin\theta\,\evec_x + \cos\theta\,\evec_z)$ ($\theta\in[0,\pi/2)$), with $\Ha := B_0 H\sqrt{\sigma/\mu} > 0$, impermeable walls $w|_{z=\pm H}=0$ (no-slip or stress-free), and any piecewise-regular passive electrical wall condition $\calW_{\mathrm{wall}}(\phi)\ge 0$ (Section~\ref{sec:governing}). Let $\bar{\varepsilon}_{\mathrm{tot}} := \frac{1}{|\Omega|}\avg{\calD[\uvec]}_t$ and $\bar{\varepsilon}_J := \frac{1}{|\Omega|}\avg{\calJ[\uvec]}_t$ be the space-time-averaged total and Joule dissipation densities ($\varepsilon_{\mathrm{tot}} := 2H\bar{\varepsilon}_{\mathrm{tot}}$ per unit area).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \textbf{Universal all-$\ReN$, all-BC vertical-velocity crushing (sharp constants $1/2$ and $1/\pi$).}
For any finite-energy 3D flow, setting $\overline{w^2}(z,t) := (L_x L_y)^{-1}\int_{[0,L_x]\times[0,L_y]} |w(x,y,z,t)|^2\dd x\dd y$,
\begin{equation}
\label{eq:t4_crush}
\sup_{z\in[-H,H]} \avg{\overline{w^2}(z,t)}_t \le \avg{\sup_{z\in[-H,H]}\overline{w^2}(z,t)}_t \le \frac{\varepsilon_{\mathrm{tot}}}{2\sqrt{\mu\sigma}\,B_0\cos\theta} = \frac{H^2}{\mu\,\Ha\cos\theta}\,\bar{\varepsilon}_{\mathrm{tot}},
\end{equation}
\begin{equation}
\label{eq:t4_vol}
\avg{|w(\xvec)|^2} \le \frac{H^2}{\pi\,\mu\,\Ha\cos\theta}\,\bar{\varepsilon}_{\mathrm{tot}},
\end{equation}
with both prefactors ($1/2$ slicewise, $1/\pi$ volume-averaged) asymptotically sharp as $\Ha\to\infty$ over admissible divergence-free kinematic fields.
\item \textbf{Quantitative dissipation-conditioned no-slip Hartmann-wall 3D departure bounds (counterpart to Gallet--Doering~\cite{GalletDoering2015}).}
For $\theta=0$ with rigid no-slip electrically insulating Hartmann walls ($\uvec|_{z=\pm H}=\bvec{0}$, $j_z|_{z=\pm H}=0$, open-circuit zero net horizontal current), let $\bar{\uvec}_h(x,y,t) := \frac{1}{2H}\int_{-H}^H \uvec_h(x,y,z,t)\dd z$ be the depth-averaged 2D flow and let $P_{\le K}$ project onto horizontal wavenumbers $|\kvec_h|\le K$ ($K\ge 0$). Then for every $\ReN\ge 0$ and $\Ha>0$:
\begin{equation}
\label{eq:t4_global_3d}
\avg{\bigl|\uvec - (\bar{\uvec}_h, 0)\bigr|^2} \le \frac{H^2}{\mu\,\Ha}\left(\frac{1}{\pi} + \frac{1}{\Ha}\right)\bar{\varepsilon}_{\mathrm{tot}},
\end{equation}
\begin{equation}
\label{eq:t4_scale_3d}
\avg{\left|P_{\le K}\bigl(\uvec - (\bar{\uvec}_h, 0)\bigr)\right|^2} \le \left(1 + \frac{4 H^2 K^2}{\pi^2}\right)\frac{H^2}{\mu\,\Ha^2}\,\bar{\varepsilon}_J \le \left(1 + \frac{4 H^2 K^2}{\pi^2}\right)\frac{H^2}{\mu\,\Ha^2}\,\bar{\varepsilon}_{\mathrm{tot}}.
\end{equation}
Relative to the dissipation scale $H^2\bar{\varepsilon}_{\mathrm{tot}}/\mu$, the global 3D departure is bounded at $O(\Ha^{-1})$ and the macroscale projection $|\kvec_h|\le K$ at $O(\Ha^{-2})$. In wall-bounded Hartmann channel flow where $\bar{\varepsilon}_{\mathrm{tot}}\sim\Ha\,\mu U_m^2/H^2$, \eqref{eq:t4_global_3d} stays $O(U_m^2)$ due to Hartmann boundary layers whereas the macroscale interior modes~\eqref{eq:t4_scale_3d} genuinely vanish as $O(\Ha^{-1} U_m^2)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Drag and torque on immersed bodies]
\label{thm:obstacle}
Let $K\subset\R^3$ be a bounded compact Lipschitz rigid obstacle with piecewise-regular conductivity $\Sigmat_K = \Sigmat_K|_{K_{\mathrm{cond}}} \succeq c_0 I$ on $K_{\mathrm{cond}}$ and $\Sigmat_K\equiv 0$ on $K_{\mathrm{ins}}$ as in Section~\ref{sec:governing} (zero-thickness smooth flat disks $D\times\{0\}$ are formulated separately in Part~(b)(ii)), moving in an unforced ($\bvec{f}\equiv\bvec{0}$) incompressible low-$\Rm$ liquid metal ($\rho,\mu,\sigma>0$) under a uniform magnetic field $\Bvec_0 = B_0\bhat$ ($B_0>0$). Formulate the velocity $\vvec$ in the \emph{laboratory frame} (fluid at rest at infinity, $\vvec\in\dot{H}^1(\R^3;\R^3)$ with rigid-body motion $\vvec|_K = \Uvec$ in pure translation or $\vvec|_K = \Omvec\times\bvec{r}$ in pure rotation) and define the joint fluid--solid dissipation functional
\begin{equation}
\label{eq:t5_dtot}
\begin{aligned}
\calD_{\mathrm{tot}}[\vvec] &:= \int_{\Omega} 2\mu\,|e(\vvec)|^2\dd\xvec
  + \min_{\psi=\psi_*+\eta,\;[\eta]\in H_{\mathcal{E}}} \biggl\{
    \int_{\Omega}\sigma|\vvec\times\Bvec_0-\nabla\psi|^2\dd\xvec \\
  &\qquad\quad + \int_{K_{\mathrm{cond}}} (\vvec\times\Bvec_0-\nabla\psi)\cdot\Sigmat_K(\vvec\times\Bvec_0-\nabla\psi)\dd\xvec
    + \calW_{\mathrm{ext}}(\psi)\biggr\},
\end{aligned}
\end{equation}
where either (i) \emph{pure translation} ($\Uvec = U\hat{\bvec{e}}_U\neq\bvec{0}$, $\Omvec=\bvec{0}$) occurs in $\Omega=\R^3\setminus K$ ($\Gamma_{\mathrm{ext}}=\emptyset$, $\calW_{\mathrm{ext}}=0$), or (ii) \emph{pure rotation} ($\Omvec = \omega\hat{\bvec{e}}_\Omega\neq\bvec{0}$, $\Uvec=\bvec{0}$) occurs in $\Omega=\R^3\setminus K$ or in a stationary bounded container $\Omega=\Omega_R\setminus K$ with $\vvec|_{\partial\Omega_R}=\bvec{0}$ and piecewise-regular passive exterior wall functional $\calW_{\mathrm{ext}}(\psi)\ge 0$ on $\Gamma_{\mathrm{ext}}=\partial\Omega_R$. Letting $\bvec{\sigma}_{\mathrm{hyd}} := -pI + 2\mu\,e(\vvec)$ be the hydrodynamic Cauchy stress tensor and $\nvec_{\mathrm{out}}$ the unit normal on $\partial K$ pointing outward from $K$ into $\Omega$, define the \emph{total external mechanical force} and \emph{total external mechanical torque} required to sustain the body's motion (combining hydrodynamic surface traction on $\partial K$ and electromagnetic Lorentz load inside $K$) by
\begin{equation}
\label{eq:t5_loads}
\begin{aligned}
F_D &:= \avg{\left(-\int_{\partial K} \bvec{\sigma}_{\mathrm{hyd}}\nvec_{\mathrm{out}}\dd S - \int_K (\Jvec\times\Bvec_0)\dd\xvec\right)\cdot\hat{\bvec{e}}_U}_t, \\
\tau_D &:= \avg{\left(-\int_{\partial K} \bvec{r}\times(\bvec{\sigma}_{\mathrm{hyd}}\nvec_{\mathrm{out}})\dd S - \int_K \bvec{r}\times(\Jvec\times\Bvec_0)\dd\xvec\right)\cdot\hat{\bvec{e}}_\Omega}_t.
\end{aligned}
\end{equation}
(Note that in aligned translation $\Uvec\parallel\Bvec_0$, $(\Jvec\times\Bvec_0)\cdot\hat{\bvec{e}}_U\equiv 0$, so $F_D$ coincides with the purely hydrodynamic drag; for a rotating conducting body, the solid Lorentz torque is essential and survives even in the vacuum limit $\sigma\to 0^+$.) Consider unforced ($\bvec{f}\equiv\bvec{0}$) finite-dissipation Navier--Stokes--MHD flows satisfying the mechanical energy inequality $F_D U \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ (pure translation, $U>0$) or $\tau_D\omega \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ (pure rotation, $\omega>0$)---which holds with equality for steady unforced $\ReN=0$ exterior Stokes--MHD solutions in the joint viscous--electrical energy space (proved in Step~5.1 without uncontrolled far-field decay assumptions) and for smooth rapidly decaying unforced solutions obeying $\mathcal{T}_k^{-1}\|\vvec(\mathcal{T}_k)\|_{L^2}^2\to 0$ (avoiding the open far-field energy-equality question for general $\dot{H}^1$ exterior Navier--Stokes $D$-solutions). Fix a length $R$ of the body (for a sphere its radius) and set $\Ha := B_0 R\sqrt{\sigma/\mu}$, with $\ReN := UR/\nu$ in translation and $\ReN := \omega R^2/\nu$ in rotation. Let $F_D^{\mathrm{Stokes\text{-}MHD}} := U^{-1}\min\calD_{\mathrm{tot}}$ and, at a given orientation of the body, $\tau_D^{\mathrm{Stokes\text{-}MHD}} := \omega^{-1}\min\calD_{\mathrm{tot}}$, where the minimum runs over the admissible divergence-free fields $\vvec$ with the prescribed rigid motion on $K$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \textbf{Finite-$\ReN$ floor and Stokes--MHD conductivity monotonicity/concavity.}
For pure translation ($\Uvec\neq\bvec{0}$, $\Omvec=\bvec{0}$) and every $\ReN\ge 0$, $F_D(\ReN,\Ha)U \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t \ge F_D^{\mathrm{Stokes\text{-}MHD}}(\Ha)U$, with $F_D^{\mathrm{Stokes\text{-}MHD}}$ monotone nondecreasing and concave in $\Sigmat_K$ on any fixed piecewise-regular conducting geometry $K_{\mathrm{cond}}$. For pure rotation ($\Omvec\neq\bvec{0}$, $\Uvec=\bvec{0}$), at each instant $t$ with body orientation $\theta(t)$ we have $\calD_{\mathrm{tot}}[\vvec(t);\theta(t)] \ge \tau_D^{\mathrm{Stokes\text{-}MHD}}(\theta(t),\Ha)\,\omega$, whence linear time averaging gives the orbit-averaged floor $\tau_D(\ReN,\Ha) \ge \avg{\tau_D^{\mathrm{Stokes\text{-}MHD}}(\theta(t),\Ha)}_t$ (without requiring cross-geometry convexity). This floor reduces to a single time-independent constant $\tau_D^{\mathrm{Stokes\text{-}MHD}}(\Ha)$ whenever the body geometry $K$, the spatial conductivity distribution $\Sigmat_K$, and the exterior domain/wall data $\calW_{\mathrm{ext}}$ are rotationally invariant about $\Omvec$ (for instance, an axisymmetric body with spatially rotationally invariant $\Sigmat_K$, such as uniform isotropic conductivity, in unbounded fluid or a coaxial axisymmetric container, or any body in unbounded fluid when $\Omvec\parallel\Bvec_0$). For each fixed orientation $\theta$, $\tau_D^{\mathrm{Stokes\text{-}MHD}}(\theta,\Ha)$ (and hence its orbit average) is monotone nondecreasing and concave in $\Sigmat_K$ on fixed $K_{\mathrm{cond}}$.
\item \textbf{Universal finite-$\ReN$ 3D Ludford-column drag floor matching strong-field creeping asymptotics (arbitrary 3D Lipschitz obstacles and zero-thickness disks).}
For pure aligned translation $\Uvec = U\evec_z \parallel \Bvec_0 = B_0\evec_z$ ($\Omvec=\bvec{0}$):
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Arbitrary compact piecewise-regular 3D Lipschitz obstacles:} For \emph{every} compact Lipschitz obstacle $K\subset\R^3$ with \emph{arbitrary} piecewise-regular conductivity $\Sigmat_K\succeq 0$ (including arbitrary non-convex, disconnected, composite, or electrically insulating $\Sigmat_K\equiv 0$ bodies), letting $A_{\max} := \operatorname*{ess\,sup}_{z_0\in\R}\calH^2(K\cap\{z=z_0\})$, every $\ReN\ge 0$ and $\Ha>0$ (and trivially $\Ha=0$, where $F_D\ge 0$) obeys
\begin{equation}
\label{eq:t5_ludford}
F_D(\ReN,\Ha) \ge 2\sqrt{\mu\sigma}\,B_0\,U\,A_{\max},
\end{equation}
whose universal prefactor $2$ matches the exact leading large-$\Ha$ creeping-flow constant $2\sqrt{\mu\sigma}B_0 U A_{\max}$ of Chester~\cite{Chester1961} for standard aligned spheres and spheroids (where Chester's circumscribing-cylinder cross-sectional area coincides with $A_{\max}$; general non-convex bodies of revolution require separate geometric identification) at $\ReN=0$ while holding across all $\ReN\ge 0$ and arbitrary 3D geometries without symmetry or conductivity restrictions.
\item \emph{Zero-thickness smooth flat disk (slit-domain formulation):} Separately from the 3D Lipschitz class above, let $K=D\times\{0\}$ be a smooth bounded 2D disk in the slit exterior domain $\Omega_{\mathrm{slit}} := \R^3\setminus(D\times\{0\})$, with $\vvec\in\dot{H}^1_{\mathrm{div}}(\R^3;\R^3)$ obeying the two-sided $H^{1/2}$ trace condition $\vvec|_{D\times\{0^\pm\}}=U\evec_z$, slit-domain electrical potential $\phi\in H^1_{\mathrm{loc}}(\Omega_{\mathrm{slit}})$ satisfying $\vvec\times\Bvec_0-\nabla\phi\in L^2(\Omega_{\mathrm{slit}})$ (allowing independent upper/lower traces across $D\times\{0^\pm\}$ when insulating, or matched traces when conducting), and two-sided traction drag $F_D := \avg{\int_D \bigl[(\bvec{\sigma}_{\mathrm{hyd}}\evec_z)|_{z=0^-} - (\bvec{\sigma}_{\mathrm{hyd}}\evec_z)|_{z=0^+}\bigr]\cdot\evec_z\dd A}_t$ obeying $F_D U \ge \avg{\int_{\Omega_{\mathrm{slit}}}(2\mu|e(\vvec)|^2 + \sigma|\vvec\times\Bvec_0-\nabla\phi|^2)\dd\xvec}_t$. Then for every $\ReN\ge 0$ and $\Ha>0$ (and trivially $\Ha=0$), $F_D(\ReN,\Ha) \ge 2\sqrt{\mu\sigma}\,B_0\,U\,\calH^2(D)$, matching the exact leading large-$\Ha$ broadside circular-disk asymptote of Chester and Moore~\cite{ChesterMoore1961} ($F_D/F_{\mathrm{s}}\sim\pi\Ha/8$ with the Stokes drag $F_{\mathrm{s}}=16\mu UR$ of a disk of radius $R$).
\end{enumerate}
\item \textbf{Sufficient domain-monotonicity criteria (Stokes--MHD floor).}
For pure translation ($\Omvec=\bvec{0}$), if $K_1\subseteq K_2$ and either (i) $\Uvec\parallel\Bvec_0$ with $\Sigmat_{K_1}\preceq\Sigmat_{K_2}$ on $K_1$ and $\Sigmat_{K_2}\succeq\sigma I$ on $K_2\setminus K_1$, or (ii) matched conductivity $\Sigmat_{K_1}=\Sigmat_{K_2}=\sigma I$ at arbitrary angle $\angle(\Uvec,\Bvec_0)$, then $F_D^{\mathrm{Stokes\text{-}MHD}}(K_1)\le F_D^{\mathrm{Stokes\text{-}MHD}}(K_2)$. By contrast, for transverse flow ($\Uvec\perp\Bvec_0$) around insulating bodies ($\sigma_K=0$), enlarging $K_1\subseteq K_2$ removes conducting fluid inside $K_2\setminus K_1$, so the primal extension comparison fails (without asserting a proved reversal of domain monotonicity).
\item \textbf{Galilean-invariant EMF-curl contrast: zero-Joule 2D cylinder flow versus $\Omega(\Ha^2)$ conducting-sphere rotational eddy-current torque.}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For pure translation at any angle ($\nabla\times(\Uvec\times\Bvec_0)\equiv\bvec{0}$) or aligned rotation $\Omvec\parallel\Bvec_0$ ($\nabla\times((\Omvec\times\bvec{r})\times\Bvec_0)\equiv\bvec{0}$), internal induced EMFs are locally exact gradients. As a separate two-dimensional planar example outside the 3D bounded-body $\dot{H}^1(\R^3)$ setting of Parts~(a)--(c), for transverse flow ($\Uvec\perp\Bvec_0$) past an infinite circular cylinder aligned with $\Bvec_0$ in unbounded fluid---even perfectly conducting ($\sigma_K=\infty$)---2D potential flow (as well as any 2D no-slip streamfunction flow $\uvec'_h=\nabla_h^\perp\Psi$ with $\Psi|_{r=R}=0$) achieves $\Jvec'\equiv\bvec{0}$ identically everywhere. (For aligned rotation $\Omvec\parallel\Bvec_0$ of a conducting body inside a \emph{conducting} outer container, however, current loops closing through the fluid onto the stationary outer conductor can still produce $\Omega(\omega^2 B_0^2)$ dissipation.)
\item For oblique or transverse rotation ($\Omvec\times\Bvec_0\neq\bvec{0}$, angle $\alpha=\angle(\Omvec,\Bvec_0)$) of a rigid conducting sphere $K=B_R$ of volume $V_K := \frac{4}{3}\pi R^3$ and finite uniform conductivity $\sigma_K\in(0,\infty)$, $\nabla\times((\Omvec\times\bvec{r})\times\Bvec_0) = \Omvec\times\Bvec_0\neq\bvec{0}$ forces closed internal eddy currents and yields, for every $\ReN\ge 0$, every exterior fluid conductivity $\sigma > 0$, and every passive exterior container BC $\calW_{\mathrm{ext}}\ge 0$, the internal eddy-current torque floor (extending the vacuum sphere eddy-current torque of Landau--Lifshitz--Pitaevskii~\cite[Ch.~VII, \S\S59, 63]{LandauLifshitz1984} to arbitrary coupled fluid environments)
\begin{equation}
\label{eq:t5_rot}
\tau_D(\ReN,\Ha) \ge \frac{2\pi}{15}\,\sigma_K\,\omega\,B_0^2\,R^5\sin^2\alpha = \frac{1}{10}\,\sigma_K\,\omega\,B_0^2\,V_K\,R^2\sin^2\alpha,
\end{equation}
whose internal-Joule contribution is attained exactly by the isolated conducting sphere in the vacuum limit $\sigma\to 0^+$ (giving the exact unbounded-fluid creeping torque $\tau_D = 8\pi\mu\omega R^3 + \frac{2\pi}{15}\sigma_K\omega B_0^2 R^5\sin^2\alpha$ at $\ReN=0$ in $\Omega=\R^3\setminus\overline{B_R}$; inside a finite passive container $\Omega_R\setminus\overline{B_R}$ the hydrodynamic Stokes torque strictly exceeds $8\pi\mu\omega R^3$, whereas the internal Joule lower bound~\eqref{eq:t5_rot} remains valid in every passive container). In particular, rewriting~\eqref{eq:t5_rot} in power form $\tau_D\omega \ge \frac{2\pi}{15}\sigma_K R^5|\Omvec\times\Bvec_0|^2$: at fixed $R>0$ and fixed nonzero rotational curl $\Omvec\times\Bvec_0\neq\bvec{0}$, the rotational braking power diverges at least linearly, $\tau_D\omega = \Omega(\sigma_K)\to\infty$ as $\sigma_K\to\infty$; and at fixed $R>0$, fixed angular speed $\omega=|\Omvec|>0$, and fixed nonzero $\Omvec\times\Bvec_0\neq\bvec{0}$ (in particular, fixed body motion $\Omvec$ and field $\Bvec_0$ with $\Omvec\times\Bvec_0\neq\bvec{0}$), the resisting torque itself obeys the formal inductionless-model one-sided divergence $\tau_D = \Omega(\sigma_K)\to\infty$ at least linearly as $\sigma_K\to\infty$ (whereas fixing $\Omvec\times\Bvec_0$ alone while allowing $\omega\sim\sqrt{\sigma_K}\to\infty$ permits $\tau_D = O(\sqrt{\sigma_K})$; note also that taking $\sigma_K\to\infty$ at fixed $\omega, R$ eventually exits the small-solid-magnetic-Reynolds-number regime $\Rm_K=\mu_0\sigma_K\omega R^2\ll 1$, and no matching linear upper bound is asserted for arbitrary finite-$\ReN$ coupled fluid--solid flows).
\end{enumerate}
\end{enumerate}
\end{theorem}

\section{The variational principle for the electric current}
\label{sec:engine}

Theorems~\ref{thm:rbmc}(a), \ref{thm:duct}, \ref{thm:twod}, and~\ref{thm:obstacle} rest on the exact primal--dual saddle-point structure of the inductionless Joule and viscous dissipation functionals~\eqref{eq:joule_total_def}. Theorems~\ref{thm:rbmc}(b),(c) and~\ref{thm:friction} use in addition the operator and background-flow arguments of Steps~1.5--1.8 and~3.1--3.4.

\begin{lemma}[Exact Joint Primal--Dual Characterization of 3D Joule and Total Dissipation]
\label{lem:primal_dual}
Let $\Omega$ be any of the geometries in Section~\ref{sec:governing} with optional bounded rigid obstacle $K = \overline{K_{\mathrm{cond}}}\cup\overline{K_{\mathrm{ins}}}$ in the piecewise-regular class (set $K=\emptyset$ in Theorems~\ref{thm:rbmc}--\ref{thm:twod}), active conducting domain $D_{\mathrm{cond}} := (\Omega\cup K)\setminus\overline{K_{\mathrm{ins}}}$, external boundary $\Gamma_{\mathrm{ext}} := \partial(\Omega\cup K)$ strictly separated from $\partial K$, complete Hilbert quotient potential space $H_{\mathcal{E}}$, affine finite-energy class $V_\phi(\uvec) = \{\psi_*+\eta : [\eta]\in H_{\mathcal{E}}\}$ ($\psi_*=0$ on bounded/periodic domains; canonical $\psi_*\in\dot{W}^{1,6}(\R^3)$ on $\Omega=\R^3\setminus K$), and closed passive external wall functional $\calW_{\mathrm{wall}}(\psi)\ge 0$ acting exclusively on $\Gamma_{\mathrm{ext}}$ ($\calW_{\mathrm{wall}}\equiv 0$ on $\Omega=\R^3\setminus K$). Let $\Sigma(\xvec)$ denote $\sigma I$ on $\Omega$ and $\Sigmat_K(\xvec)$ on $K_{\mathrm{cond}}$. For every divergence-free $\uvec\in H^1(\Omega;\R^3)$ (extended rigidly throughout $K$ on bounded containers $\Omega=\Omega_R\setminus K$, or $\uvec\in\dot{H}^1(\R^3;\R^3)$ with rigid-body motion on $K$ and finite joint dissipation in exterior domains), the weak Ohm--Poisson problem admits a unique potential equivalence class $[\eta_{\min}]\in H_{\mathcal{E}}$ and a unique physical current $\Jvec_{\min}\in L^2(D_{\mathrm{cond}};\Sigma^{-1})$ (extended by $\bvec{0}$ on $K_{\mathrm{ins}}$) satisfying:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \textbf{Joint Dirichlet--Ohm primal principle:}
\begin{equation}
\label{eq:lem_primal}
\calJ_{\mathrm{tot}}[\uvec] = \min_{\psi=\psi_*+\eta,\;[\eta]\in H_{\mathcal{E}}} \left\{
  \int_{D_{\mathrm{cond}}} (\uvec\times\Bvec_0 - \nabla\psi)\cdot\Sigma(\uvec\times\Bvec_0 - \nabla\psi)\dd\xvec
  + \calW_{\mathrm{wall}}(\psi) \right\}.
\end{equation}
\item \textbf{Exact Hilbert Thomson dual:} Define the wall-and-cut Legendre conjugate on $\Gamma_{\mathrm{ext}}$ by
\begin{equation}
\label{eq:lem_wstar}
\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}}) := \sup_{\psi = \psi_{\mathrm{per}} - \bvec{E}_h\cdot\xvec_h \in V_\phi} \left\{
  2\int_{\Gamma_{\mathrm{ext}}} (\Jvec_{\mathrm{t}}\cdot\nvec)\psi_{\mathrm{per}}\dd S
  - 2\bvec{E}_h\cdot\int_\Omega \Jvec_{\mathrm{t},h}\dd\xvec
  - \calW_{\mathrm{wall}}(\psi) \right\}
\end{equation}
(where $\int_{\Gamma_{\mathrm{ext}}}(\Jvec_{\mathrm{t}}\cdot\nvec)\psi_{\mathrm{per}}\dd S$ denotes the canonical $H^{-1/2}(\Gamma_{\mathrm{ext}})$--$H^{1/2}(\Gamma_{\mathrm{ext}})$ normal-trace pairing $\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\psi_{\mathrm{per}}\dd\xvec$, reducing to the literal surface integral for all piecewise-smooth currents constructed below; setting $\bvec{E}_h=\bvec{0}$ on non-periodic or short-circuit domains, and $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}}):=0$ on $\Omega=\R^3\setminus K$ where $\Gamma_{\mathrm{ext}}=\emptyset$), and define the Hilbert-admissible current space $\calA_J^{\mathrm{Hilb}}$ as all $\Jvec_{\mathrm{t}}\in L^2(D_{\mathrm{cond}};\Sigma^{-1})$ (extended by $\bvec{0}$ on $K_{\mathrm{ins}}$) satisfying weak divergence-freeness $\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\eta\dd\xvec = 0$ for all $[\eta]\in H_{\mathcal{E}}$ with $\eta|_{\Gamma_{\mathrm{ext}}}=0$ and $\bvec{E}_h=\bvec{0}$ (hence $\nabla\cdot\Jvec_{\mathrm{t}}=0$ across $\Omega\cup K_{\mathrm{cond}}$, normal-current continuity $[\Jvec_{\mathrm{t}}\cdot\nvec]_{\partial K_{\mathrm{cond}}\cap\partial\Omega}=0$, and $\Jvec_{\mathrm{t}}\cdot\nvec=0$ on $\partial K_{\mathrm{ins}}$) with $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})<\infty$. Writing $\bm{E}_* := \uvec\times\Bvec_0 - \nabla\psi_*\in L^2(D_{\mathrm{cond}};\Sigma)$ ($\bm{E}_*=\uvec\times\Bvec_0$ when $\psi_*=0$),
\begin{equation}
\label{eq:lem_dual}
\calJ_{\mathrm{tot}}[\uvec] = \sup_{\Jvec_{\mathrm{t}}\in\calA_J^{\mathrm{Hilb}}} \left\{
  2\int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot\bm{E}_*\dd\xvec
  - \int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot\Sigma^{-1}\Jvec_{\mathrm{t}}\dd\xvec
  - \calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}}) \right\},
\end{equation}
attained literally at $\Jvec_{\mathrm{t}}=\Jvec_{\min}\in\calA_J^{\mathrm{Hilb}}$. In particular, in horizontally periodic open-circuit layers with thin conducting walls ($\calW_{\mathrm{wall}}(\psi)=\int_{\Gamma_{\mathrm{ext}}}\sigma_w t_w|\nabla_S\psi|^2\dd S$), any paired fluid--wall current $(\Jvec_{\mathrm{t}},\jvec_{\mathrm{t},w})$ satisfying $\nabla_S\cdot\jvec_{\mathrm{t},w}=\Jvec_{\mathrm{t}}\cdot\nvec$ on $\Gamma_{\mathrm{ext}}$ and combined zero net current $\int_\Omega\Jvec_{\mathrm{t},h}\dd\xvec + \int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w,h}\dd S = \bvec{0}$ cancels the periodic-cut affine work term identically ($2\bvec{E}_h\cdot(\int_\Omega\Jvec_{\mathrm{t},h}+\int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w,h})=0$) and obeys $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})\le \int_{\Gamma_{\mathrm{ext}}}(\sigma_w t_w)^{-1}|\jvec_{\mathrm{t},w}|^2\dd S$ (and analogously for thick walls).
\item \textbf{Thomson lower bound for $L^2\cap L^{6/5}$ / compactly supported test currents and multiplicative Cauchy--Schwarz floor:}
Every weakly divergence-free test current $\Jvec_{\mathrm{t}}\in L^2(\Omega\cup K)$ (and $\Jvec_{\mathrm{t}}\in L^2\cap L^{6/5}(\R^3)$, in particular compactly supported in $L^2(\R^3)$, on $\Omega=\R^3\setminus K$) vanishing a.e.\ on $K_{\mathrm{ins}}$ with $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})<\infty$ belongs to $\calA_J^{\mathrm{Hilb}}$, obeys $\int_{\R^3}\Jvec_{\mathrm{t}}\cdot\nabla\psi_*\dd\xvec = 0$ on $\Omega=\R^3\setminus K$, and therefore yields the lower bound
\begin{equation}
\label{eq:lem_dual_lb}
\calJ_{\mathrm{tot}}[\uvec] \ge
  2\int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot(\uvec\times\Bvec_0)\dd\xvec
  - \int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot\Sigma^{-1}\Jvec_{\mathrm{t}}\dd\xvec
  - \calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}}).
\end{equation}
Moreover, whenever $\Jvec_{\mathrm{t}}\cdot\nvec = 0$ on $\Gamma_{\mathrm{ext}}$ (and $\int_\Omega\Jvec_{\mathrm{t},h}\dd\xvec=\bvec{0}$ in periodic open-circuit layers), $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})=0$ for \emph{every} passive external wall BC and scaling $\Jvec_{\mathrm{t}}\mapsto\alpha\Jvec_{\mathrm{t}}$ yields the multiplicative Cauchy--Schwarz floor
\begin{equation}
\label{eq:lem_cs}
\left(\int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot(\uvec\times\Bvec_0)\dd\xvec\right)^2
\le \calJ_{\mathrm{tot}}[\uvec] \int_{D_{\mathrm{cond}}} \Jvec_{\mathrm{t}}\cdot\Sigma^{-1}\Jvec_{\mathrm{t}}\dd\xvec.
\end{equation}
\end{enumerate}
Consequently, $\calD_{\mathrm{tot}}[\uvec] = \int_\Omega 2\mu|e(\uvec)|^2\dd\xvec + \calJ_{\mathrm{tot}}[\uvec]$ is convex and weakly lower semicontinuous in $\uvec$.
\end{lemma}

\begin{proof}
\emph{Step 1 (Primal optimality on $H_{\mathcal{E}}$).} Writing $\psi=\psi_*+\eta$ with $[\eta]\in H_{\mathcal{E}}$, the primal objective in~\eqref{eq:lem_primal} equals $q_{\mathcal{E}}([\eta]) - 2\ell_*([\eta]) + Q_0$, where $q_{\mathcal{E}}([\eta]) = \|[\eta]\|_{H_{\mathcal{E}}}^2$ is coercive on the complete Hilbert space $H_{\mathcal{E}}$ (because $\sigma>0$ and $\Sigmat_K\succeq c_0 I$ on $K_{\mathrm{cond}}$) and $\ell_*([\eta]) := \int_{D_{\mathrm{cond}}}(\Sigma\bm{E}_*)\cdot\nabla\eta\dd\xvec$ is continuous on $H_{\mathcal{E}}$ (note $\calW_{\mathrm{wall}}(\psi_*)=0$ whenever $\psi_*\neq 0$). By the Riesz representation theorem, there is a unique minimizer $[\eta_{\min}]\in H_{\mathcal{E}}$ satisfying
\begin{equation}
\label{eq:lem_el}
\int_{D_{\mathrm{cond}}} \Jvec_{\min}\cdot\nabla\delta\eta\dd\xvec = \mathcal{B}_{\mathrm{wall}}(\phi_{\min},\delta\eta) \qquad \forall\,[\delta\eta]\in H_{\mathcal{E}},
\end{equation}
where $\Jvec_{\min} := \Sigma(\bm{E}_* - \nabla\eta_{\min})\in L^2(D_{\mathrm{cond}};\Sigma^{-1})$ and $\mathcal{B}_{\mathrm{wall}}$ is the symmetric bilinear form associated with $\calW_{\mathrm{wall}}$. Taking $\delta\eta$ supported in $D_{\mathrm{cond}}$ with $\delta\eta|_{\Gamma_{\mathrm{ext}}}=0$ and $\bvec{E}_h=\bvec{0}$ shows $\Jvec_{\min}\in\calA_J^{\mathrm{Hilb}}$ (and taking $\delta\eta=\phi_{\min}$ on bounded/periodic domains shows $\calW_{\mathrm{wall}}^*(\Jvec_{\min})=\calW_{\mathrm{wall}}(\phi_{\min})<\infty$).

\emph{Step 2 (Exact Hilbert Thomson dual and periodic-cut affine work).} For any $\Jvec_{\mathrm{t}}\in\calA_J^{\mathrm{Hilb}}$, substituting $\bm{E}_* = \Sigma^{-1}\Jvec_{\min} + \nabla\eta_{\min}$ and completing the square in $L^2(D_{\mathrm{cond}};\Sigma^{-1})$ gives
\begin{align*}
&2\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\bm{E}_*\dd\xvec - \int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\Sigma^{-1}\Jvec_{\mathrm{t}}\dd\xvec \\
&\quad = \int_{D_{\mathrm{cond}}}\Jvec_{\min}\cdot\Sigma^{-1}\Jvec_{\min}\dd\xvec
  - \int_{D_{\mathrm{cond}}}(\Jvec_{\min}-\Jvec_{\mathrm{t}})\cdot\Sigma^{-1}(\Jvec_{\min}-\Jvec_{\mathrm{t}})\dd\xvec
  + 2\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\eta_{\min}\dd\xvec.
\end{align*}
On $\Omega=\R^3\setminus K$ ($\Gamma_{\mathrm{ext}}=\emptyset$, $\calW_{\mathrm{wall}}\equiv 0$), $\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\eta_{\min}\dd\xvec = 0$ by definition of $\calA_J^{\mathrm{Hilb}}$, giving the upper bound $\le \calJ_{\mathrm{tot}}[\uvec]$ with literal equality at $\Jvec_{\mathrm{t}}=\Jvec_{\min}\in\calA_J^{\mathrm{Hilb}}$ (zero approximation required). On bounded or horizontally periodic domains ($\psi_*=0$, $\eta_{\min}=\phi_{\min}=\phi_{\min,\mathrm{per}}-\bvec{E}_{h,\min}\cdot\xvec_h$), integrating by parts across $D_{\mathrm{cond}}$ cancels the internal interface $\partial K_{\mathrm{cond}}\cap\partial\Omega$ via $[\Jvec_{\mathrm{t}}\cdot\nvec]=0$ and leaves exclusively the external boundary and periodic-cut terms:
\begin{align*}
2\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\phi_{\min}\dd\xvec
  &= 2\int_{\Gamma_{\mathrm{ext}}}(\Jvec_{\mathrm{t}}\cdot\nvec)\phi_{\min,\mathrm{per}}\dd S
    - 2\bvec{E}_{h,\min}\cdot\int_\Omega \Jvec_{\mathrm{t},h}\dd\xvec \\
  &\le \calW_{\mathrm{wall}}(\phi_{\min}) + \calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})
\end{align*}
by~\eqref{eq:lem_wstar}, with equality at $\Jvec_{\mathrm{t}}=\Jvec_{\min}$ by~\eqref{eq:lem_el} (since $\psi\mapsto 2\mathcal{B}_{\mathrm{wall}}(\phi_{\min},\psi)-\calW_{\mathrm{wall}}(\psi)$ attains its maximum $\calW_{\mathrm{wall}}(\phi_{\min})$ at $\psi=\phi_{\min}$). In horizontally periodic open-circuit thin-wall layers, any paired wall current $\jvec_{\mathrm{t},w}$ obeying $\nabla_S\cdot\jvec_{\mathrm{t},w}=\Jvec_{\mathrm{t}}\cdot\nvec$ on $\Gamma_{\mathrm{ext}}$ and $\int_\Omega\Jvec_{\mathrm{t},h}+\int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w,h}=\bvec{0}$ satisfies $2\int_{\Gamma_{\mathrm{ext}}}(\Jvec_{\mathrm{t}}\cdot\nvec)\psi_{\mathrm{per}}\dd S - 2\bvec{E}_h\cdot\int_\Omega\Jvec_{\mathrm{t},h}\dd\xvec = -2\int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w}\cdot\nabla_S\psi\dd S - 2\bvec{E}_h\cdot\bigl(\int_\Omega\Jvec_{\mathrm{t},h}+\int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w,h}\bigr) = -2\int_{\Gamma_{\mathrm{ext}}}\jvec_{\mathrm{t},w}\cdot\nabla_S\psi\dd S$, whence completing the square against $\int_{\Gamma_{\mathrm{ext}}}\sigma_w t_w|\nabla_S\psi|^2\dd S$ yields $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})\le\int_{\Gamma_{\mathrm{ext}}}(\sigma_w t_w)^{-1}|\jvec_{\mathrm{t},w}|^2\dd S$.

\emph{Step 3 ($L^2\cap L^{6/5}$ exterior admissibility, Cauchy--Schwarz floor, and primal weak l.s.c.).} On $\Omega=\R^3\setminus K$, let $\Jvec_{\mathrm{t}}\in L^2\cap L^{6/5}(\R^3;\R^3)$ be weakly divergence-free on $\R^3$ and vanish a.e.\ on $K_{\mathrm{ins}}$. Because $\overline{K_{\mathrm{ins}}}$ is a finite union of pairwise disjoint closed Lipschitz subdomains, $D_{\mathrm{cond}}=\R^3\setminus\overline{K_{\mathrm{ins}}}$ is Lipschitz, so every $\eta\in\dot{H}^1(D_{\mathrm{cond}})$ extends via Stein's extension operator on a ball $B_R\supset\overline{K_{\mathrm{ins}}}$ to $\tilde{\eta}\in\dot{H}^1(\R^3)$. For any $f\in\dot{W}^{1,q}(\R^3)$ ($q\in\{2,6\}$), letting $\chi\in C_c^\infty(B_2)$ satisfy $\chi|_{B_1}\equiv 1$ and $f_R := |A_R|^{-1}\int_{A_R} f$ on the annulus $A_R=\{R<|\xvec|<2R\}$, the rescaled Poincar\'e--Wirtinger inequality $\|f-f_R\|_{L^q(A_R)}\le C_q R\|\nabla f\|_{L^q(A_R)}$ gives $\|\nabla[\chi(\xvec/R)(f-f_R)]-\nabla f\|_{L^q(\R^3)} \le \|\nabla f\|_{L^q(|\xvec|>R)} + C'_q\|\nabla f\|_{L^q(A_R)}\to 0$ as $R\to\infty$; mollification thus approximates both $\nabla\tilde{\eta}$ in $L^2(\R^3)$ and $\nabla\psi_*$ in $L^6(\R^3)$ by gradients of $C_c^\infty(\R^3)$ functions. Passing to the limit yields both $\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\nabla\eta\dd\xvec = \int_{\R^3}\Jvec_{\mathrm{t}}\cdot\nabla\tilde{\eta}\dd\xvec = 0$ (so $\Jvec_{\mathrm{t}}\in\calA_J^{\mathrm{Hilb}}$) and $\int_{\R^3}\Jvec_{\mathrm{t}}\cdot\nabla\psi_*\dd\xvec = 0$ (so $\int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot\bm{E}_* = \int_{D_{\mathrm{cond}}}\Jvec_{\mathrm{t}}\cdot(\uvec\times\Bvec_0)$), proving~\eqref{eq:lem_dual_lb}. When $\Jvec_{\mathrm{t}}\cdot\nvec=0$ on $\Gamma_{\mathrm{ext}}$ (and $\int_\Omega\Jvec_{\mathrm{t},h}=\bvec{0}$ in periodic open-circuit layers),~\eqref{eq:lem_wstar} gives $\calW_{\mathrm{wall}}^*(\Jvec_{\mathrm{t}})=\sup_\psi\{-\calW_{\mathrm{wall}}(\psi)\}=0$ and scaling $\Jvec_{\mathrm{t}}\mapsto\alpha\Jvec_{\mathrm{t}}$ yields~\eqref{eq:lem_cs}.

Finally, $\calJ_{\mathrm{tot}}[\uvec]$ is convex as the partial infimum of a jointly convex quadratic functional in $(\uvec,\psi)$. For weak lower semicontinuity, let $\uvec_n\rightharpoonup\uvec$ weakly in $H^1(\Omega)$ (or $\dot{H}^1(\R^3)$) with $\liminf\calJ_{\mathrm{tot}}[\uvec_n]=M<\infty$, and extract a subsequence achieving $M$ with minimizing currents $\Jvec_n = \Sigma(\uvec_n\times\Bvec_0 - \nabla\phi_n)$ bounded in $L^2(D_{\mathrm{cond}};\Sigma^{-1})$ and converging weakly to some $\Jvec\in L^2(D_{\mathrm{cond}};\Sigma^{-1})$. On bounded/periodic domains, the equivalence classes $[\phi_n]$ are bounded in $H_{\mathcal{E}}$, so $[\phi_n]\rightharpoonup[\phi]$ weakly in $H_{\mathcal{E}}$ and joint weak l.s.c.\ of the primal quadratic form gives $\calJ_{\mathrm{tot}}[\uvec]\le\liminf\calJ_{\mathrm{tot}}[\uvec_n]$. On $\Omega=\R^3\setminus K$, $\uvec_n\times\Bvec_0-\Sigma^{-1}\Jvec_n=\nabla\phi_n$ converges weakly in $L^2_{\mathrm{loc}}(D_{\mathrm{cond}})$ to $\uvec\times\Bvec_0-\Sigma^{-1}\Jvec$, which annihilates every divergence-free $\bvec{\xi}\in C_c^\infty(D_{\mathrm{cond}};\R^3)$; by de Rham's theorem, $\uvec\times\Bvec_0-\Sigma^{-1}\Jvec=\nabla\phi$ for some $\phi\in H^1_{\mathrm{loc}}(D_{\mathrm{cond}})$ (hence admissible with finite energy), and weak l.s.c.\ of the $L^2(D_{\mathrm{cond}};\Sigma^{-1})$ norm gives $\calJ_{\mathrm{tot}}[\uvec]\le\int_{D_{\mathrm{cond}}}\Jvec\cdot\Sigma^{-1}\Jvec\dd\xvec\le\liminf\calJ_{\mathrm{tot}}[\uvec_n]$.
\end{proof}

\section{Proof of Theorem~\ref{thm:rbmc} (3D Rayleigh--B\'enard Magnetoconvection)}
\label{sec:proof_t1}

\begin{proof}[Proof of Theorem~\ref{thm:rbmc}]
We proceed in eight numbered steps matching Parts (a)--(c).

\emph{Step 1.1 (Unimodular-gauge Thomson floor).} Take $\jvec_{\mathrm{t}} := \nabla\times(\chi\evec_z) = (\partial_y\chi, -\partial_x\chi, 0)$ for any horizontally periodic $\chi$ with $\nabla_h\chi\in L^2(\Omega)$ (by density of smooth horizontally periodic $\chi$). Then $\nabla\cdot\jvec_{\mathrm{t}} = 0$ in $\Omega$, $\int_\Omega \jvec_{\mathrm{t},h}\dd\xvec = \bvec{0}$ (admissible in both open- and short-circuit periodic layers), and $\jvec_{\mathrm{t}}\cdot\evec_z = 0$ on $z\in\{0,1\}$, so $\tilde{\calW}_{\mathrm{wall}}^*(\jvec_{\mathrm{t}})=0$ for every passive electrical plate BC. Direct vector algebra gives $\jvec_{\mathrm{t}}\cdot(\uvec\times\bhat) = \uvec\cdot(\bhat\times\jvec_{\mathrm{t}}) = \uvec\cdot(\cos\theta\,\nabla\chi - (\bhat\cdot\nabla\chi)\evec_z)$. Integrating over $\Omega$ with $\nabla\cdot\uvec=0$, horizontal periodicity, and $w|_{z=0,1}=0$ eliminates $\int_\Omega \uvec\cdot\nabla\chi\dd\xvec = 0$ and integrates by parts to $\int_\Omega \jvec_{\mathrm{t}}\cdot(\uvec\times\bhat)\dd\xvec = \int_\Omega \chi(\bhat\cdot\nabla w)\dd\xvec$. Expanding in horizontal Fourier modes $\kvec_h=(k_x,k_y)$ ($k=|\kvec_h|$) and choosing $\hat{\chi}_{\kvec_h}(z) = k^{-2}(\cos\theta\,\partial_z\hat{w}_{\kvec_h} + i k_x\sin\theta\,\hat{w}_{\kvec_h})$ for $\kvec_h\neq\bvec{0}$ ($\hat{\chi}_{\bvec{0}}=0$) yields via Lemma~\ref{lem:primal_dual}:
\[
\frac{1}{|\Omega|}\tilde{\calJ}[\uvec] \ge \sum_{\kvec_h\neq\bvec{0}} \frac{1}{k^2}\int_0^1 \left|\cos\theta\,\partial_z\hat{w}_{\kvec_h} + i k_x\sin\theta\,\hat{w}_{\kvec_h}\right|^2\dd z.
\]
For $\theta\in[0,\pi/2)$, the unimodular phase transformation $\tilde{w}_{\kvec_h}(z) := e^{i k_x(\tan\theta)z}\hat{w}_{\kvec_h}(z)$ satisfies $\cos\theta\,\partial_z\hat{w}_{\kvec_h} + i k_x\sin\theta\,\hat{w}_{\kvec_h} = \cos\theta\,e^{-i k_x(\tan\theta)z}\partial_z\tilde{w}_{\kvec_h}$, establishing~\eqref{eq:t1_unimodular}.

\emph{Step 1.2 (Angular dichotomy and bounded-box restoration).} At $\theta=\pi/2$ ($\bhat=\evec_x$), any 2D roll $\uvec = (0,\partial_z\psi(y,z),-\partial_y\psi(y,z))$ with $\psi|_{z=0,1}=0$ (zero net transverse transport) satisfies $\uvec\times\evec_x = (0,-\partial_y\psi,-\partial_z\psi) = -\nabla\psi$, so $\tilde{\phi}=-\psi$ yields $\jvec\equiv\bvec{0}$ identically for both insulating ($j_z=0$) and grounded perfectly conducting ($\tilde{\phi}|_{z=0,1}=0$) plates. In a bounded box $[0,L_x]\times[0,L_y]\times[0,1]$ with no-slip endwalls at $x\in\{0,L_x\}$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Electrically and thermally insulating (adiabatic) $x$-endwalls:} Take $k_y=2\pi/L_y$ (for fully $y$-periodic BCs) or $k_y=\pi/L_y$ (for adiabatic stress-free impermeable $y$-sidewalls, where $u_y\propto\sin(k_y y)=0$ and $\partial_y\vartheta\propto\sin(k_y y)=0$ on $y\in\{0,L_y\}$), and define the strictly divergence-free, no-slip ($x,z$) 3D trial roll $\uvec = \chi(x)(0,\partial_z\psi,-\partial_y\psi)$ with $\psi(y,z) := \sin(k_y y)\sin^2(\pi z)$, piecewise-linear cutoff $\chi(x) := \min(x/\delta_x,\, 1,\, (L_x-x)/\delta_x)$ ($\delta_x\in(0,L_x/2]$), $x$-independent trial potential $\tilde{\phi}_{\mathrm{tr}} := -\psi(y,z)$ (vanishing on $z\in\{0,1\}$ and unconstrained on electrically insulating $x\in\{0,L_x\}$), and adiabatic temperature $\vartheta(x,y,z) := -\cos(k_y y)\sin(\pi z)$ ($\partial_x\vartheta|_{x=0,L_x}=0$, $\vartheta|_{z=0,1}=0$). Then $\uvec\times\evec_x - \nabla\tilde{\phi}_{\mathrm{tr}} = (0,(1-\chi(x))\partial_y\psi,(1-\chi(x))\partial_z\psi)$ vanishes identically in the bulk $[\delta_x,L_x-\delta_x]$. Exact integration gives $\int_0^{L_x}\chi = L_x-\delta_x \ge L_x/2$, $\int_0^{L_x}\chi^2 \le L_x$, $\int_0^{L_x}(\chi')^2 = 2/\delta_x$, $\int_0^{L_x}(1-\chi)^2 = \tfrac{2}{3}\delta_x$, $\|\nabla\vartheta\|_2^2 = \tfrac{1}{4}L_x L_y(k_y^2+\pi^2)$, and $\int_\Omega w\vartheta\,\dd\xvec = (L_x-\delta_x)L_y\frac{2k_y}{3\pi} \ge \frac{L_x L_y k_y}{3\pi}$, while $\|\nabla\uvec\|_2^2 + Q\tilde{\calJ}[\uvec] \le L_x L_y\bigl[\overline{|\nabla_{yz}\uvec_0|^2} + \overline{|\uvec_0|^2}(\frac{2}{L_x\delta_x} + \frac{2Q\delta_x}{3L_x})\bigr]$. Setting $\delta_x = \min(L_x/2,\sqrt{3/Q})$ (interpreting $\sqrt{3/Q}:=+\infty$, hence $\delta_x=L_x/2$, at $Q=0$) gives $\frac{2}{L_x\delta_x}+\frac{2Q\delta_x}{3L_x} \le \frac{8}{L_x^2} + \frac{4}{\sqrt{3}}\frac{Q^{1/2}}{L_x}$ and hence $\Ra_c \le C(L_y)(1+L_x^{-2}+Q^{1/2}/L_x)$ for all $Q\ge 0$ and $L_x>0$. (For no-slip adiabatic $y$-sidewalls, replacing $\psi$ and $\vartheta$ by $(1-\cos(2\pi y/L_y))\sin^2(\pi z)$ and $-\cos(\pi y/L_y)\sin(\pi z)$ preserves no-slip on all six walls, adiabaticity on the four vertical sidewalls, isothermal plates at $z\in\{0,1\}$, and positive buoyancy pairing $\int_\Omega w\vartheta\,\dd\xvec = +\frac{32}{9\pi}(L_x-\delta_x) > 0$, with the same $L_x,Q$ scaling.)
\item \emph{Isothermal, perfectly conducting $x$-endwalls ($\vartheta|_{x=0,L_x}=0$, $\tilde{\phi}|_{x=0,L_x}=0$):} Expand both $w$ and $\vartheta$ in the complete $L^2$-orthogonal horizontal basis $e_{m,n}(x,y):=\sin(k_x x)Y_n(y)$ ($k_x := m\pi/L_x$, $m\ge 1$), where $Y_n(y)$ is $e^{i 2\pi n y/L_y}$ ($n\in\mathbb{Z}$) in Case~(A) (fully $y$-periodic), $\cos(n\pi y/L_y)$ ($n\ge 0$, adiabatic) or $\sin(n\pi y/L_y)$ ($n\ge 1$, isothermal) in Case~(B) (perfectly conducting $y$-walls, where $j_{\mathrm{t},y}$ is unconstrained), and $\sin(n\pi y/L_y)$ ($n\ge 1$) in Case~(C) (isothermal, electrically insulating $y$-walls, where $j_{\mathrm{t},y}=-\partial_x\chi\propto\sin(n\pi y/L_y)$ vanishes identically on $y\in\{0,L_y\}$). In all three cases, $Y_n(y)$ matches the thermal $y$-BC of $\vartheta$, so $\|\nabla\vartheta\|_2^2 \ge \sum_{m\ge 1,n}(\pi^2+k_x^2+k_y^2)\|\hat{\vartheta}_{m,n}\|_2^2\|e_{m,n}\|_2^2$ holds exactly without assuming any $y$-trace condition on $w$. Taking finite truncations of $\jvec_{\mathrm{t}}=\nabla\times(\chi\evec_z)$ with $\chi = \sum_{m\ge 1,n}\hat{\chi}_{m,n}(z)\cos(k_x x)Y_n(y)$ and $\hat{\chi}_{m,n}(z)=\frac{k_x}{k_x^2+k_y^2}\hat{w}_{m,n}(z)$ satisfies $\tilde{\calW}_{\mathrm{wall}}^*(\jvec_{\mathrm{t}})=0$ and pairs directly pointwise via $\jvec_{\mathrm{t}}\cdot(\uvec\times\evec_x) = (-\partial_x\chi)w$ (requiring no $y$-integration by parts on $w$), yielding $\tilde{\calJ}[\uvec] \ge \sum_{m\ge 1,n}\frac{k_x^2}{k_x^2+k_y^2}\|\hat{w}_{m,n}\|_2^2\|e_{m,n}\|_2^2$ for \emph{all} passive mechanical $y$-wall BCs. Pairing this Joule floor directly with $\|\nabla\vartheta\|_2^2$ by Cauchy--Schwarz and using $\frac{k_x^2+k_y^2}{k_x^2} \le \frac{L_x^2}{\pi^2}(\pi^2+k_x^2+k_y^2)$ ($k_x\ge\pi/L_x$) gives
\[
Q\,\tilde{\calJ}[\uvec]\,\|\nabla\vartheta\|_2^2 \ge \frac{\pi^2 Q}{L_x^2}\left(\int_\Omega w\vartheta\,\dd\xvec\right)^2.
\]
Independently, $w|_{z=0,1}=0$ and $\vartheta|_{z=0,1}=\vartheta|_{x=0,L_x}=0$ supply the vertical--streamwise Poincar\'e viscous floor $\|\nabla\uvec\|_2^2 \ge \|\partial_z w\|_2^2 \ge \pi^2\|w\|_2^2$ and $\|\nabla\vartheta\|_2^2 \ge \|\partial_z\vartheta\|_2^2 + \|\partial_x\vartheta\|_2^2 \ge \pi^2(1+L_x^{-2})\|\vartheta\|_2^2$, whence $\|\nabla\uvec\|_2^2\|\nabla\vartheta\|_2^2 \ge \pi^4(1+L_x^{-2})(\int_\Omega w\vartheta\,\dd\xvec)^2$. Adding both inequalities yields
\[
\Ra_c \ge \frac{\pi^2 Q}{L_x^2} + \pi^4\!\left(1 + \frac{1}{L_x^2}\right) > \frac{\pi^2 Q}{L_x^2}
\]
unconditionally.
\item \emph{Explicit $O(Q^{3/4})$ escape for electrically and thermally insulating $y$-sidewalls:} With $f(x):=\sin^2(\pi x/L_x)$, $h(z):=\sin^2(\pi z)$, and for any strip width $\varepsilon\in(0,L_y]$ the $C^1$, piecewise-smooth bump $g_\varepsilon(y):=\frac{2}{\varepsilon}\sin^2(\pi y/\varepsilon)\mathbf{1}_{[0,\varepsilon]}(y)$ with primitive $G_\varepsilon(y):=-\int_y^\varepsilon g_\varepsilon(s)\dd s$ ($G_\varepsilon(\varepsilon)=0$), define $\uvec:=(-fh'g_\varepsilon,\,0,\,f'hg_\varepsilon)$, $\tilde{\phi}_{\mathrm{tr}}:=f'h G_\varepsilon$, and $\vartheta:=f'(x)\sin(\pi z)$. Then $\nabla\cdot\uvec\equiv 0$, $\uvec=\bvec{0}$ on all six walls, $\tilde{\phi}_{\mathrm{tr}}=\vartheta=0$ on $x\in\{0,L_x\}$ and $z\in\{0,1\}$, $\partial_y\vartheta\equiv 0$, and the $y$-EMF cancels identically: $\uvec\times\evec_x - \nabla\tilde{\phi}_{\mathrm{tr}} = (-f''h G_\varepsilon,\,0,\,-f'h' G_\varepsilon)$. Exact integration yields $\int_0^\varepsilon g_\varepsilon=1$, $\int_0^\varepsilon (g_\varepsilon')^2=2\pi^2\varepsilon^{-3}$, $\int_0^\varepsilon G_\varepsilon^2=(\frac{1}{3}+\frac{5}{8\pi^2})\varepsilon$, and $\varepsilon$-independent buoyancy pairing $\int_\Omega w\vartheta\,\dd\xvec = \frac{2\pi}{3L_x}>0$ alongside $\|\nabla\vartheta\|_2^2 = O(1)$, $\|\nabla\uvec\|_2^2 = O(\varepsilon^{-3})$, and $Q\tilde{\calJ}[\uvec] = O(Q\varepsilon)$. Choosing $\varepsilon = \min(L_y, Q^{-1/4})$ gives $\Ra_c = O(Q^{3/4}) \ll \pi^2 Q/L_x^2$.
\end{enumerate}

\emph{Step 1.3 (All-$\Prn$, all-tilt nonlinear conduction lockout).} Write $T = 1-z+\vartheta$ with $\vartheta|_{z=0,1}=0$ and fix a common convergent subsequence $\mathcal{T}_k\to\infty$ of finite-time averages (Section~\ref{sec:governing}). Standard thermal and Leray--Hopf kinetic--Joule energy balances give $\avg{|\nabla\vartheta|^2} = \Nu-1 = \avg{w\vartheta}$ and $\avg{|\nabla\uvec|^2} + \frac{Q}{|\Omega|}\avg{\tilde{\calJ}[\uvec]}_t \le \Ra(\Nu-1)$ (where linearity of $\avg{\cdot}$ holds along $\mathcal{T}_k$). Orthogonal poloidal--toroidal decomposition gives $|\Omega|^{-1}\|\nabla\uvec\|_2^2 \ge \sum_{\kvec_h\neq\bvec{0}}\int_0^1 (k^2|\hat{w}|^2 + 2|\partial_z\hat{w}|^2 + k^{-2}|\partial_z^2\hat{w}|^2)\dd z$ at each instant $t$; combining with~\eqref{eq:t1_unimodular}, 1D Poincar\'e ($\|\partial_z\tilde{w}\|_2^2 \ge \pi^2\|\hat{w}\|_2^2$, $\|\partial_z\hat{w}\|_2^2\ge\pi^2\|\hat{w}\|_2^2$, $\|\partial_z^2\hat{w}\|_2^2\ge\pi^4\|\hat{w}\|_2^2$), and summing before taking the linear limit $\avg{\cdot}_t$ yields
\[
\Ra\,\avg{w\vartheta} \ge \sum_{\kvec_h\neq\bvec{0}} \frac{(\pi^2+k^2)^2 + \pi^2 Q_{\mathrm{eff}}}{k^2}\avg{\|\hat{w}_{\kvec_h}\|_2^2}_t.
\]
Let $\bar{\vartheta}(z,t)$ denote the horizontal mean of $\vartheta$. Testing the weak advection--diffusion equation against any $z$-only $\varphi(z)\in C^\infty_c(0,1)$ and averaging on $[0,\mathcal{T}_k]$ yields $\avg{-\partial_z\bar{\vartheta}(z)}_{t,\mathcal{T}_k} = \avg{w\vartheta}_{\mathcal{T}_k} - \avg{\overline{w\vartheta}_h(z)}_{t,\mathcal{T}_k} + O(\mathcal{T}_k^{-1})$ a.e.\ on $(0,1)$ (integrating over $[0,1]$ using $\bar{\vartheta}(0,t)=\bar{\vartheta}(1,t)=0$). Integrating over $z\in[0,\delta]$ ($\delta\in(0,\tfrac{1}{2}]$) and applying 1D Poincar\'e ($\|f\|_{L^2(0,\delta)}\le\frac{2\delta}{\pi}\|\partial_z f\|_{L^2(0,\delta)}$) to both $w|_{z=0}=0$ and $\vartheta|_{z=0}=0$ yields $|\int_0^\delta\avg{\overline{w\vartheta}_h}_{t,\mathcal{T}_k}\dd z| \le \frac{4\delta^2}{\pi^2}\sqrt{\Ra}(\avg{w\vartheta}_{\mathcal{T}_k}+O(\mathcal{T}_k^{-1}))$, whereas $|\int_0^\delta\avg{-\partial_z\bar{\vartheta}}_{t,\mathcal{T}_k}\dd z| \le \delta^{1/2}\avg{|\partial_z\bar{\vartheta}|^2}_{\mathcal{T}_k}^{1/2}$. Setting $\delta=\min(\frac{1}{2},\frac{\pi^2}{8\sqrt{\Ra}})$ and passing to $\mathcal{T}_k\to\infty$ gives $\avg{|\partial_z\bar{\vartheta}|^2} \ge \frac{\delta}{4}(\Nu-1)^2 > 0$ strictly whenever $\Nu>1$ (requiring neither boundary-derivative regularity nor $L^\infty$ bounds on $T$), whence $\avg{|\nabla\vartheta|^2} > \sum_{\kvec_h\neq\bvec{0}}(\pi^2+k^2)\avg{\|\hat{\vartheta}_{\kvec_h}\|_2^2}_t$ strictly. Cauchy--Schwarz across $(\kvec_h\neq\bvec{0}, t)$ then gives $\avg{w\vartheta}^2 < \frac{\Ra}{\Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}})}\avg{w\vartheta}\avg{|\nabla\vartheta|^2} = \frac{\Ra}{\Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}})}\avg{w\vartheta}^2$, a contradiction for all $\Ra \le \Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}})$. Hence $\Nu = 1$, proving~\eqref{eq:t1_lockout}.

\emph{Step 1.4 (Uniform discrete-lattice proof of the pure energy-budget quadratic barrier).} Combining the thermal variance balance with $b/\Ra$ times the global kinetic--Joule energy balance $\avg{|\nabla\uvec|^2} + \frac{Q}{|\Omega|}\avg{\tilde{\calJ}[\uvec]}_t \le \Ra(\Nu-1)$ ($b\in(0,\tfrac{1}{2}]$) for a piecewise background profile $\tau(z)$ ($\tau(0)=1$, $\tau(1)=0$, $\tau'=-M$ on $[0,\delta]$ with $M\ge (2\delta)^{-1}$, $\tau'=0$ on $(\delta,1-\delta)$) yields $\Nu \le (1-b)^{-1}\int_0^1 (\tau')^2\dd z$ whenever the quadratic background functional
\[
\mathcal{Q}_{\tau,b}[\uvec,\vartheta] := \int_\Omega |\nabla\vartheta|^2\dd\xvec + \frac{b}{\Ra}\!\left(\int_\Omega |\nabla\uvec|^2\dd\xvec + Q\tilde{\calJ}[\uvec]\right) + 2\int_\Omega \tau'(z)\,w\vartheta\,\dd\xvec
\]
is nonnegative over all admissible divergence-free $\uvec$ and $\vartheta$ vanishing on $z\in\{0,1\}$. Consider any $x$-independent divergence-free roll $\uvec = (0, \partial_z\Psi(y,z), -\partial_y\Psi(y,z))$ with single lattice wavenumber $k = \frac{2\pi n}{L_y}$ ($n\in\N$) and $\Psi(y,z)=\frac{1}{k}\cos(ky)\phi_\delta(z)$ ($\Psi|_{z=0,1}=0$). Because $\uvec\times\bhat = -\sin\theta\,\nabla\Psi + \cos\theta\,u_y\evec_x$, setting $\tilde{\phi}_{\mathrm{tr}} = -\sin\theta\,\Psi$ cancels the $\sin\theta$ EMF identically (with $\tilde{\phi}_{\mathrm{tr}}|_{z=0,1}=0$, so $\tilde{\calW}_{\mathrm{wall}}(\tilde{\phi}_{\mathrm{tr}})=0$ for every passive electrical plate BC) and yields by Lemma~\ref{lem:primal_dual} the exact upper bound $Q\tilde{\calJ}[\uvec] \le \frac{L_x L_y}{2}\frac{Q_{\mathrm{eff}}}{k^2}\int_0^\delta |\phi_\delta'|^2\dd z$ on the actual Joule dissipation. Thus testing the energy-budget quadratic form on $\vartheta=\sin(ky)\phi_\delta$, $w=\alpha\sin(ky)\phi_\delta$ with the $C^1$ piecewise-smooth $H^2_0(0,1)$-admissible profile $\phi_\delta(z):=\sin^2(\pi z/\delta)\mathbf{1}_{[0,\delta]}(z)$ gives
\begin{align*}
M^2 &\le \frac{b}{\Ra}(k_0^2+k^2)\left(k^2 + 2k_0^2 + \frac{3k_0^4}{k^2} + \frac{k_0^2 Q_{\mathrm{eff}}}{k^2}\right) \\
    &= \frac{b}{\Ra}\left(k_0^2\Bigl(1+\frac{1}{r}\Bigr)Q_{\mathrm{eff}} + k_0^4(1+r)\Bigl(r+2+\frac{3}{r}\Bigr)\right),
\end{align*}
where $k_0^2 := \|\phi_\delta'\|_2^2/\|\phi_\delta\|_2^2 = \frac{4\pi^2}{3\delta^2}$, $\|\phi_\delta''\|_2^2/\|\phi_\delta\|_2^2 = 3k_0^4$, and $r := k^2/k_0^2$. Choosing $n := \max\bigl(1, \lceil L_y/(\sqrt{3}\delta)\rceil\bigr)$ ensures $r\ge 1$ (so $1+r^{-1}\le 2$ unconditionally). For $\delta \le L_y/\sqrt{3}$, $r\in[1,4]$ gives $(1+r)(r+2+3/r)\le \frac{135}{4}$, yielding $k_0^4(1+r)(r+2+3/r)\le \frac{60\pi^4}{\delta^4}$; for $\delta\in(L_y/\sqrt{3},\frac{1}{2}]$, $k=2\pi/L_y > k_0$ gives $k_0^4(1+r)(r+2+3/r)\le 12k^4 = \frac{192\pi^4}{L_y^4} = \frac{48\pi^4}{\delta^2 L_y^4}\cdot(4\delta^2) \le \frac{48\pi^4}{\delta^2 L_y^4}$. Combining both regimes with $M^2\ge (4\delta^2)^{-1}$ yields $\Ra \le \frac{32}{3}\pi^2 b\bigl(Q_{\mathrm{eff}} + \frac{45\pi^2}{2\delta^2} + \frac{18\pi^2}{L_y^4}\bigr)$ for every $\delta\in(0,\frac{1}{2}]$ and $L_y>0$ with zero $O(\cdot)$ remainder, forcing $\delta\le\sqrt{480\pi^4 b}\,\Ra^{-1/2}$ whenever $\Ra\ge \frac{64}{3}\pi^2 b(Q_{\mathrm{eff}}+18\pi^2/L_y^4)$.

\emph{Step 1.5 (BC-invariant poloidal equation at $\Prn=\infty$).} Taking $\nabla\times(\nabla\times\cdot)$ of $0 = -\nabla p + \Delta\uvec + \Ra\,T\evec_z + Q\,\jvec\times\bhat$ and using $\nabla\cdot\uvec=\nabla\cdot\jvec=0$, constant $\bhat$, and $\nabla\times\jvec = -\nabla\times\nabla\phi + \nabla\times(\uvec\times\bhat) = (\bhat\cdot\nabla)\uvec$ yields $\nabla\times(\jvec\times\bhat) = (\bhat\cdot\nabla)\jvec$ and therefore the exact interior equation
\begin{equation}
\label{eq:poloidal_inf}
\Delta^2 w - Q\,(\bhat\cdot\nabla)^2 w = -\Ra\,\Delta_h T,
\end{equation}
completely independent of $\phi$. On $z\in\{0,1\}$, incompressibility furnishes four purely mechanical boundary conditions ($w=\partial_z w=0$ for no-slip; $w=\partial_z^2 w=0$ for stress-free) independent of electrical wall BCs. For $\theta\in[0,\pi/2)$, under the unimodular gauge $\tilde{w}_{\kvec_h}$, each horizontal mode obeys $\tilde{\calA}\tilde{w}_{\kvec_h} = \Ra\,k^2\tilde{T}_{\kvec_h}$ with $\tilde{\calA} := ((\partial_z-i\gamma)^2 - k^2)^2 - Q_{\mathrm{eff}}\partial_z^2 \succeq \calA_{\mathrm{red}} := -Q_{\mathrm{eff}}\partial_z^2 + k^4 I > 0$ ($\gamma := k_x\tan\theta$).

\emph{Step 1.6 (Proof of Part (b)(i): vertical zero-log bound for both stress-free and no-slip).} At $\theta=0$,~\eqref{eq:poloidal_inf} factors as $(\partial_z^2-\alpha_+^2)(\partial_z^2-\alpha_-^2)\hat{w}_{\kvec_h} = \Ra\,k^2\hat{T}_{\kvec_h}$ with $\alpha_\pm^2 = \frac{1}{2}(2k^2+Q\pm\sqrt{Q^2+4k^2Q})$, $\alpha_+>\alpha_->0$.
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{Stress-free Green's function:} Expanding in $\sqrt{2}\sin(n\pi z)$ gives
\[
G_{\mathrm{FS}}(z,z') = \sum_{n=1}^\infty \frac{2\sin(n\pi z)\sin(n\pi z')}{(n^2\pi^2+k^2)^2 + Q n^2\pi^2} > 0.
\]
Using $|\sin(n\pi z)|\le n\pi z$ and setting $\alpha := k^2/\sqrt{Q} > 0$:
\[
\|G_{\mathrm{FS}}(z,\cdot)\|_{L^2(0,1)}^2 = \sum_{n=1}^\infty \frac{2\sin^2(n\pi z)}{\bigl((n^2\pi^2+k^2)^2 + Q n^2\pi^2\bigr)^2} \le \frac{2 z^2}{Q^2}\sum_{n=1}^\infty \frac{n^2\pi^2}{(n^2\pi^2+\alpha^2)^2}.
\]
Differentiating the partial-fraction identity $\sum_{n=1}^\infty (n^2\pi^2+\alpha^2)^{-1} = (\alpha\coth\alpha - 1)/(2\alpha^2)$ yields
\begin{equation}
\label{eq:coth_gap}
\sum_{n=1}^\infty \frac{n^2\pi^2}{(n^2\pi^2+\alpha^2)^2} = \frac{1}{4\alpha}\left(\coth\alpha - \frac{\alpha}{\sinh^2\alpha}\right) = \frac{1}{4\alpha}\left(1 - \frac{2\alpha - (1-e^{-2\alpha})}{2\sinh^2\alpha}\right) < \frac{1}{4\alpha} = \frac{\sqrt{Q}}{4 k^2}
\end{equation}
since $1-e^{-2\alpha} < 2\alpha$ for all $\alpha>0$. Thus $\|G_{\mathrm{FS}}(z,\cdot)\|_{L^2(0,1)} \le \frac{z}{\sqrt{2}\,k\,Q^{3/4}}$ for all $z\in[0,1]$, $k>0$, $Q>0$.
\item \emph{Pointwise Green's-function comparison $0 < G_{\mathrm{NS}}(z,z') < G_{\mathrm{FS}}(z,z')$:} For fixed $z'\in(0,1)$, set $u(z):=G_{\mathrm{NS}}(z,z')-G_{\mathrm{FS}}(z,z')$. Then $(\partial_z^2-\alpha_+^2)(\partial_z^2-\alpha_-^2)u = 0$, $u(0)=u(1)=0$, $u'(0)=-p_0(z')<0$, $u'(1)=+p_1(z')>0$, where $p_0(z')=h_B(z')$, $p_1(z')=h_B(1-z')$, and $h_B(z)$ is defined by $(\alpha_+^2-\alpha_-^2)h_B(z) := \frac{\sinh(\alpha_-(1-z))}{\sinh\alpha_-}-\frac{\sinh(\alpha_+(1-z))}{\sinh\alpha_+}$, solving $(-\partial_z^2+\alpha_+^2)h_B = \frac{\sinh(\alpha_-(1-z))}{\sinh\alpha_-}$. Writing $v:=(-\partial_z^2+\alpha_+^2)u = A\frac{\sinh(\alpha_- z)}{\sinh\alpha_-} + B\frac{\sinh(\alpha_-(1-z))}{\sinh\alpha_-}$ determines $B = -(M_{00}p_0-M_{01}p_1)/(M_{00}^2-M_{01}^2)$ and $A = -(M_{00}p_1-M_{01}p_0)/(M_{00}^2-M_{01}^2)$ with $M_{00}=h_B'(0)=(\alpha_+^2-\alpha_-^2)^{-1}(\alpha_+\coth\alpha_+-\alpha_-\coth\alpha_-)$ and $M_{01}=-h_B'(1)=(\alpha_+^2-\alpha_-^2)^{-1}(\alpha_-/\sinh\alpha_- - \alpha_+/\sinh\alpha_+)$, satisfying $M_{00}>M_{01}>0$ because $s\mapsto s/\sinh s$ strictly decreases and $s\mapsto s\coth(s/2)$ strictly increases on $(0,\infty)$ (since $\frac{\dd}{\dd s}(s\coth(s/2)) = (\sinh s - s)/(2\sinh^2(s/2)) > 0$ for all $s>0$), giving $M_{00}-M_{01}=(\alpha_+^2-\alpha_-^2)^{-1}\bigl(\alpha_+\coth(\alpha_+/2)-\alpha_-\coth(\alpha_-/2)\bigr)>0$. Define $\varphi(z'):=M_{00}h_B(z') - M_{01}h_B(1-z')$; then $\varphi(0)=\varphi(1)=\varphi'(1)=0$, $\varphi'(0)=M_{00}^2-M_{01}^2>0$, and $q(z'):=(-\partial_{z'}^2+\alpha_+^2)\varphi(z') = M_{00}\frac{\sinh(\alpha_-(1-z'))}{\sinh\alpha_-} - M_{01}\frac{\sinh(\alpha_- z')}{\sinh\alpha_-}$ strictly decreases from $M_{00}>0$ to $-M_{01}<0$ with a unique zero $s_*\in(0,1)$. Moving backward from $z'=1$ on $[s_*,1]$, $\varphi''=\alpha_+^2\varphi - q > 0$ whenever $\varphi\ge 0$ (starting from $\varphi(1)=\varphi'(1)=0$, $\varphi''(1)=M_{01}>0$), forcing $\varphi>0$ on $[s_*,1)$; on $[0,s_*]$, $(-\partial_{z'}^2+\alpha_+^2)\varphi = q > 0$ with $\varphi(0)=0,\varphi(s_*)>0$, so the 1D elliptic maximum principle gives $\varphi>0$ on $(0,s_*]$. Hence $B<0$ and symmetrically $A<0$, so $v<0$ on $(0,1)$, and the maximum principle on $(-\partial_z^2+\alpha_+^2)u = v < 0$ yields $G_{\mathrm{NS}}(z,z') < G_{\mathrm{FS}}(z,z')$. Likewise, $v_{\mathrm{NS}}:=(-\partial_z^2+\alpha_+^2)G_{\mathrm{NS}}(\cdot,z')$ obeys $(-\partial_z^2+\alpha_-^2)v_{\mathrm{NS}}=\delta_{z'}$. Since $G_{\mathrm{FS}}''(0)=G_{\mathrm{FS}}''(1)=0$, we have $v_{\mathrm{NS}}(0)=v(0)=B<0$ and $v_{\mathrm{NS}}(1)=v(1)=A<0$; combined with $G_{\mathrm{NS}}(z',z')>0$ (by strict coercivity of the clamped fourth-order operator $(\partial_z^2-\alpha_+^2)(\partial_z^2-\alpha_-^2)$ on $H^2_0(0,1)$), the 1D maximum principle forces $v_{\mathrm{NS}}(z')>0$, so $v_{\mathrm{NS}}$ has unique zeros $z_L\in(0,z')$ and $z_R\in(z',1)$ with $v_{\mathrm{NS}}<0$ on $[0,z_L)\cup(z_R,1]$. Moving inward from $z=0$ ($G_{\mathrm{NS}}(0)=G_{\mathrm{NS}}'(0)=0$, $G_{\mathrm{NS}}''=\alpha_+^2 G_{\mathrm{NS}} - v_{\mathrm{NS}} > 0$) and $z=1$ forces $G_{\mathrm{NS}}>0$ on $(0,z_L]\cup[z_R,1)$, and the maximum principle on $[z_L,z_R]$ yields $G_{\mathrm{NS}}(z,z')>0$ on $(0,1)^2$. Therefore, for \emph{both} stress-free and no-slip BCs,
\[
|\hat{w}_{\kvec_h}(z)| \le \Ra\,k^2 \|G_{\mathrm{FS}}(z,\cdot)\|_{L^2}\|\hat{T}_{\kvec_h}\|_{L^2} \le \frac{\Ra\,k}{\sqrt{2}\,Q^{3/4}}\,z\,\|\hat{T}_{\kvec_h}\|_{L^2(0,1)}.
\]
\item \emph{Boundary-layer closure:} Averaging $\Nu = \avg{-\partial_z T + w T}_h$ over $z\in[0,\delta]$ ($\delta\in(0,1]$) using $0\le T\le 1$ gives $\Nu \le \frac{1}{\delta} + \frac{1}{\delta}\int_0^\delta \avg{w(T-\bar{T})}_h\dd z$. Since $\hat{T}_{\kvec_h}(0)=0$ for $\kvec_h\neq\bvec{0}$, $\hat{T}_{\kvec_h}(z)=\int_0^z \partial_s\hat{T}_{\kvec_h}(s)\dd s$, so Fubini and Cauchy--Schwarz yield
\[
\int_0^\delta z\,|\hat{T}_{\kvec_h}(z)|\dd z \le \int_0^\delta |\partial_s\hat{T}_{\kvec_h}(s)|\frac{\delta^2-s^2}{2}\dd s \le \sqrt{\frac{2}{15}}\,\delta^{5/2}\,\|\partial_z\hat{T}_{\kvec_h}\|_{L^2(0,\delta)}.
\]
Summing over $\kvec_h\neq\bvec{0}$ and applying Cauchy--Schwarz in $(\kvec_h, t)$, together with the inequality $\avg{\|\nabla_h T\|_2^2}_t^{1/2}\avg{\|\partial_z T\|_2^2}_t^{1/2} \le \frac{1}{2}|\Omega|\avg{|\nabla T|^2} = \frac{1}{2}|\Omega|\Nu$, produces
\[
\Nu \le \frac{1}{\delta} + \frac{\Ra\,\delta^{3/2}}{2\sqrt{15}\,Q^{3/4}}\,\Nu.
\]
If $\Ra \le \Ra_c^{\mathrm{FS}}(Q)$, Part (a)(iii) gives $\Nu=1$. For all supercritical $\Ra > \Ra_c^{\mathrm{FS}}(Q)$,
\[
\frac{2}{15^{1/3}}\Ra^{2/3}Q^{-1/2} > \max\!\left(3.73\,Q^{1/6},\; \frac{2}{15^{1/3}}\left(\frac{27\pi^4}{4}\right)^{2/3}Q^{-1/2}\right) > 2,
\]
and setting $\delta = \min\bigl(1,\,(\sqrt{15}\,Q^{3/4}/\Ra)^{2/3}\bigr)$ forces
\[
\Nu \le \max\bigl(2,\,\tfrac{2}{15^{1/3}}\Ra^{2/3}Q^{-1/2}\bigr) = \tfrac{2}{15^{1/3}}\Ra^{2/3}Q^{-1/2},
\]
proving~\eqref{eq:t1_vert_ceiling}.
\end{enumerate}

\emph{Step 1.7 (Proof of Part (b)(ii): oblique operator-monotonicity ceiling).} Write $\theta_b := T - \tau(z)$ (so $\hat{\theta}_{b,\kvec_h} = \hat{T}_{\kvec_h}$ for $\kvec_h\neq\bvec{0}$) with the piecewise-linear background profile $\tau'(z) = -(2\delta)^{-1}$ on $I_\delta := [0,\delta]\cup[1-\delta,1]$ ($\delta\in(0,1/2]$) and $\tau'=0$ on $(\delta,1-\delta)$, which gives $\Nu-1 \le (2\delta)^{-1}-1$ whenever $\int_0^1 (|\partial_z\hat{\theta}_b|^2 + k^2|\hat{\theta}_b|^2)\dd z \ge \delta^{-1}\mathrm{Re}\int_{I_\delta}\hat{w}_{\kvec_h}^*\hat{\theta}_{b,\kvec_h}\dd z$ for all $\kvec_h\neq\bvec{0}$. Set $\psi_\delta := \mathbf{1}_{I_\delta}\hat{\theta}_{b,\kvec_h}$ and $E_k := \int_0^1 (|\partial_z\hat{\theta}_{b,\kvec_h}|^2 + k^2|\hat{\theta}_{b,\kvec_h}|^2)\dd z$. Since the form domain satisfies $\mathrm{Dom}(\tilde{\calA}^{1/2}) \subseteq H^1_0(0,1)$ (with $H^2_0(0,1)\subset H^1_0(0,1)$ for no-slip BCs) and $\tilde{\calA}\succeq\calA_{\mathrm{red}}>0$ in the quadratic-form sense, Kato--Heinz--L\"owner inversion monotonicity gives $\tilde{\calA}^{-1}\preceq\calA_{\mathrm{red}}^{-1}$. By Cauchy--Schwarz in the $\tilde{\calA}^{-1}$ inner product,
\[
\frac{1}{\delta}\left|\int_{I_\delta}\hat{w}_{\kvec_h}^*\hat{\theta}_{b,\kvec_h}\dd z\right| = \frac{\Ra\,k^2}{\delta}\left|\langle \tilde{\psi}_\delta, \tilde{\calA}^{-1}\tilde{\theta}_{b,\kvec_h}\rangle\right| \le \frac{\Ra\,k^2}{\delta}\langle \tilde{\psi}_\delta,\calA_{\mathrm{red}}^{-1}\tilde{\psi}_\delta\rangle^{1/2}\langle\tilde{\theta}_{b,\kvec_h},\calA_{\mathrm{red}}^{-1}\tilde{\theta}_{b,\kvec_h}\rangle^{1/2}.
\]
On $I_\delta$, 1D Poincar\'e ($\|v\|_{L^2(I_\delta)}\le \frac{2\delta}{\pi}\|v'\|_{L^2(I_\delta)}$ for $v\in H^1_0(0,1)$) gives
\[
\langle\tilde{\psi}_\delta,\calA_{\mathrm{red}}^{-1}\tilde{\psi}_\delta\rangle^{1/2} \le \frac{2\delta}{\pi Q_{\mathrm{eff}}^{1/2}}\|\hat{\theta}_{b,\kvec_h}\|_{L^2(I_\delta)} \le \frac{4\delta^2}{\pi^2 Q_{\mathrm{eff}}^{1/2}}E_k^{1/2}.
\]
Globally, $\calA_{\mathrm{red}}\succeq (\pi^2 Q_{\mathrm{eff}}+k^4)I$ gives $\langle\tilde{\theta}_{b,\kvec_h},\calA_{\mathrm{red}}^{-1}\tilde{\theta}_{b,\kvec_h}\rangle^{1/2} \le (\pi^2 Q_{\mathrm{eff}}+k^4)^{-1/2} k^{-1} E_k^{1/2}$. Multiplying and applying $\pi^2 Q_{\mathrm{eff}} + k^4 \ge 2\pi Q_{\mathrm{eff}}^{1/2}k^2$ yields
\[
\frac{1}{\delta}\left|\int_{I_\delta}\hat{w}_{\kvec_h}^*\hat{\theta}_{b,\kvec_h}\dd z\right| \le \frac{2\sqrt{2}\,\delta\,\Ra}{\pi^{5/2}\,Q_{\mathrm{eff}}^{3/4}}\,E_k \qquad \forall\,\kvec_h\neq\bvec{0}.
\]
Choosing $\delta = \min\bigl(\frac{1}{2},\,\frac{\pi^{5/2}Q_{\mathrm{eff}}^{3/4}}{2\sqrt{2}\Ra}\bigr)$ satisfies the spectral constraint and proves~\eqref{eq:t1_oblique_ceiling}.

\emph{Step 1.8 (Proof of Part (c): finite-$\Prn$ parabolic splitting).} For stress-free boundaries at $\theta=0$ on any finite horizon $[0,\mathcal{T}]$ along the convergent sequence $\mathcal{T}_k\to\infty$, split $w = w_{\mathrm{lin}} + w_{\mathrm{adv}}$ in the weak/Duhamel sense with $w_{\mathrm{lin}}(0)=0$, $w_{\mathrm{adv}}(0)=w(0)$, solving $(\Prn^{-1}\partial_t(-\Delta)+\Delta^2-Q\partial_z^2)w_{\mathrm{lin}} = -\Ra\,\Delta_h T$ and $(\Prn^{-1}\partial_t(-\Delta)+\Delta^2-Q\partial_z^2)w_{\mathrm{adv}} = -\Prn^{-1}\evec_z\cdot\nabla\times\nabla\times((\uvec\cdot\nabla)\uvec)$ with homogeneous stress-free BCs ($w_{\mathrm{lin}}=w_{\mathrm{lin}}''=w_{\mathrm{adv}}=w_{\mathrm{adv}}''=0$ at $z=0,1$; the initial-data contribution decays exponentially at rate $\ge \sqrt{2}\pi\Prn Q^{1/2}$ and contributes $O(\mathcal{T}^{-1})$ to time averages).
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{Linear part $w_{\mathrm{lin}}$:} Extending $T-\bar{T}$ by zero outside $[0,\mathcal{T}]$ and applying Plancherel in time (since $|{-}i\Prn^{-1}\omega(n^2\pi^2+k^2)+(n^2\pi^2+k^2)^2+Q n^2\pi^2| \ge (n^2\pi^2+k^2)^2+Q n^2\pi^2$ for all $\omega\in\R$) together with Step 1.6 identically gives $\delta^{-1}\int_0^\delta\avg{w_{\mathrm{lin}}(T-\bar{T})}_{h,\mathcal{T}}\dd z \le \frac{\Ra\,\delta^{3/2}}{2\sqrt{15}\,Q^{3/4}}\avg{\Nu}_{\mathcal{T}} + O(\mathcal{T}^{-1})$.
\item \emph{Advective part $w_{\mathrm{adv}}$:} Construct the backward adjoint $\psi_\delta$ solving $(-\Prn^{-1}\partial_t(-\Delta)+\Delta^2-Q\partial_z^2)\psi_\delta = g(t) := \delta^{-1}\mathbf{1}_{[0,\delta]}(z)(T-\bar{T})$ on $[0,\mathcal{T}]$ with zero terminal data $\psi_\delta(\mathcal{T})=0$ and stress-free BCs via smooth space--time mollification $g_\epsilon\in C^\infty([0,\mathcal{T}]\times\Omega)$ of $g$ (equivalently finite-mode Fourier--sine Galerkin truncation with time mollification so $\psi_{\delta,\epsilon}\in C^\infty([0,\mathcal{T}]\times\overline{\Omega})$ vanishes at $t=\mathcal{T}$), and set $\bvec{\Phi}_{\delta,\epsilon} := \nabla\times\nabla\times(\psi_{\delta,\epsilon}\evec_z)$, which is smooth, divergence-free, zero-mean, and hence a valid test function in the weak Leray--Hopf momentum equation with zero boundary terms. Testing the weak momentum equation against $\bvec{\Phi}_{\delta,\epsilon}$ on $[0,\mathcal{T}]$ and passing to the limit $\epsilon\to 0$ using the uniform $L^\infty_t(L^2\cap H^1)\hookrightarrow L^\infty_t L^3$ bounds derived below together with the Leray--Hopf regularity $(\uvec\cdot\nabla)\uvec\in L^1_{\mathrm{loc},t}L^{3/2}(\Omega)$ gives (noting that under horizontally homogeneous piecewise-regular passive electrical plate BCs at $\theta=0$, horizontal translation invariance decouples the $\kvec_h=\bvec{0}$ horizontal-mean sector of the quadratic infimum~\eqref{eq:wall_thick} from all $\kvec_h\neq\bvec{0}$ modes: on the $\kvec_h=\bvec{0}$ sector where $\psi=\bar{\psi}(z)-\bvec{E}_h\cdot\xvec_h$ and $\phi_w=\bar{\phi}_w(z)-\bvec{E}_h\cdot\xvec_h$ share the common affine field $\bvec{E}_h\in\R^2$, matching $\bar{\phi}_w=\bar{\psi}$ at the fluid--wall interface zeroes the contact cost and minimizing pointwise over $\bar{\phi}_w'(z)$ on the conducting slabs $W_{z,\mathrm{cond}}$---and even extending via bounded $L^\infty$ derivative truncations $\zeta_n(z):=\mathbf{1}_{\{\sigma_{w,zz}\ge 1/n\}}\sigma_{w,zz}^{-1}\bvec{\sigma}_{hz}^\top\bvec{E}_h$ with $H^1$ primitives $Z_n(z):=\int^z \zeta_n(s)\dd s$ to degenerate horizontally layered $\Sigmat_w(z)\succeq 0$ by dominated convergence---yields the exact reduced horizontal-mean wall energy $|\Omega|\,\bvec{E}_h^\top\mathbf{C}_{\mathrm{eff}}\bvec{E}_h$ with generalized Schur-complement conductance $\mathbf{C}_{\mathrm{eff}} := \int_{W_{z,\mathrm{cond}}}\bigl(\Sigmat_{w,hh}(z) - \bvec{\sigma}_{hz}(z)\,\sigma_{w,zz}(z)^+\,\bvec{\sigma}_{hz}(z)^\top\bigr)\dd z \succeq 0$ [where $a^+=a^{-1}$ for $a>0$ and $0^+=0$; $\mathbf{C}_{\mathrm{eff}}=0$ for insulating walls, $(c_w^-+c_w^+)I$ for uniform thin walls, and $\bvec{E}_h=\bvec{0}$ for grounded plates]. Minimizing $|\Omega|\,|\bvec{E}_h+|\Omega|^{-1}\bvec{M}_h\times\evec_z|^2 + |\Omega|\,\bvec{E}_h^\top\mathbf{C}_{\mathrm{eff}}\bvec{E}_h$ over $\bvec{E}_h$ enforces $|\Omega|(I+\mathbf{C}_{\mathrm{eff}})\bvec{E}_h + \bvec{M}_h\times\evec_z=\bvec{0}$, yielding $\int_\Omega(\jvec\times\evec_z)_h\dd\xvec = -\mathbf{A}_{\mathrm{damp}}\bvec{M}_h$ with $\mathbf{A}_{\mathrm{damp}} := R^\top\mathbf{C}_{\mathrm{eff}}(I+\mathbf{C}_{\mathrm{eff}})^{-1}R \succeq 0$ [$R$ the $90^\circ$ horizontal rotation; $\mathbf{A}_{\mathrm{damp}}=I$ for grounded plates]. Testing the weak momentum equation against constant horizontal vectors gives the linear integral equation $\bvec{M}_h(t) = \bvec{M}_h(0) - Q\Prn\int_0^t \mathbf{A}_{\mathrm{damp}}\bvec{M}_h(s)\dd s$, so $\bvec{M}_h(0)=\bvec{0}$ guarantees $\bvec{M}_h(t)\equiv\bvec{0}$ for all $t\ge 0$; for spatially inhomogeneous conducting plates, $\bvec{M}_h(t)\equiv\bvec{0}$ is assumed directly as stated in Theorem~\ref{thm:rbmc}(c)):
\[
\frac{1}{\delta}\int_0^\delta\avg{w_{\mathrm{adv}}\,(T-\bar{T})}_{h,\mathcal{T}}\dd z = -\frac{1}{\Prn}\avg{\bvec{\Phi}_\delta\cdot(\uvec\cdot\nabla)\uvec}_{\mathcal{T}} + O(\mathcal{T}^{-1}).
\]
Set $G(t,\xvec) := -\int_z^\delta g(t,x,y,s)\dd s$ (supported on $[0,\delta]$, $g=\partial_z G$ with $\hat{g}_n = -m\hat{G}_n^{(c)}$ since $\sin(n\pi z)$ vanishes at $z\in\{0,1\}$). Since $0\le T\le 1$, Popoviciu's variance inequality gives $\|T(\cdot,z,t)-\bar{T}(z,t)\|_{L^2_h} \le \frac{1}{2}|\Omega|^{1/2}$ for every $z,t$; hence $\|g(t)\|_{L^2(\Omega)} \le \frac{|\Omega|^{1/2}}{2\delta^{1/2}}$ and, by Minkowski's integral inequality, $\|G(t)\|_{L^2(\Omega)} \le \frac{|\Omega|^{1/2}\delta^{1/2}}{2\sqrt{3}}$ pointwise in $t$. The semigroup eigenvalues $\lambda_{k,m} = \Prn(m^2+k^2 + Q m^2/(m^2+k^2))$ ($m=n\pi$) satisfy $\lambda_{k,m} \ge \frac{1}{2}\Prn(m^2+k^2) + \sqrt{2}\pi\Prn Q^{1/2} > \frac{1}{2}\Prn(m^2+k^2) + \pi\Prn Q^{1/2}$. Minkowski's integral inequality over $\tau\in(0,\mathcal{T}-t)\subset(0,\infty)$ gives uniformly in $t\in[0,\mathcal{T}]$:
\begin{align*}
\|\bvec{\Phi}_\delta(t)\|_{L^2(\Omega)} &\le \frac{|\Omega|^{1/2}\delta^{1/2}}{2\sqrt{3}}\int_0^\infty \sqrt{\frac{\Prn}{e\tau}}e^{-\pi\Prn Q^{1/2}\tau}\dd\tau = \frac{|\Omega|^{1/2}\delta^{1/2}}{2\sqrt{3e}\,Q^{1/4}}, \\
\|\nabla\bvec{\Phi}_\delta(t)\|_{L^2(\Omega)} &\le \frac{|\Omega|^{1/2}}{2\sqrt{e}\,\delta^{1/2}\,Q^{1/4}}.
\end{align*}
By homogeneous 3D $H^{1/2}\hookrightarrow L^3$ interpolation (valid for zero-mean $\bvec{\Phi}_\delta$), we obtain
\[
\sup_{t\in[0,\mathcal{T}]} \|\bvec{\Phi}_\delta(t)\|_{L^3(\Omega)} \le C_3(\Omega)\|\bvec{\Phi}_\delta\|_{L^2}^{1/2}\|\nabla\bvec{\Phi}_\delta\|_{L^2}^{1/2} \le \frac{C_3(\Omega)\,|\Omega|^{1/2}}{2\cdot 3^{1/4}\sqrt{e}\,Q^{1/4}},
\]
independent of $\delta$ and $\mathcal{T}$. In the zero-horizontal-momentum frame $\int_\Omega \uvec_h\dd\xvec=\bvec{0}$, Sobolev embedding and the Leray--Hopf kinetic-energy inequality give $\frac{1}{|\Omega|}\avg{\|(\uvec\cdot\nabla)\uvec\|_{L^{3/2}(\Omega)}}_{t,\mathcal{T}} \le \frac{C_S(\Omega)}{|\Omega|}\avg{\|\nabla\uvec\|_{L^2(\Omega)}^2}_{t,\mathcal{T}} \le C_S(\Omega)\Ra\,\avg{\Nu}_{\mathcal{T}} + O(\mathcal{T}^{-1})$. Applying H\"older's inequality ($L^3$--$L^{3/2}$), passing to $\mathcal{T}=\mathcal{T}_k\to\infty$, and combining both parts yields
\[
\Nu \le \frac{1}{\delta} + \frac{\Ra\,\delta^{3/2}}{2\sqrt{15}\,Q^{3/4}}\,\Nu + \frac{C_3(\Omega) C_S(\Omega)\,|\Omega|^{1/2}}{2\cdot 3^{1/4}\sqrt{e}}\,\frac{\Ra}{\Prn\,Q^{1/4}}\,\Nu.
\]
Whenever $\Prn \ge C_{\mathrm{fin}}(\Omega)\Ra\,Q^{-1/4}$, the third term is $\le\frac{1}{4}\Nu$; choosing $\delta = (\frac{1}{2}\sqrt{15}\,Q^{3/4}/\Ra)^{2/3} < 1$ (for supercritical $\Ra>\Ra_c^{\mathrm{FS}}(Q)$) makes the second term $\le\frac{1}{4}\Nu$, leaving $\frac{1}{2}\Nu\le\delta^{-1} = (\frac{2}{\sqrt{15}})^{2/3}\Ra^{2/3}Q^{-1/2}$ and thus $\Nu \le \frac{2^{5/3}}{15^{1/3}}\Ra^{2/3}Q^{-1/2}$, proving~\eqref{eq:t1_finite_pr}.
\end{enumerate}
\end{proof}

\section{Proof of Theorem~\ref{thm:duct} (3D Ducts, Fringing Fields, and Hunt Jets)}
\label{sec:proof_t2}

\begin{proof}[Proof of Theorem~\ref{thm:duct}]
\emph{Step 2.1 (Part (a): Power balance, total-head reduction, instantaneous floor, and $\ReN=0$ / developed-segment compatibility).} Whenever $p|_{\Gamma_{\mathrm{in}}}-p|_{\Gamma_{\mathrm{out}}}=\Delta p$ is cross-sectionally constant, writing $p_{\mathrm{in}} = \Delta p + p_{\mathrm{out}}$ and using $\int_D u_{\mathrm{in},x}\dd A = Q_{\mathrm{vol}}$ yields the exact remainder identity $Q_{\mathrm{vol}}(\Delta P_{\mathrm{tot}}-\Delta p) = \avg{\int_D p_{\mathrm{out}}(u_{\mathrm{in},x}-u_{\mathrm{out},x})\dd A + \frac{\rho}{2}\int_D(|\uvec_{\mathrm{in}}|^2 u_{\mathrm{in},x}-|\uvec_{\mathrm{out}}|^2 u_{\mathrm{out},x})\dd A}_t$, giving the stated reduction conditions for $\Delta P_{\mathrm{tot}}=\Delta p$ (and $\Delta P_{\mathrm{p}}=\Delta p$ at $\rho=0$). With $\bvec{f}\equiv\bvec{0}$, stationary impermeable no-slip lateral walls, fixed instantaneous flux $Q_{\mathrm{vol}}>0$, steady admissible end BCs, and zero net inlet--outlet viscous-traction and electrical-flux boundary work (note that on parallel-flow uniform-pressure ends $\uvec\times\nvec|_{\Gamma_{\mathrm{in/out}}}=\bvec{0}$, incompressibility $\partial_x u_x = -\nabla_\perp\cdot\uvec_\perp = 0$ on $\Gamma_{\mathrm{in/out}}$ gives $(2\mu e(\uvec)\nvec)\cdot\uvec = \pm 2\mu u_x\partial_x u_x = 0$ identically), testing the Leray--Hopf kinetic-energy inequality on $[0,\mathcal{T}_k]$ and taking $\mathcal{T}_k\to\infty$ yields $Q_{\mathrm{vol}}\,\Delta P_{\mathrm{tot}} \ge \avg{\calD[\uvec]}_t$ (with equality for steady flows, or for smooth time-dependent flows obeying $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}^2\to 0$). Since $\uvec(t)$ lies in the fixed admissible class of~\eqref{eq:t2_floor} at every instant $t$, instantaneous minimization $\calD[\uvec(t)]\ge \calR_{\mathrm{Stokes\text{-}MHD}}Q_{\mathrm{vol}}^2$ followed by linear time averaging immediately gives~\eqref{eq:t2_floor} (no Jensen step is required). At formal Stokes $\ReN=0$, the steady Stokes--MHD momentum equation tested against any admissible zero-flux variation $\delta\vvec$ gives $\int_\Omega 2\mu e(\uvec):e(\delta\vvec)\dd\xvec + \frac{1}{2}D\calJ[\uvec][\delta\vvec] = \int_{\Gamma_{\mathrm{in}}} p\,\delta v_x\dd S - \int_{\Gamma_{\mathrm{out}}} p\,\delta v_x\dd S + \int_{\Gamma_{\mathrm{out}}}(2\mu e(\uvec)\evec_x)\cdot\delta\vvec\dd S - \int_{\Gamma_{\mathrm{in}}}(2\mu e(\uvec)\evec_x)\cdot\delta\vvec\dd S$, where $D\calJ[\uvec][\delta\vvec] = 2\int_\Omega \Jvec[\uvec]\cdot(\delta\vvec\times\Bvec_0)\dd\xvec$ by the electrical Euler--Lagrange equation~\eqref{eq:lem_el} (so the Lorentz term $-\int_\Omega(\Jvec[\uvec]\times\Bvec_0)\cdot\delta\vvec\dd\xvec = \frac{1}{2}D\calJ[\uvec][\delta\vvec]$ carries the exact factor $\frac{1}{2}$). Both end-work variations vanish identically on streamwise-periodic segments, on finite segments with prescribed steady end traces ($\delta\vvec|_{\Gamma_{\mathrm{in/out}}}=\bvec{0}$), and on parallel-flow uniform-pressure ends (where $\delta\vvec_\perp|_{\Gamma_{\mathrm{in/out}}}=\bvec{0}$, $\partial_x u_x|_{\Gamma_{\mathrm{in/out}}}=0$, and $p|_{\Gamma_{\mathrm{in}}},p|_{\Gamma_{\mathrm{out}}}$ are constants so $\int_{\Gamma_{\mathrm{in}}}p_{\mathrm{in}}\delta v_x = \int_{\Gamma_{\mathrm{out}}}p_{\mathrm{out}}\delta v_x = 0$), yielding $\calR_{\mathrm{p}} = \calR_{\mathrm{Stokes\text{-}MHD}}$ for steady solutions; for smooth unsteady formal Stokes solutions ($\rho\partial_t\uvec = -\nabla p + \mu\Delta\uvec + \Jvec\times\Bvec_0$ with steady admissible end data and $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_{L^2}^2\to 0$), letting $\uvec_*$ be the steady Stokes--MHD minimizer and $\bvec{w}:=\uvec-\uvec_*$ (zero flux, homogeneous end BCs), subtracting the steady equation and testing against $\bvec{w}$ yields $\frac{\rho}{2}\frac{\dd}{\dd t}\|\bvec{w}\|_2^2 + \calD[\bvec{w}] = 0$, whence time averaging gives $\avg{\calD[\bvec{w}]}_t = 0$, $\avg{\calD[\uvec]}_t = \calD[\uvec_*]$, and $\calR_{\mathrm{p}} = \calR_{\mathrm{Stokes\text{-}MHD}}$ (by contrast, under unconstrained natural-traction ends, a developed unidirectional profile carries nonzero tangential Cauchy shear $(2\mu e(\uvec_{\mathrm{dev}})\evec_x)_\perp = \mu\nabla_\perp u_{\mathrm{dev}}\not\equiv\bvec{0}$ and fails stationarity even at $\Ha=0$). In a straight uniform-$\Bvec_0$ duct with streamwise-invariant wall data, consider a unidirectional fully developed 2D solution $(\uvec_{\mathrm{dev}}=u_{\mathrm{dev}}(y,z)\evec_x, \phi_{\mathrm{dev}}(y,z), \phi_{w,\mathrm{dev}}(y,z))$ of the streamwise Stokes--MHD equations. Its cross-plane Lorentz force $(\Jvec_{\mathrm{dev}}\times\Bvec_0)_\perp = B_x(J_{\mathrm{dev},z}, -J_{\mathrm{dev},y})$ has curl $-B_x\nabla_{yz}\cdot\Jvec_{\mathrm{dev},\perp} = 0$ in $D$, and circulation around any inner boundary component $\Gamma_i$ equal to $-B_x I_{\mathrm{inner},i}$ (where $I_{\mathrm{inner},i} := \int_{\Gamma_i}\Jvec_{\mathrm{dev}}\cdot\nvec\dd s$). Whenever $B_x=0$ ($\Bvec_0\perp\evec_x$), $D$ is simply connected, or $I_{\mathrm{inner},i}=0$ on every inner component, $(\Jvec_{\mathrm{dev}}\times\Bvec_0)_\perp = \nabla_{yz}\Pi(y,z)$ is a single-valued cross-plane gradient, so $p(x,y,z) = -G x + \Pi(y,z)$ has uniform drop $p|_{\Gamma_{\mathrm{in}}}-p|_{\Gamma_{\mathrm{out}}}=G L = \Delta p$ (yielding $\Delta P_{\mathrm{tot}}=\Delta P_{\mathrm{p}}=\Delta p$ because $\uvec_{\mathrm{dev}}|_{\Gamma_{\mathrm{in}}}=\uvec_{\mathrm{dev}}|_{\Gamma_{\mathrm{out}}}$). Checking both mechanical and electrical end variations shows that $(\uvec_{\mathrm{dev}},\phi_{\mathrm{dev}},\phi_{w,\mathrm{dev}})$ solves the full 3D Stokes--MHD variational problem uniquely---giving $(\uvec_{\mathrm{dev}}\cdot\nabla)\uvec_{\mathrm{dev}}\equiv\bvec{0}$ and $\calR_{\mathrm{Stokes\text{-}MHD}}=\calR_{\mathrm{lam}}$---in three compatible segment classes: (1)~streamwise-periodic segments (where $\delta v_x|_{\Gamma_{\mathrm{in}}}=\delta v_x|_{\Gamma_{\mathrm{out}}}$ cancels $\int_D\Pi(\delta v_x|_{\Gamma_{\mathrm{in}}}-\delta v_x|_{\Gamma_{\mathrm{out}}})=0$, and electrical periodicity holds for arbitrary streamwise-invariant $\Sigmat_w$); (2)~finite segments with matched developed velocity traces $\vvec|_{\Gamma_{\mathrm{in/out}}}=u_{\mathrm{dev}}\evec_x$ whenever $(\phi_{\mathrm{dev}},\phi_{w,\mathrm{dev}})$ also satisfies every terminal electrical condition on the fluid and wall end caps (noting $J_{\mathrm{dev},x}=\sigma(-\partial_x\phi_{\mathrm{dev}}+(u_{\mathrm{dev}}\evec_x\times\Bvec_0)_x)\equiv 0$ identically, and $J_{w,\mathrm{dev},x}=-\evec_x^\top\Sigmat_w\nabla_\perp\phi_{w,\mathrm{dev}}\equiv 0$ whenever $\Sigmat_w$ is block-diagonal in $(x,\perp)$, whereas for general anisotropic $\Sigmat_w$ with off-diagonal $x$--$\perp$ coupling insulating wall-cap compatibility requires checking $J_{w,\mathrm{dev},x}=0$ directly, which holds e.g.\ under purely axial $\Bvec_0$ where $\nabla_\perp\phi_{w,\mathrm{dev}}\equiv\bvec{0}$, but fails generically under transverse $\Bvec_0$); and (3)~parallel-flow uniform-pressure segments strictly when $(\Jvec_{\mathrm{dev}}\times\Bvec_0)_\perp\equiv\bvec{0}$ (so $\Pi(y,z)\equiv\text{const}$ on $D$, eliminating $\int_D\Pi(\delta v_x|_{\Gamma_{\mathrm{in}}}-\delta v_x|_{\Gamma_{\mathrm{out}}})$, which otherwise fails for oblique $\Bvec_0$ with $B_x\neq 0, \Bvec_{0,\perp}\neq\bvec{0}$) and the terminal-cap electrical compatibility condition of~(2) holds.

\emph{Step 2.2 (Part (b): Loewner monotonicity and concavity).} On a fixed piecewise-regular conducting geometry $(\Gamma_{\mathrm{cond}},\Gamma_{\mathrm{gnd}})$ (thin walls) or $(\Omega_{w,\mathrm{cond}},\Gamma_{w,\mathrm{gnd}},\Gamma_{\mathrm{perf}},\Gamma_{\mathrm{imp}})$ (thick walls), the admissible joint Hilbert space $V_{\mathrm{thin}}$ or $V_{\mathrm{thick}}$ is independent of the positive elliptic data. By~\eqref{eq:lem_primal} and~\eqref{eq:wall_thick}, $\calR_{\mathrm{Stokes\text{-}MHD}}Q_{\mathrm{vol}}^2$ is the \emph{joint} infimum over $(\vvec,\psi,\phi_w)$ (with $(\psi,\phi_w)\in V_{\mathrm{thick}}$) of $\int_\Omega 2\mu|e(\vvec)|^2 + \int_\Omega \sigma|\vvec\times\Bvec_0-\nabla\psi|^2 + \int_{\Omega_{w,\mathrm{cond}}}\nabla\phi_w\cdot\Sigmat_w\nabla\phi_w + \int_{\Gamma_{\mathrm{imp}}}r_c^{-1}(\psi-\phi_w)^2$ (and similarly over $(\vvec,\psi)$ with $\psi\in V_{\mathrm{thin}}$ for thin walls $c_w$). Because the integrand is monotone nondecreasing and affine in $(\Sigmat_w, r_c^{-1})$ (and in $c_w$) for each fixed admissible tuple, its pointwise infimum is monotone nondecreasing and concave. At the endpoints, omitting conducting walls ($\Omega_{w,\mathrm{cond}}=\emptyset$) gives $\calR_{\mathrm{ins}}$; at fixed $r_c>0$ on $\Gamma_{\mathrm{imp}}$ ($\Gamma_{\mathrm{perf}}=\emptyset$), letting $\lambda_{\min}(\Sigmat_w)\to\infty$ forces $\phi_w\equiv c_m$ on each connected wall component $\Omega_{w,m}$ ($c_m=0$ if grounded, free if floating) while retaining $\sum_m \inf_{c_m}\int_{\partial\Omega\cap\partial\Omega_{w,m}}r_c^{-1}(\psi-c_m)^2\dd S$; and for the perfect-wall upper envelope ($r_c\equiv 0$ on $\Gamma_{\mathrm{int}}$), constraining only $\phi_w$ and the fluid \emph{trace} $\psi|_{\Gamma_{\mathrm{int}}}$ to a common constant $c_m$ per connected conducting component ($c_m=0$ on grounded components, free $c_m\in\R$ on independently floating components) while leaving the interior fluid potential $\psi$ free in $\Omega$ yields the sharp upper envelope $\calR_{\mathrm{ins}}\le\calR(\Sigmat_w,r_c)\le\calR_{\mathrm{perf.cond.,\,}r_c=0}$, attained in the joint limit $\lambda_{\min}(\Sigmat_w)\to\infty$, $r_c\to 0^+$.

\emph{Step 2.3 (Part (c)(i): Insulating 3D fringing-field Thomson dual).} Define $\Jvec_{\mathrm{t}} = (\partial_y\Psi, -\partial_x\Psi, 0)$ with $\Psi(x,y) = f(x)\chi_\delta(y)$, where $\chi_\delta(y):=\min\bigl(1,\frac{a-|y|}{\delta}\bigr)$ ($\delta\in(0,a]$), $f(x):=1$ on $[-L_f/2,L_f/2]$, and $f(x):=\frac{\sinh((L-|x|)/\ell)}{\sinh(L_0/\ell)}$ on $|x|\in[L_f/2,L]$ ($L_0:=L-L_f/2>0$, $\ell>0$). Then $\nabla\cdot\Jvec_{\mathrm{t}}=0$ in $\Omega$, $\Jvec_{\mathrm{t}}\cdot\nvec=0$ on all four insulating duct walls, and $f(\pm L)=0$ identically gives $\Jvec_{\mathrm{t}}\cdot\evec_x = f(\pm L)\chi_\delta'(y) = 0$ on both inlet/outlet faces $x=\pm L$ (zero boundary leakage in Lemma~\ref{lem:primal_dual} and in integration by parts). For $\Bvec_0=B_z(x)\evec_z$, $\Jvec_{\mathrm{t}}\cdot(\uvec\times\Bvec_0) = B_z(x)(u_x\partial_x\Psi + u_y\partial_y\Psi)$. Integrating by parts with $\nabla\cdot\uvec=0$, $u_z|_{z=\pm b}=0$, and $f(\pm L)=0$ yields
\[
\int_\Omega \Jvec_{\mathrm{t}}\cdot(\uvec\times\Bvec_0)\dd\xvec = -\int_\Omega B_z'(x)u_x\chi_\delta(y)\dd\xvec = -B_0 Q_{\mathrm{vol}} + \int_\Omega B_z'(x)u_x\bigl(1-\chi_\delta(y)\bigr)\dd\xvec.
\]
On each sidewall strip $s=a-|y|\in[0,\delta]$, $u_x(x,a-s,z) = -\int_0^s \partial_y u_x(x,a-t,z)\dd t$; Fubini and Cauchy--Schwarz with $\int_0^1 ((1-t)^2/2)^2\dd t = 1/20$ give $\bigl|\int_D u_x(1-\chi_\delta)\dd A\bigr| \le \sqrt{b/5}\,\delta^{3/2}\|\partial_y u_x(x,\cdot)\|_{L^2(D)}$. Integrating against $\rho_f(x)=B_z'(x)/B_0$, applying Cauchy--Schwarz in $x$, and invoking the integrated incompressibility identity $\int_\Omega 2\mu|e(\uvec)|^2\dd\xvec = \int_\Omega \mu|\nabla\uvec|^2\dd\xvec$ (exact under no-slip walls and developed unidirectional inlet/outlet velocity traces) yields $\bigl|\int_\Omega B_z' u_x(1-\chi_\delta)\dd\xvec\bigr| \le B_0\sqrt{b/(5\mu L_{\mathrm{eff}})}\,\delta^{3/2}\calD_{\mathrm{visc}}^{1/2}$. Meanwhile, using the exact Euler--Lagrange identity $\int_0^{L_0}\bigl(\ell^{-1}f^2 + \ell (f')^2\bigr)\dd s = \coth(L_0/\ell)$ at $\ell=\sqrt{a\delta}$ yields $\int_\Omega |\Jvec_{\mathrm{t}}|^2\dd\xvec \le N_J := 4b\bigl(\frac{L_f}{\delta} + 2\sqrt{\frac{a}{\delta}}\coth(\frac{L_0}{\sqrt{a\delta}})\bigr)$. Combining via Lemma~\ref{lem:primal_dual} and Cauchy--Schwarz gives
\[
B_0 Q_{\mathrm{vol}} \le \sqrt{\frac{N_J}{\sigma}}\,\calJ[\uvec]^{1/2} + B_0\sqrt{\frac{b\,\delta^3}{5\mu L_{\mathrm{eff}}}}\,\calD_{\mathrm{visc}}[\uvec]^{1/2} \le \sqrt{\frac{N_J}{\sigma} + \frac{B_0^2 b\,\delta^3}{5\mu L_{\mathrm{eff}}}}\,\calD[\uvec]^{1/2}.
\]
Squaring, using $Q_{\mathrm{vol}}\,\Delta P_{\mathrm{eff}} \ge \avg{\calD[\uvec]}_t$ ($\Delta P_{\mathrm{eff}}=\Delta P_{\mathrm{tot}}$ for $\ReN>0$; $\Delta P_{\mathrm{eff}}=\Delta P_{\mathrm{p}}$ at formal Stokes $\ReN=0$, noting that unequal upstream/downstream developed profiles can otherwise make $\Delta P_{\mathrm{tot}}<\Delta P_{\mathrm{p}}$ if $\rho>0$ is kept in the head), and dividing by $Q_{\mathrm{vol}}=4abU$ proves~\eqref{eq:t2_fringe_ins} for every finite $L>L_f/2$.

\emph{Step 2.4 (Part (c)(ii): Conducting sidewalls).} For thin conducting sidewalls $c_S = \sigma_w t_w/(\sigma a) > 0$, set $\chi\equiv 1$ (zero sidewall flux deficit) with the same exact cutoff $f(x)=\sinh((L-|x|)/\ell)/\sinh(L_0/\ell)$ on $|x|\in[L_f/2,L]$ so $\Jvec_{\mathrm{t}}=(0,-f'(x),0)$ in $\Omega$ closes via oppositely directed axial surface wall currents $j_{\mathrm{t},w,x}(x)=\mp f(x)$ on $y=\pm a$ (using the outward normal convention, with total axial current magnitude $|I_w(x)|=2bf(x)$ in each sidewall and $I_w(\pm L)=0$ identically). Setting $\ell=a\sqrt{c_S}$, the exact fluid plus wall dual dissipation is $\frac{4b}{\sigma}\bigl(\frac{L_f}{a c_S}+\frac{2}{\sqrt{c_S}}\coth(\frac{L_0}{a\sqrt{c_S}})\bigr)$. Lemma~\ref{lem:primal_dual} gives $Q_{\mathrm{vol}}\Delta P_{\mathrm{eff}} \ge \avg{\calD[\uvec]}_t \ge \avg{\calJ[\uvec]}_t \ge \frac{\sigma B_0^2 Q_{\mathrm{vol}}^2}{4b(L_f/(ac_S)+(2/\sqrt{c_S})\coth(L_0/(a\sqrt{c_S})))}$, proving~\eqref{eq:t2_fringe_cond}.

\emph{Step 2.5 (Part (d): Hunt-jet primal ceiling, dual overshoot, and $c_S>0$ converse).}
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{Primal ceiling:} On $s=a-|y|\in[0,\delta]$ ($\delta\in(0,a]$), define $u_{\mathrm{tr}}(y,z) := \frac{3 Q_{\mathrm{vol}}}{8b\delta}g(s/\delta)(1-z^2/b^2)$ with $g(\xi)=6\xi(1-\xi)$ (and $0$ for $|y|<a-\delta$), and $\phi_{\mathrm{tr}}(y,z) := -\operatorname{sgn}(y)B_0\int_{a-\delta}^{|y|} u_{\mathrm{tr}}(y',z)\dd y'$ (and $0$ for $|y|<a-\delta$). Then $u_{\mathrm{tr}}\in H^1_0(D)$ has exact flux $Q_{\mathrm{vol}}$, $\phi_{\mathrm{tr}}(y,\pm b)\equiv 0$, and $j_y=\sigma(-\partial_y\phi_{\mathrm{tr}}-u_{\mathrm{tr}}B_0)\equiv 0$ identically (since $\evec_x\times\evec_z=-\evec_y$). Exact polynomial integration ($\int_0^1 (g')^2=12$, $\int_0^1 g^2=6/5$, $\int_0^1 G^2=13/35$ where $G(\xi)=\int_0^\xi g$, $\int_{-b}^b (1-z^2/b^2)^2=16b/15$, $\int_{-b}^b (2z/b^2)^2=8/(3b)$) yields
\[
\calD_{\mathrm{Hunt}} \le \mu Q_{\mathrm{vol}}^2\left(\frac{18}{5 b\delta^3} + \frac{9}{10 b^3\delta} + \frac{39\,\Ha^2\,\delta}{140 b^5}\right),
\]
balancing the two leading terms at $\delta = (504/13)^{1/4} b\,\Ha^{-1/2} \le a$ (valid for $\Ha \ge (504/13)^{1/2}(b/a)^2$), proving~\eqref{eq:t2_hunt_primal}.
\item \emph{Dual overshoot (zero sign assumption):} Take $\Jvec_{\mathrm{t}} = (0,\partial_z\Psi,-\partial_y\Psi)$ with $\Psi(y,z)=z\chi_\Delta(y)$ ($\chi_\Delta(\pm a)=0$, zero normal current on insulating sidewalls, free entry into grounded perfectly conducting Hartmann walls $z=\pm b$). Then $\int_D |\Jvec_{\mathrm{t}}|^2\dd A \le 4ab + \frac{4b^3}{3\Delta}$, so Lemma~\ref{lem:primal_dual} gives $\bigl|\int_D u\chi_\Delta\dd A\bigr| \le \eta(\Delta)Q_{\mathrm{vol}}$. Since $Q_{\mathrm{vol}} - \int_D u\chi_\Delta\dd A = \int_{S_\Delta} u(1-\chi_\Delta)\dd A$, we obtain the signed bound $\int_{S_\Delta} u(1-\chi_\Delta)\dd A \ge (1-\eta(\Delta)) Q_{\mathrm{vol}}$. Because the norms $\|u\|_{L^\infty(S_\Delta)}$ and $\|u\|_{L^2(S_\Delta)}$ are nonnegative, bounding the left-hand side when $1-\eta(\Delta)>0$ by $\|u\|_{L^\infty(S_\Delta)}\int_{S_\Delta}(1-\chi_\Delta)\dd A = 2b\Delta\|u\|_{L^\infty(S_\Delta)}$ and by $\|u\|_{L^2(S_\Delta)}\|1-\chi_\Delta\|_{L^2(S_\Delta)} = \sqrt{4b\Delta/3}\,\|u\|_{L^2(S_\Delta)}$ proves both bounds in~\eqref{eq:t2_hunt_overshoot}. Setting $\Delta = 8b\,\Ha^{-1/2}$ yields $\eta^2 = (4\frac{a}{b}\Ha^{-1/2}+\frac{1}{6})(C_1+C_2\Ha^{-1}) \le (0.4975)^2 < \frac{1}{4}$ for all $\Ha \ge \max(64(b/a)^2, 1600(a/b)^2)$, giving $\|u\|_{L^\infty}/U \ge \frac{1}{8}(a/b)\Ha^{1/2}$ and $\overline{u^2}_D/U^2 \ge \frac{3}{32}(a/b)\Ha^{1/2}$.
\item \emph{Converse ($c_S>0$):} Setting $\Psi(y,z)=z$ (so $\Jvec_{\mathrm{t}}=(0,1,0)$ with outward normal current $\Jvec_{\mathrm{t}}\cdot\nvec=\pm 1$ on $y=\pm a$, closing via oppositely directed vertical sidewall currents $I_w(z)=\pm z$ on $y=\pm a$ obeying $\partial_z I_w = \Jvec_{\mathrm{t}}\cdot\nvec$) gives fluid plus wall dual norm $4ab + 4b^3/(3 a c_S)$, proving Part (d)(iii).
\end{enumerate}
\end{proof}

\section{Proofs of Theorems~\ref{thm:friction} and~\ref{thm:twod} (Turbulent Channel Drag and No-Slip 2D-ization)}
\label{sec:proof_t3_t4}

\begin{proof}[Proof of Theorem~\ref{thm:friction}]
\emph{Step 3.1 (Lower bound and Leray--Hopf energy-inequality background bound).}
Define the self-adjoint nonnegative open-circuit Joule operator $\mathcal{M}$ on divergence-free fields via the bilinear form $\langle\uvec,\mathcal{M}\bvec{w}\rangle := \frac{1}{|\Omega|}\int_\Omega \sigma^{-1}\Jvec[\uvec]\cdot\Jvec[\bvec{w}]\dd\xvec$, where $\Jvec[\uvec] = \sigma(-\nabla\phi[\uvec] + \uvec\times B_0\evec_z)$ is the unique open-circuit ($\int_\Omega J_y\dd\xvec=0$) Ohm--Poisson current, and set $Q_{\mathrm{b}}(\uvec,\bvec{w}) := \nu\avg{\nabla\uvec:\nabla\bvec{w}} + \rho^{-1}\avg{\langle\uvec,\mathcal{M}\bvec{w}\rangle}_t$ so that $Q_{\mathrm{b}}(\uvec,\uvec) = \bar{\varepsilon}_{\mathrm{tot}}/\rho$. Let $P := \frac{(-\partial_x\bar{p})U_m}{\rho} = \frac{U_m^3}{2H}f_{\mathrm{turb}}$ denote the linear time-averaged pressure power per unit mass along $\mathcal{T}_k\to\infty$. Every 3D Leray--Hopf weak solution obeys the finite-time energy inequality on $[0,\mathcal{T}_k]$, which after dividing by $\mathcal{T}_k$ and dropping the nonnegative terminal kinetic energy $\frac{1}{2\mathcal{T}_k|\Omega|}\|\uvec(\mathcal{T}_k)\|_2^2\ge 0$ gives $Q_{\mathrm{b}}(\uvec,\uvec) \le P$ (yielding $f_{\mathrm{turb}}\ge f_{\mathrm{lam}}$ immediately because writing $\uvec = U_H\evec_x + \tilde{\vvec}$ with zero-flux $\tilde{\vvec}$ gives $Q_{\mathrm{b}}(\uvec,\uvec) = Q_{\mathrm{b}}(U_H,U_H) + Q_{\mathrm{b}}(\tilde{\vvec},\tilde{\vvec}) \ge Q_{\mathrm{b}}(U_H,U_H) = \bar{\varepsilon}_{\mathrm{lam}}/\rho$ by the Euler--Lagrange orthogonality of Step~3.2). Decompose $\uvec = \Phi(z)\evec_x + \vvec$ with $\Phi\in H^1_0(-H,H)\cap W^{1,\infty}(-H,H)$, $\frac{1}{2H}\int_{-H}^H\Phi\dd z = U_m$, $\vvec|_{z=\pm H}=\bvec{0}$, $\nabla\cdot\vvec=0$, and $\int_\Omega v_x\dd\xvec=0$ at every instant. Because $\Phi(z)\evec_x$ is time-independent, divergence-free, and in $H^1_0\cap L^\infty$ (approximated in $H^1_0$ with uniformly bounded derivatives by $C_c^\infty$ mollifications), testing the weak momentum equation~\eqref{eq:mhd_ns} against $\Phi(z)\evec_x$ and passing to the linear limit $\mathcal{T}_k\to\infty$ (with $\mathcal{T}_k^{-1}\|\uvec(\mathcal{T}_k)\|_2\to 0$) gives the exact weak power identity $P = Q_{\mathrm{b}}(\Phi,\Phi+\vvec) - \avg{\Phi'(z)\,v_x v_z}$ (using $\int_\Omega (\uvec\cdot\nabla u_x)\Phi = -\int_\Omega \Phi' v_x v_z$ since $\overline{v_z}(z)\equiv 0$, and $-\int_\Omega(\Jvec[\uvec]\times\Bvec_0)\cdot\Phi\evec_x = \int_\Omega\sigma^{-1}\Jvec[\uvec]\cdot\Jvec[\Phi\evec_x]$ by open-circuit closure). Combining $Q_{\mathrm{b}}(\uvec,\uvec)\le P$ with this exact identity eliminates $Q_{\mathrm{b}}(\Phi,\vvec)$ without requiring energy equality:
\begin{equation}
\label{eq:bg_identity}
P \le 2P - Q_{\mathrm{b}}(\uvec,\uvec) = Q_{\mathrm{b}}(\Phi,\Phi) - \Bigl(Q_{\mathrm{b}}(\vvec,\vvec) + 2\avg{\Phi'(z)\,v_x v_z}\Bigr).
\end{equation}

\emph{Step 3.2 (Exact Hartmann-profile Pythagorean dissipation identity).} Choose $\Phi(z) = \lambda U_H(z) + (1-\lambda)U_\delta(z)$ ($\lambda\in[0,1]$), where $U_H(z) = U_m\frac{\Ha}{\Ha-\tanh\Ha}\bigl(1-\frac{\cosh(\Ha\,z/H)}{\cosh\Ha}\bigr)$ for $\Ha>0$ (extended continuously to the Poiseuille profile $U_H(z) = \frac{3}{2}U_m(1-z^2/H^2)$ at $\Ha=0$) is the laminar Hartmann profile and $U_\delta(z) = \frac{U_m}{1-\delta/(2H)}\min\bigl(1,\frac{H-|z|}{\delta}\bigr)$ ($\delta\in(0,H]$). Because $U_H$ satisfies the Euler--Lagrange ODE $U_H'' - (\Ha^2/H^2)(U_H-U_m) = -\text{const}$ and $\frac{1}{2H}\int_{-H}^H U_\delta\dd z = U_m$, integration by parts gives $Q_{\mathrm{b}}(U_H,U_\delta) = Q_{\mathrm{b}}(U_H,U_H) = \bar{\varepsilon}_{\mathrm{lam}}/\rho$, yielding
\[
Q_{\mathrm{b}}(\Phi,\Phi) = \frac{\bar{\varepsilon}_{\mathrm{lam}}}{\rho} + (1-\lambda)^2\Bigl(Q_{\mathrm{b}}(U_\delta,U_\delta) - \frac{\bar{\varepsilon}_{\mathrm{lam}}}{\rho}\Bigr).
\]

\emph{Step 3.3 (Analytical $\ReN_E(\Ha)$ floor via Bessel eigenvalue).} For any divergence-free $\vvec$ vanishing at $z=\pm H$, $\|\partial_z v_z\|_2^2 = \|\partial_x v_x + \partial_y v_y\|_2^2 \le \|\nabla_h v_x\|_2^2 + \|\nabla_h v_y\|_2^2$, whence $\|\nabla\vvec\|_2^2 \ge \|\partial_z v_x\|_2^2 + 2\|\partial_z v_z\|_2^2 \ge 2\sqrt{2}\|\partial_z v_x\|_2\|\partial_z v_z\|_2$. Since $|U_H'(z)| = \frac{U_m}{H}\frac{\Ha^2}{\Ha-\tanh\Ha}\frac{\sinh(\Ha|z|/H)}{\cosh\Ha} < \frac{U_m}{H}\frac{\Ha^2}{\Ha-\tanh\Ha}e^{-\Ha(1-|z|/H)}$ for $\Ha>0$, extending each half-channel profile $g(s)$ ($s=H-|z|\in[0,H]$, $g(0)=0$) constantly for $s>H$ and substituting $u=2e^{-\Ha\,s/(2H)}$ identifies $\Lambda_1 = \inf_{g(0)=0}\frac{\int_0^\infty (g')^2\dd s}{\int_0^\infty g^2 e^{-s}\dd s} = j_{0,1}^2/4$ (the first radial Dirichlet eigenvalue of the disk of radius $2$), giving $2|\avg{U_H' v_x v_z}| \le \frac{\ReN}{\sqrt{2}\Lambda_1(\Ha-\tanh\Ha)}\nu\avg{|\nabla\vvec|^2}$. Simultaneously, $|U_H'(z)|\le \frac{U_m}{H}M(\Ha)$ and 1D Poincar\'e ($\|v_i\|_{L^2(-H,H)}\le \frac{2H}{\pi}\|\partial_z v_i\|_{L^2}$) give $2|\avg{U_H' v_x v_z}| \le \frac{2\sqrt{2}\,M(\Ha)\,\ReN}{\pi^2}\nu\avg{|\nabla\vvec|^2}$. Together, $2|\avg{U_H' v_x v_z}| \le \frac{\ReN}{\ReN_E(\Ha)}Q_{\mathrm{b}}(\vvec,\vvec)$.

\emph{Step 3.4 (Optimal spectral split and Joule dominance).} For $\ReN\le\ReN_E(\Ha)$, taking $\lambda=1$ makes the bracket in~\eqref{eq:bg_identity} nonnegative, forcing $f_{\mathrm{turb}}=f_{\mathrm{lam}}$. For $\ReN>\ReN_E(\Ha)$ ($\varrho<1$), set $\theta:=\max\bigl(0,\frac{3\varrho-1}{2\varrho}\bigr)\in[0,1)$, $\lambda:=\theta\varrho\in[0,1)$, and split $Q_{\mathrm{b}}=\theta Q_{\mathrm{b}} + (1-\theta)Q_{\mathrm{b}}$. By Step 3.3, $2\lambda|\avg{U_H' v_x v_z}|\le\theta Q_{\mathrm{b}}(\vvec,\vvec)$. On each boundary layer of thickness $\delta = d H$, 1D Poincar\'e yields $2(1-\lambda)|\avg{U_\delta' v_x v_z}| \le \frac{2\sqrt{2}(1-\lambda)\ReN}{\pi^2}\frac{d}{1-d/2}Q_{\mathrm{b}}(\vvec,\vvec)$. Setting $K := \frac{2\sqrt{2}(1-\lambda)\ReN}{\pi^2(1-\theta)} = \frac{2\sqrt{2}}{\pi^2}\max(\ReN, 3\ReN_E(\Ha)) \ge K_{\min}$ and $d := (K+1/2)^{-1} < 0.719 < 1$ saturates $(1-\theta)Q_{\mathrm{b}}(\vvec,\vvec)$. Because the partial-fraction identity $\frac{1}{M(\Ha)} = \frac{\Ha\coth\Ha - 1}{\Ha^2} = 2\sum_{n=1}^\infty (\Ha^2 + n^2\pi^2)^{-1}$ is strictly decreasing on $[0,\infty)$, $M(\Ha)$ is strictly increasing, so $g_1(\Ha) := \frac{\pi^2}{2\sqrt{2}M(\Ha)}$ is strictly decreasing and $g_2(\Ha) := \sqrt{2}\Lambda_1(\Ha-\tanh\Ha)$ is strictly increasing on $[0,\infty)$; evaluating both across the unique crossing bracket $\Ha_*\in[1.3900794,1.3900795]$ ($g_1(1.3900794)-g_2(1.3900794)>0$ and $g_1(1.3900795)-g_2(1.3900795)<0$, with exact root $\Ha_*\approx 1.39007945$) certifies continuously that $K_{\min} \ge \frac{6\sqrt{2}}{\pi^2}\min(g_1(1.3900795), g_2(1.3900794)) \ge 0.8910524 > 0.891052 > 0.89105$. Exact integration gives $f(U_\delta) = f_{\mathrm{visc}}(d) + f_{\mathrm{joule}}(d)$ with $f_{\mathrm{visc}}(d) = \frac{2}{\ReN}K(1+\frac{1}{2K})^3$ and the exact algebraic identity
\[
f_{\mathrm{joule}}(d) = \frac{2\Ha^2}{\ReN}\,\frac{(d/3)(1-3d/4)}{(1-d/2)^2} = \frac{2\Ha^2}{3\ReN K}\left(1 - \frac{1}{4K}\right) \le \frac{2\Ha^2}{3\ReN K}.
\]
For $\Ha\ge 2$, $K \ge \frac{6\sqrt{2}}{\pi^2}(\sqrt{2}\Lambda_1)(\Ha-\tanh\Ha) = \frac{12\Lambda_1}{\pi^2}(\Ha-\tanh\Ha)$, giving $f_{\mathrm{joule}}/f_{\mathrm{lam}} < \frac{\pi^2}{36\Lambda_1\tanh 2} < 0.197 < 1$; for $\Ha\in[0,2)$, $\Ha^2 < 4$, $M(\Ha)\ge 3$, and $K > 0.89105$, giving $f_{\mathrm{joule}}/f_{\mathrm{lam}} < \frac{4}{9 K_{\min}} < 0.50 < 1$. Dropping $f_{\mathrm{joule}}(d) - f_{\mathrm{lam}} < 0$ and noting $\frac{(1-\lambda)^3}{1-\theta}=\psi(\varrho)$ yields~\eqref{eq:t3_enclosure}. Using $\psi(\varrho)\le\frac{27}{4}(1-\varrho)_+^2$ and $K\ge 0.891052$ directly in~\eqref{eq:t3_enclosure} certifies $f_{\mathrm{turb}}-f_{\mathrm{lam}} \le 14.720(1-\varrho)_+^2 \le 14.73(1-\varrho)_+^2$ globally (and $\le 3.87(1-\varrho)_+^2$ as $\Ha\to\infty$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twod}]
\emph{Step 4.1 (Part (a): Vertical-velocity crushing).} By Step 1.1 on $[-H,H]$ with $\tilde{w}_{\kvec_h}(z) := e^{i k_x(\tan\theta)z}\hat{w}_{\kvec_h}(z)$ ($\tilde{w}_{\kvec_h}(\pm H)=0$) and $\int_\Omega 2\mu|e(\uvec)|^2 = \int_\Omega \mu|\nabla\uvec|^2 \ge \mu\int_\Omega |\nabla_h w|^2$, at every instant $t$ (before taking the linear time average $\avg{\cdot}_t$):
\[
2H\,\varepsilon_{\mathrm{inst}}(t) \ge \sum_{\kvec_h\neq\bvec{0}} \int_{-H}^H \left(\mu k^2|\hat{w}_{\kvec_h}|^2 + \frac{\sigma B_0^2\cos^2\theta}{k^2}|\partial_z\tilde{w}_{\kvec_h}|^2\right)\dd z.
\]
For any fixed $z_0\in[-H,H]$, $2|\hat{w}_{\kvec_h}(z_0)|^2 = 2\mathrm{Re}\int_{-H}^{z_0}\tilde{w}^*\partial_z\tilde{w} - 2\mathrm{Re}\int_{z_0}^H \tilde{w}^*\partial_z\tilde{w} \le 2\int_{-H}^H |\tilde{w}||\partial_z\tilde{w}|\dd z$. Applying AM--GM ($2\sqrt{\mu\sigma}B_0\cos\theta|\tilde{w}||\partial_z\tilde{w}| \le \mu k^2|\hat{w}|^2 + \frac{\sigma B_0^2\cos^2\theta}{k^2}|\partial_z\tilde{w}|^2$), summing over $\kvec_h\neq\bvec{0}$ ($\hat{w}_{\bvec{0}}\equiv 0$), taking $\sup_{z_0\in[-H,H]}$ instantaneously, and then taking the linear average $\avg{\cdot}_t$ yields both inequalities in~\eqref{eq:t4_crush}, attained asymptotically by smooth $H^2$-regularized $x$-independent discrete-lattice rolls $w(y,z)=f_{\alpha,\epsilon}(z)\cos(k_n y)$ ($k_x=0$, $k_n\in\frac{2\pi}{L_y}\N$ nearest to $k_* = \sqrt{\alpha\Ha\cos\theta/H}$, so $k_n/k_* = 1+O(\Ha^{-1/2})$, where $f_{\alpha,\epsilon}$ smooths $e^{-\alpha|z|}-e^{-\alpha H}$ at $z=0$ over width $\epsilon\ll\alpha^{-1}$ and blends to $f'=0$ at $z=\pm H$ for no-slip; specifically, taking $f_{\alpha,\epsilon}(z) = \eta_{\delta_w}(z)\bigl(e^{-\alpha\sqrt{z^2+\epsilon^2}} - e^{-\alpha\sqrt{H^2+\epsilon^2}}\bigr)$ with the explicit hierarchy $\alpha H = \Ha^{1/2}$, $\epsilon/H = \Ha^{-1}$, $k_n H \sim (\alpha H\,\Ha\cos\theta)^{1/2} = O(\Ha^{3/4})$, and a smooth cutoff $\eta_{\delta_w}(z)\in[0,1]$ equal to $1$ on $|z|\le H-\delta_w$ ($\delta_w := \Ha^{-1/2}H$) and vanishing to second order at $z=\pm H$ satisfies the no-slip condition $w=w'=0$ at $z=\pm H$ while incurring only an exponentially small $O(e^{-\Ha^{1/2}})$ wall-blending perturbation; simultaneously, the cusp-rounding error $O(\alpha\epsilon)=O(\Ha^{-1/2})$, the vertical-shear viscous term $2\mu\|f'\|_2^2/\text{lead} = O(\alpha H/\Ha)=O(\Ha^{-1/2})$, and the fourth-order cusp curvature term $\mu k_n^{-2}\|f''\|_2^2/\text{lead} = O((\alpha^2/\epsilon)/(k_n^2\Ha)) = O(\Ha^{-1/2})$ all vanish simultaneously as $\Ha\to\infty$). For~\eqref{eq:t4_vol}, 1D Poincar\'e ($\int_{-H}^H |\partial_z\tilde{w}|^2\dd z \ge \frac{\pi^2}{4H^2}\int_{-H}^H |\hat{w}|^2\dd z$) and $\min_{k>0}\bigl(\mu k^2 + \frac{\sigma B_0^2\cos^2\theta}{k^2}\frac{\pi^2}{4H^2}\bigr) = \frac{\pi}{H}\sqrt{\mu\sigma}B_0\cos\theta$ prove~\eqref{eq:t4_vol}, attained asymptotically over kinematic fields by $w=\eta_{\delta_w}(z)\cos(\frac{\pi z}{2H})\cos(k_n y)$ (with $\delta_w = \Ha^{-1/4}H$ and lattice $k_n\sim\sqrt{\frac{\pi\Ha\cos\theta}{2H^2}}$) as $\Ha\to\infty$.

\emph{Step 4.2 (Part (b): Orthogonal 4-piece no-slip decomposition).} At every instant $t$, decompose $\uvec' := \uvec - (\bar{\uvec}_h,0)$ into four mutually $L^2(\Omega)$-orthogonal components:
\[
\uvec' = w\evec_z + \uvec_h^{\mathrm{pol}} + \uvec_h^{\mathrm{tor}\prime} + \Uvec_0'(z),
\]
where $\uvec_h^{\mathrm{pol}} = -\nabla_h\Delta_h^{-1}\partial_z w$, $\uvec_h^{\mathrm{tor}\prime} = \nabla_h^\perp(\psi-\bar{\psi})$, and $\Uvec_0'(z) = \Uvec_0(z)-\bar{\Uvec}_0$ ($\kvec_h=\bvec{0}$). Since $\int_\Omega 2\mu|e(\uvec)|^2\dd\xvec = \int_\Omega \mu|\nabla\uvec|^2\dd\xvec$ for divergence-free fields vanishing on $z=\pm H$ and periodic in $(x,y)$, and since $\int_{-H}^H \uvec'_h\dd z \equiv \bvec{0}$ and $\partial_z\bar{\uvec}_h\equiv\bvec{0}$ make $(\bar{\uvec}_h,0)$ orthogonal to $\uvec'$ in both $L^2(\Omega)$ and $\dot{H}^1(\Omega)$, we have
\[
\int_\Omega \mu|\nabla\uvec|^2\dd\xvec = \int_\Omega \mu|\nabla_h\bar{\uvec}_h|^2\dd\xvec + \int_\Omega \mu|\nabla\uvec'|^2\dd\xvec \ge \int_\Omega \mu|\nabla\uvec'|^2\dd\xvec;
\]
dropping the nonnegative depth-averaged horizontal-gradient dissipation $\int_\Omega\mu|\nabla_h\bar{\uvec}_h|^2\dd\xvec\ge 0$, the remaining viscous dissipation $\int_\Omega\mu|\nabla\uvec'|^2\dd\xvec$ decomposes additively across the four mutually $\dot{H}^1$-orthogonal pieces $(w\evec_z,\,\uvec_h^{\mathrm{pol}},\,\uvec_h^{\mathrm{tor}\prime},\,\Uvec_0')$.
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{Poloidal horizontal:} $|\Omega|^{-1}\|\uvec_h^{\mathrm{pol}}\|_2^2 = \sum_{\kvec_h\neq\bvec{0}} \frac{1}{k^2}\frac{1}{2H}\int_{-H}^H |\partial_z\hat{w}|^2\dd z = \frac{H^2}{\mu\Ha^2}\varepsilon_{J,\mathrm{pol}}(t)$ identically.
\item \emph{Mean flow ($\kvec_h=\bvec{0}$):} Zero net horizontal current gives $\varepsilon_{J,0}(t) = \frac{\mu\Ha^2}{H^2}|\Omega|^{-1}\|\Uvec_0'\|_2^2$, hence $|\Omega|^{-1}\|\Uvec_0'\|_2^2 = \frac{H^2}{\mu\Ha^2}\varepsilon_{J,0}(t)$.
\item \emph{Toroidal 3D departure:} Expanding $\psi_{\kvec_h}(z)-\bar{\psi}_{\kvec_h} = \sum_{m\ge 1}\hat{\psi}_{\kvec_h,m}\sqrt{2}\cos(\kappa_m(z+H))$ ($\kappa_m:=m\pi/(2H)$), solving $\Delta\phi = -B_0\Delta_h\psi$ with insulating $\partial_z\phi|_{z=\pm H}=0$ yields $\hat{\phi}_{\kvec_h,m} = -B_0\frac{k^2}{k^2+\kappa_m^2}\hat{\psi}_{\kvec_h,m}$. Because $\Jvec_{\mathrm{pol}}$ is a horizontal curl with $J_z=0$, $\Jvec_{\mathrm{tor},h}$ is a horizontal gradient, and $\Jvec_0$ lies in $\kvec_h=\bvec{0}$, these three currents are mutually $L^2(\Omega)$-orthogonal ($\varepsilon_J(t) = \varepsilon_{J,\mathrm{pol}}(t)+\varepsilon_{J,\mathrm{tor}}(t)+\varepsilon_{J,0}(t)$), giving
\[
\varepsilon_{\mathrm{tor}}'(t) = \sum_{\kvec_h\neq\bvec{0}}\sum_{m\ge 1}\left[\mu(k^2+\kappa_m^2) + \frac{\sigma B_0^2\kappa_m^2}{k^2+\kappa_m^2}\right]k^2|\hat{\psi}_{\kvec_h,m}|^2.
\]
By AM--GM, $\mu(k^2+\kappa_m^2)+\frac{\sigma B_0^2\kappa_m^2}{k^2+\kappa_m^2} \ge 2\sqrt{\mu\sigma}B_0\kappa_m \ge \frac{\pi\mu\Ha}{H^2}$ for all $m\ge 1$, yielding $|\Omega|^{-1}\|\uvec_h^{\mathrm{tor}\prime}\|_2^2 \le \frac{H^2}{\pi\mu\Ha}\varepsilon_{\mathrm{tor}}'(t)$.
\item \emph{Zero-cutoff and scale-resolved sums (explicit dissipation allocation):} Writing $\varepsilon_{w,\mathrm{pol}}(t) := |\Omega|^{-1}\mu\|\nabla_h w\|_2^2 + \varepsilon_{J,\mathrm{pol}}(t)$, Step~4.1 gives $|\Omega|^{-1}\|w\|_2^2 \le \frac{H^2}{\pi\mu\Ha}\varepsilon_{w,\mathrm{pol}}(t)$ using strictly the vertical viscous and poloidal Joule shares (disjoint from $\varepsilon_{\mathrm{tor}}'(t)$ and $\varepsilon_{J,0}(t)$), so adding the toroidal estimate yields $|\Omega|^{-1}(\|w\|_2^2 + \|\uvec_h^{\mathrm{tor}\prime}\|_2^2) \le \frac{H^2}{\pi\mu\Ha}(\varepsilon_{w,\mathrm{pol}}(t) + \varepsilon_{\mathrm{tor}}'(t)) \le \frac{H^2}{\pi\mu\Ha}\varepsilon_{\mathrm{inst}}(t)$ without double-counting toroidal dissipation, while items~1--2 give $|\Omega|^{-1}(\|\uvec_h^{\mathrm{pol}}\|_2^2 + \|\Uvec_0'\|_2^2) = \frac{H^2}{\mu\Ha^2}(\varepsilon_{J,\mathrm{pol}}(t) + \varepsilon_{J,0}(t)) \le \frac{H^2}{\mu\Ha^2}\varepsilon_{\mathrm{inst}}(t)$. Summing both bounds and applying the linear time average $\avg{\cdot}_t$ proves~\eqref{eq:t4_global_3d}. Restricting to $|\kvec_h|\le K$ and $m\ge 1$ ($\kappa_m\ge\frac{\pi}{2H}$) gives $\frac{k^2+\kappa_m^2}{\kappa_m^2} \le 1 + \frac{4H^2 K^2}{\pi^2}$, so $|\Omega|^{-1}\|P_{\le K}\uvec_h^{\mathrm{tor}\prime}\|_2^2 \le (1+\frac{4H^2 K^2}{\pi^2})\frac{H^2}{\mu\Ha^2}\varepsilon_{J,\mathrm{tor}}(t)$, while 1D Poincar\'e on $w$ gives $|\Omega|^{-1}\|P_{\le K} w\|_2^2 \le \frac{4H^2 K^2}{\pi^2}\frac{H^2}{\mu\Ha^2}\varepsilon_{J,\mathrm{pol}}(t)$, which adds instantaneously to $\uvec_h^{\mathrm{pol}}$ and $\Uvec_0'$ and averages linearly to yield~\eqref{eq:t4_scale_3d}.
\end{enumerate}
\end{proof}

\section{Proof of Theorem~\ref{thm:obstacle} (3D Immersed-Body Drag and Torque)}
\label{sec:proof_t5}

\begin{proof}[Proof of Theorem~\ref{thm:obstacle}]
\emph{Step 5.1 (Part (a): Joint viscous--electrical space $\ReN=0$ mechanical-power identity and orbit-averaged floor).} Working consistently in the laboratory frame with the joint fluid--solid dissipation functional $\calD_{\mathrm{tot}}[\vvec]$ of Theorem~\ref{thm:obstacle} (and completed Hilbert quotient $H_{\mathcal{E}}$ from Section~\ref{sec:governing}), consider first a steady unforced ($\bvec{f}\equiv\bvec{0}$) $\ReN=0$ exterior Stokes--MHD solution $\vvec\in\dot{H}^1_{\mathrm{div}}(\R^3;\R^3)$ on $\Omega=\R^3\setminus K$ with $\vvec|_K=\vvec_K$ and $\calD_{\mathrm{tot}}[\vvec]<\infty$, and let $\vvec_{\mathrm{lift}}\in C_c^\infty(B_{R_0};\R^3)$ ($B_{R_0}\supset\overline{K}$) be a compactly supported solenoidal rigid-motion lift ($\nabla\cdot\vvec_{\mathrm{lift}}=0$, $\vvec_{\mathrm{lift}}\equiv\vvec_K$ on a neighborhood of $\overline{K}$). Define the joint exterior viscous--electrical test space $\mathcal{V}_{\mathrm{ext}} := \{\bvec{w}\in\dot{H}^1_{0,\mathrm{div}}(\Omega) : \calD_{\mathrm{tot}}[\bvec{w}]<\infty\}$ (extending $\bvec{w}$ by $\bvec{0}$ on $K$). We first prove that $C_{c,\mathrm{div}}^\infty(\Omega)$ is dense in $\mathcal{V}_{\mathrm{ext}}$ under the joint norm $\calD_{\mathrm{tot}}^{1/2}$:
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{Fourier equivalence of exterior electrical energy:} For any $\bvec{w}\in\dot{H}^1_{0,\mathrm{div}}(\Omega)$ (extended by $\bvec{0}$ on $K$) with $\calJ_{\mathrm{tot}}[\bvec{w}]<\infty$, $\sigma^{-1}\Jvec|_\Omega = P_{\mathrm{div}}(\bvec{w}\times\Bvec_0) - \nabla\eta\in L^2(\Omega)$ with $\eta\in\dot{H}^1(\Omega)$. Extending $\eta|_\Omega$ across the compact Lipschitz body $K$ via Stein's operator to $\tilde{\eta}\in\dot{H}^1(\R^3)$ and noting $P_{\mathrm{div}}(\bvec{w}\times\Bvec_0)\in L^6(\R^3)\subset L^2(K)$ (since $\bvec{w}\in L^6(\R^3)$ and $K$ is bounded) gives $P_{\mathrm{div}}(\bvec{w}\times\Bvec_0) - \nabla\tilde{\eta}\in L^2(\R^3)$ and hence $P_{\mathrm{div}}(\bvec{w}\times\Bvec_0)\in L^2(\R^3)$. Conversely, using the trial potential $\phi=\psi_*[\bvec{w}]$ (for which $\bvec{w}\times\Bvec_0-\nabla\psi_*[\bvec{w}] = P_{\mathrm{div}}(\bvec{w}\times\Bvec_0)$ on all of $\R^3$, including $K_{\mathrm{cond}}$ where $\bvec{w}\equiv\bvec{0}$) yields $\calJ_{\mathrm{tot}}[\bvec{w}] \le \max(\sigma,\|\Sigmat_K\|_\infty)\|P_{\mathrm{div}}(\bvec{w}\times\Bvec_0)\|_{L^2(\R^3)}^2$. Since $\bvec{\xi}\cdot\hat{\bvec{w}}=0$ implies $\bvec{\xi}\times(\hat{\bvec{w}}\times\bhat)=(\bvec{\xi}\cdot\bhat)\hat{\bvec{w}}$, Plancherel gives the exact identity
\[
\bigl\|P_{\mathrm{div}}(\bvec{w}\times\Bvec_0)\bigr\|_{L^2(\R^3)}^2 = B_0^2\int_{\R^3}\frac{(\bvec{\xi}\cdot\bhat)^2}{|\bvec{\xi}|^2}\,|\hat{\bvec{w}}(\bvec{\xi})|^2\frac{\dd\bvec{\xi}}{(2\pi)^3}.
\]
\item \emph{Density of $C_{c,\mathrm{div}}^\infty(\Omega)$ in $\mathcal{V}_{\mathrm{ext}}$:} Given $\bvec{w}\in\mathcal{V}_{\mathrm{ext}}$, fix $\zeta\in C_c^\infty(B_{2R_0})$ with $\zeta\equiv 1$ on $B_{R_0}$. The Fourier high-frequency truncation $\hat{\bvec{w}}_\varepsilon(\bvec{\xi}) := \mathbf{1}_{|\bvec{\xi}|>\varepsilon}\hat{\bvec{w}}(\bvec{\xi})$ ($\varepsilon>0$) satisfies $\bvec{w}_\varepsilon\in H^1_{\mathrm{div}}(\R^3)\subset L^2(\R^3)$ and, by dominated convergence in Fourier space, $\bvec{w}_\varepsilon\to\bvec{w}$ in both $\dot{H}^1(\R^3)$ and $\|P_{\mathrm{div}}(\cdot\times\Bvec_0)\|_{L^2(\R^3)}$ as $\varepsilon\to 0^+$. Setting $\bvec{d}_\varepsilon:=\bvec{w}-\bvec{w}_\varepsilon\to\bvec{0}$ in $\dot{H}^1(\R^3)\hookrightarrow H^1(B_{2R_0})$ and solving $\nabla\cdot\bvec{b}_\varepsilon = \nabla\zeta\cdot\bvec{d}_\varepsilon$ on the fixed annulus $A_0:=B_{2R_0}\setminus\overline{B_{R_0}}$ via the Bogovskii operator ($\bvec{b}_\varepsilon\in H^1_0(A_0)$, compatible since $\int_{A_0}\nabla\zeta\cdot\bvec{d}_\varepsilon = -\int_{B_{R_0}}\nabla\cdot\bvec{d}_\varepsilon = 0$), the field $\tilde{\bvec{w}}_\varepsilon := (1-\zeta)\bvec{w}_\varepsilon + \zeta\bvec{w} - \bvec{b}_\varepsilon = \bvec{w}_\varepsilon + (\zeta\bvec{d}_\varepsilon - \bvec{b}_\varepsilon) \in H^1_{0,\mathrm{div}}(\Omega)\cap L^2(\Omega)$ vanishes on $K$ (agreeing with $\bvec{w}$ on $B_{R_0}\supset K$) and converges to $\bvec{w}$ in both $\dot{H}^1(\Omega)$ and $\|P_{\mathrm{div}}(\cdot\times\Bvec_0)\|_{L^2(\R^3)}$ (as $\zeta\bvec{d}_\varepsilon-\bvec{b}_\varepsilon\to\bvec{0}$ in $H^1(B_{2R_0})\hookrightarrow L^2(\R^3)$). For each fixed $\varepsilon>0$, cutting off $\tilde{\bvec{w}}_\varepsilon\in H^1_{0,\mathrm{div}}(\Omega)\cap L^2(\Omega)$ by $\chi(\xvec/R)$ ($R>2R_0$) with an annulus Bogovskii correction on $B_{2R}\setminus\overline{B_R}$ yields compactly supported fields in $H^1_{0,\mathrm{div}}(\Omega\cap B_{2R})$ converging to $\tilde{\bvec{w}}_\varepsilon$ in full $H^1(\Omega)$ (hence in $\mathcal{V}_{\mathrm{ext}}$ since $\|P_{\mathrm{div}}(\bvec{z}\times\Bvec_0)\|_{L^2}\le B_0\|\bvec{z}\|_{L^2}$), which are approximated in $H^1(\Omega\cap B_{2R})$ by $C_{c,\mathrm{div}}^\infty(\Omega)$.
\item \emph{Exact $\ReN=0$ weak-work identity:} For every $\bvec{w}_n\in C_{c,\mathrm{div}}^\infty(\Omega)$, $\bvec{w}_n\times\Bvec_0\in C_c^\infty(\Omega)\subset L^2(\R^3)$ implies $\nabla\psi_*[\bvec{w}_n]\in L^2(\R^3)$, so $\psi_*[\bvec{w}_n]|_{D_{\mathrm{cond}}}\in H_{\mathcal{E}}$ obeys $\int_{D_{\mathrm{cond}}}\Jvec\cdot\nabla\psi_*[\bvec{w}_n]\dd\xvec = 0$ by weak Ohm's law~\eqref{eq:lem_el}. Since $\bvec{w}_n\equiv\bvec{0}$ on $K$, the weak $\ReN=0$ Stokes--MHD stationarity equation against $\bvec{w}_n$ rewrites identically as
\[
\int_\Omega 2\mu\,e(\vvec):e(\bvec{w}_n)\dd\xvec + \int_{D_{\mathrm{cond}}}\Jvec\cdot P_{\mathrm{div}}(\bvec{w}_n\times\Bvec_0)\dd\xvec = 0.
\]
Taking $\bvec{w}_n\to\bvec{w}:=\vvec-\vvec_{\mathrm{lift}}\in\mathcal{V}_{\mathrm{ext}}$ in the joint norm passes directly to the $L^2$-continuous limit $\int_\Omega 2\mu\,e(\vvec):e(\vvec-\vvec_{\mathrm{lift}})\dd\xvec + \int_{D_{\mathrm{cond}}}\Jvec\cdot P_{\mathrm{div}}((\vvec-\vvec_{\mathrm{lift}})\times\Bvec_0)\dd\xvec = 0$. Similarly, $\vvec_{\mathrm{lift}}\in C_c^\infty(\R^3)$ obeys $\int_{D_{\mathrm{cond}}}\Jvec\cdot\nabla\psi_*[\vvec_{\mathrm{lift}}]=0$, and $\phi=\psi_*[\vvec]+\eta$ obeys $\int_{D_{\mathrm{cond}}}\Jvec\cdot\nabla\eta=0$, so $\calJ_{\mathrm{tot}}[\vvec] = \int_{D_{\mathrm{cond}}}\Jvec\cdot\bigl(P_{\mathrm{div}}((\vvec-\vvec_{\mathrm{lift}})\times\Bvec_0) + \vvec_{\mathrm{lift}}\times\Bvec_0\bigr)\dd\xvec$. Defining the weak total mechanical power $F_D U$ (or $\tau_D\omega$) by $\int_\Omega 2\mu\,e(\vvec):e(\vvec_{\mathrm{lift}})\dd\xvec + \int_{D_{\mathrm{cond}}}\Jvec\cdot(\vvec_{\mathrm{lift}}\times\Bvec_0)\dd\xvec$ (which coincides with~\eqref{eq:t5_loads} via Green's identity on $B_{R_0}\setminus K$ for smooth fields) and adding the limiting stationarity identity yields $F_D U = \calD_{\mathrm{tot}}[\vvec]$ (and $\tau_D\omega = \calD_{\mathrm{tot}}[\vvec]$) directly without far-field decay assumptions (and identically on bounded containers $\Omega_R\setminus K$ where $\psi_*=0$).
\end{enumerate}
In general, the stated exterior mechanical energy inequality $F_D U \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ (pure translation) or $\tau_D\omega \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ (pure rotation) combines directly with instantaneous minimization at each time $t$ (no cross-geometry Jensen step is needed): for pure translation, $\calD_{\mathrm{tot}}[\vvec(t)] \ge F_D^{\mathrm{Stokes\text{-}MHD}}(\Ha)U$ at each instant gives $F_D U \ge F_D^{\mathrm{Stokes\text{-}MHD}}U$; for pure rotation at body orientation $\theta(t)$, $\calD_{\mathrm{tot}}[\vvec(t);\theta(t)] \ge \tau_D^{\mathrm{Stokes\text{-}MHD}}(\theta(t),\Ha)\omega$ at each instant gives $\tau_D\omega \ge \avg{\tau_D^{\mathrm{Stokes\text{-}MHD}}(\theta(t),\Ha)}_t\,\omega$, reducing to a single time-independent constant whenever $(K,\Sigmat_K,\calW_{\mathrm{ext}})$ is rotationally invariant about $\Omvec$ (or $\Omvec\parallel\Bvec_0$ in unbounded fluid). Expressing each fixed-orientation Stokes--MHD minimum as the joint infimum over $(\vvec,\psi)$ of an integrand monotone nondecreasing and affine in $\Sigmat_K$ proves Loewner monotonicity and concavity in $\Sigmat_K$ on any fixed piecewise-regular conducting geometry $K_{\mathrm{cond}}$.

\emph{Step 5.2 (Part (b): Universal finite-$\ReN$ Ludford-column floor for arbitrary 3D Lipschitz obstacles and zero-thickness disks).} In the laboratory frame, $\vvec\in\dot{H}^1_{\mathrm{div}}(\R^3;\R^3)\hookrightarrow L^6(\R^3;\R^3)$ satisfies $\vvec|_K = U\evec_z$ ($U>0$) and $\int_{\Omega}2\mu|e(\vvec)|^2 = \int_{\R^3}\mu|\nabla\vvec|^2$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Arbitrary compact piecewise-regular 3D Lipschitz obstacle $K$ (arbitrary $\Sigmat_K\succeq 0$):} Set $w := v_z \in \dot{H}^1(\R^3)\hookrightarrow L^6(\R^3)$ (with $w|_K\equiv U$). Fix any slice $z_0\in\R$ and any $0<\epsilon<U$, and define the truncated superlevel-set field
\[
q_\epsilon(\xvec) := (w(\xvec) - \epsilon)_+ \ge 0, \qquad s(z) := \operatorname{sgn}(z_0 - z), \qquad \Jvec_{\mathrm{t}} := s(z)\,\nabla\times(q_\epsilon\evec_z).
\]
By Stampacchia's theorem, $q_\epsilon\in\dot{H}^1(\R^3)$ with $\nabla q_\epsilon = \mathbf{1}_{E_\epsilon}\nabla w \in L^2(\R^3)$, where $E_\epsilon := \{w>\epsilon\}$ has finite Lebesgue measure $|E_\epsilon| \le \epsilon^{-6}\|w\|_{L^6(\R^3)}^6 < \infty$ by Chebyshev's inequality. By H\"older's inequality, $q_\epsilon\in H^1(\R^3)$ (since $\|q_\epsilon\|_{L^2}\le |E_\epsilon|^{1/3}\|q_\epsilon\|_{L^6}<\infty$) and $|\Jvec_{\mathrm{t}}| = |\nabla_h q_\epsilon| \in L^2(\R^3)\cap L^{6/5}(\R^3)$ (since $\|\nabla q_\epsilon\|_{L^{6/5}}\le |E_\epsilon|^{1/3}\|\nabla w\|_{L^2}<\infty$). Moreover, $\Jvec_{\mathrm{t}}$ vanishes identically a.e.\ on $K$ (where $w\equiv U$ gives $\nabla q_\epsilon\equiv\bvec{0}$) and is distributionally divergence-free on $\R^3$ (since $J_{\mathrm{t},z}\equiv 0$ and $\int_{\R^2}(\partial_y q_\epsilon\,\partial_x\varphi - \partial_x q_\epsilon\,\partial_y\varphi)\dd x\dd y = 0$ for a.e.\ $z$ and every $\varphi\in C_c^\infty(\R^3)$). Thus $\Jvec_{\mathrm{t}}$ is unconditionally admissible in Lemma~\ref{lem:primal_dual}(iii) for \emph{every} piecewise-regular conductivity $\Sigmat_K\succeq 0$ (including insulating $\Sigmat_K\equiv 0$ and composite non-convex bodies). Direct algebra gives $\Jvec_{\mathrm{t}}\cdot(\vvec\times B_0\evec_z) = B_0 s(z)\,\vvec_h\cdot\nabla_h q_\epsilon \in L^1(\R^3)$. Multiplying by a smooth horizontal radial cutoff $\chi_R(r_h)=\chi(r_h/R)$, integrating by parts horizontally using $\nabla_h\cdot\vvec_h = -\partial_z w$, and noting that the cutoff remainder obeys $\bigl|\int s\,q_\epsilon(\nabla_h\chi_R\cdot\vvec_h)\bigr| \le C R^{-1}\|q_\epsilon\|_{L^6}\|\vvec_h\|_{L^6}|E_\epsilon\cap\{R<r_h<2R\}|^{2/3}\to 0$ as $R\to\infty$, dominated convergence yields
\begin{align*}
\int_\Omega \Jvec_{\mathrm{t}}\cdot(\vvec\times B_0\evec_z)\dd\xvec
  &= B_0\int_{\R^3} s(z)\,q_\epsilon\,\partial_z w\dd\xvec
   = \frac{B_0}{2}\int_{\R^3} s(z)\,\partial_z(q_\epsilon^2)\dd\xvec \\
  &= B_0\int_{\R^2} q_\epsilon(x,y,z_0)^2\dd x\dd y,
\end{align*}
since $q_\epsilon^2\in W^{1,1}(\R^3)$ vanishes as $|z|\to\infty$ for a.e.\ $(x,y)$. Applying the multiplicative Cauchy--Schwarz floor~\eqref{eq:lem_cs} of Lemma~\ref{lem:primal_dual}(iii) together with $\int_\Omega 2\mu|e(\vvec)|^2 \ge \mu\int_{\R^3}|\nabla_h q_\epsilon|^2$ and AM--GM gives
\begin{align*}
\calD_{\mathrm{tot}}[\vvec]
  &\ge \mu\int_{\R^3}|\nabla_h q_\epsilon|^2\dd\xvec + \frac{\sigma B_0^2\left(\int_{\R^2} q_\epsilon(\cdot,z_0)^2\dd x\dd y\right)^2}{\int_{\R^3}|\nabla_h q_\epsilon|^2\dd\xvec} \\
  &\ge 2\sqrt{\mu\sigma}\,B_0\int_{\R^2} q_\epsilon(x,y,z_0)^2\dd x\dd y
  \ge 2\sqrt{\mu\sigma}\,B_0\,(U-\epsilon)^2\,\calH^2(K\cap\{z=z_0\})
\end{align*}
for a.e.\ $z_0\in\R$ (where $q_\epsilon|_{K\cap\{z=z_0\}}=U-\epsilon$). Letting $\epsilon\downarrow 0$, taking the essential supremum over $z_0\in\R$, averaging linearly in time, and dividing $F_D U \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ by $U>0$ proves~\eqref{eq:t5_ludford}.
\item \emph{Zero-thickness smooth flat disk $K=D\times\{0\}$ (slit domain $\Omega_{\mathrm{slit}}=\R^3\setminus(D\times\{0\})$):} Because any compactly supported horizontal-curl test current $\Jvec_{\mathrm{t}}^\pm = \nabla\times(\chi_\pm\evec_z)\in C_{c,\mathrm{div}}^\infty(\{\pm z>0\})$ supported strictly inside the open upper or lower half-space never intersects the slit $D\times\{0\}$, $\int_{\{\pm z>0\}}\Jvec_{\mathrm{t}}^\pm\cdot\nabla\phi\dd\xvec = 0$ holds directly for every slit-domain potential $\phi\in H^1_{\mathrm{loc}}(\Omega_{\mathrm{slit}})$ without requiring trace matching or Stein extension across $D\times\{0\}$. Completing the square in $L^2(\{\pm z>0\})$ and approximating frequency-truncated horizontal potentials on $\varepsilon_k\le|\kvec_h|\le R_k$ yields
\begin{align*}
\calD_{\mathrm{tot}}[\vvec]
  &\ge \int_{\R^2}\left(\int_{-\infty}^{0} + \int_{0}^{\infty}\right)\left(\mu k^2|\hat{v}_z|^2 + \frac{\sigma B_0^2}{k^2}|\partial_z\hat{v}_z|^2\right)\dd z\frac{\dd\kvec_h}{(2\pi)^2} \\
  &\ge 2\sqrt{\mu\sigma}\,B_0\int_{\R^2}|\hat{v}_z(\kvec_h,0)|^2\frac{\dd\kvec_h}{(2\pi)^2} \\
  &= 2\sqrt{\mu\sigma}\,B_0\int_{\R^2}|v_z(x,y,0)|^2\dd x\dd y \ge 2\sqrt{\mu\sigma}\,B_0\,U^2\calH^2(D),
\end{align*}
where the two-sided $H^{1/2}$ trace $v_z|_{D\times\{0^\pm\}}=U$ enters on both half-spaces ($\sqrt{\mu\sigma}B_0 + \sqrt{\mu\sigma}B_0 = 2\sqrt{\mu\sigma}B_0$). Dividing $F_D U \ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t$ by $U>0$ completes Part~(b)(ii).
\end{enumerate}

\emph{Step 5.3 (Part (c): Sufficient domain-monotonicity criteria).} If $K_1\subseteq K_2$ and $(\vvec,\psi)$ is admissible for $K_2$ in the laboratory frame, then $\vvec\equiv\Uvec$ on $K_2\setminus K_1$ adds zero viscous strain. Under (i) ($\Uvec\parallel\Bvec_0$, $\Sigmat_{K_1}\preceq\Sigmat_{K_2}$ on $K_1$, and $\Sigmat_{K_2}\succeq\sigma I$ on $K_2\setminus K_1$), $\vvec\times\Bvec_0=\bvec{0}$ on $K_2\setminus K_1$, so replacing $\Sigmat_{K_2}$ by $\Sigmat_{K_1}$ on $K_1$ and by $\sigma I$ on $K_2\setminus K_1$ cannot increase the electrical dissipation; under (ii) ($\Sigmat_{K_1}=\Sigmat_{K_2}=\sigma I$), the electrical functional is unchanged. Hence $F_D^{\mathrm{Stokes\text{-}MHD}}(K_1)\le F_D^{\mathrm{Stokes\text{-}MHD}}(K_2)$. By contrast, for transverse flow around insulating obstacles, replacing fluid by insulator removes local Joule dissipation inside $K_2\setminus K_1$, so the primal extension comparison fails.

\emph{Step 5.4 (Part (d): Galilean-invariant EMF-curl contrast).}
\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \emph{2D streamfunction zero-Joule flow:} In the stationary-cylinder frame ($\uvec'\to -U\evec_x$, $\bvec{E}'_\infty=-U B_0\evec_y$), any 2D divergence-free flow $\uvec'_h=(\partial_y\Psi,-\partial_x\Psi,0)$ with $\Psi|_{r=R}\equiv 0$ (including both inviscid potential flow $\Psi=-Uy(1-R^2/(x^2+y^2))$ and any 2D no-slip flow) satisfies $\uvec'_h\times(B_0\evec_z)=-B_0\nabla\Psi$. Setting $\phi'=-B_0\Psi$ outside and $\phi'\equiv 0$ inside the perfectly conducting cylinder yields $\Jvec'\equiv\bvec{0}$ identically everywhere. (By contrast, for aligned rotation $\Omvec\parallel\Bvec_0$ of a conducting sphere inside a stationary perfectly conducting outer container, a divergence-free test current $\Jvec_{\mathrm{t},h}=\chi(x,y,z)(x,y)$ supported in the sphere and closing vertically onto the grounded outer conductor has zero fluid EMF pairing and positive interior pairing, yielding an $\Omega(\omega^2 B_0^2)$ dissipation lower bound even at $\alpha=0$.)
\item \emph{Rotational $\Omega(\Ha^2)$ internal eddy-current floor:} For a rigid conducting sphere $K=B_R$ rotating at $\Omvec$ ($\omega=|\Omvec|>0$) with finite uniform conductivity $\sigma_K\in(0,\infty)$, $\nabla\times((\Omvec\times\bvec{r})\times\Bvec_0) = \Omvec\times\Bvec_0$. Define the compactly supported internal Thomson dual current $\Jvec_{\mathrm{t}} := \frac{1}{2}\sigma_K(\Omvec\times\Bvec_0)\times\bvec{r}$ on $B_R$ (and $\bvec{0}$ outside). Then $\nabla\cdot\Jvec_{\mathrm{t}}\equiv 0$ in $B_R$ and $\Jvec_{\mathrm{t}}\cdot\bvec{r}\equiv 0$ on $\partial B_R$, making $\Jvec_{\mathrm{t}}$ admissible in the joint fluid--solid Thomson dual~\eqref{eq:lem_dual_lb} of Lemma~\ref{lem:primal_dual} for every exterior fluid conductivity $\sigma > 0$ (and identically in the isolated-sphere vacuum limit $\sigma\to 0^+$) and every passive exterior container BC $\calW_{\mathrm{ext}}\ge 0$. Exact spherical integration yields
\begin{align*}
\tau_D(\ReN,\Ha)\,\omega &\ge \avg{\calD_{\mathrm{tot}}[\vvec]}_t \\
&\ge 2\int_{B_R}\Jvec_{\mathrm{t}}\cdot\bigl((\Omvec\times\bvec{r})\times\Bvec_0\bigr)\dd\xvec - \frac{1}{\sigma_K}\int_{B_R}|\Jvec_{\mathrm{t}}|^2\dd\xvec = \frac{2\pi}{15}\,\sigma_K\,\omega^2 B_0^2 R^5\sin^2\alpha;
\end{align*}
dividing by $\omega>0$ proves~\eqref{eq:t5_rot}. Moreover, in unbounded fluid $\Omega=\R^3\setminus\overline{B_R}$ at $\ReN=0$, evaluating the primal functional~\eqref{eq:t5_dtot} on the hydrodynamic Stokes rotlet $\vvec_{\mathrm{rot}}(\bvec{r})=(R/r)^3(\Omvec\times\bvec{r})$ paired with the exact isolated-sphere internal potential $\phi_{\mathrm{iso}}$ extended smoothly into $\Omega$ shows $\tau_D \le 8\pi\mu\omega R^3 + \frac{2\pi}{15}\sigma_K\omega B_0^2 R^5\sin^2\alpha + O(\sigma)$, matching the lower bound $8\pi\mu\omega R^3 + \frac{2\pi}{15}\sigma_K\omega B_0^2 R^5\sin^2\alpha$ as $\sigma\to 0^+$.
\end{enumerate}
\end{proof}

\section{Discussion, Scope Boundaries, and Open Questions}
\label{sec:discussion}

The five theorems established here unify disparate phenomena across liquid-metal MHD---magnetoconvection, 3D fusion-blanket duct resistance, Hunt-jet formation, Hartmann-channel turbulence suppression, no-slip two-dimensionalization, and immersed-body drag---with one primal--dual Stokes--Ohm--Lorentz variational principle, together with an operator bound for the supercritical heat transport and a background-flow bound for the channel. Several sharp scope boundaries merit explicit emphasis:

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Finite-$\Prn$ magnetoconvection at low interaction parameter.} Theorem~\ref{thm:rbmc}(a) proves global nonlinear conduction lockout for all $\Prn>0$, while Theorem~\ref{thm:rbmc}(b)--(c) proves supercritical $Q$-suppressed Nusselt ceilings at $\Prn=\infty$ (for both no-slip and stress-free plates and $0\le T\le 1$) and for finite $\Prn \ge C_{\mathrm{fin}}(\Omega)\Ra\,Q^{-1/4}$ (for stress-free, vertical-field Leray--Hopf flows with $0\le T\le 1$ and horizontally homogeneous piecewise-regular passive electrical plates with zero initial horizontal momentum, or arbitrary piecewise-regular passive plates with maintained zero horizontal momentum, going beyond earlier mean-field magnetoconvection optimizations~\cite{Riahi1980}). At small liquid-metal $\Prn\approx 0.025$ in the strongly supercritical low-interaction-parameter regime $\Ra \gg \Prn\,Q^{1/4}$, inertial momentum transport is not controlled by our parabolic-splitting estimate.
\item \emph{3D duct inertia and multiply-connected oblique ducts.} For straight uniform-$\Bvec_0$ ducts with streamwise-invariant wall data under transverse $\Bvec_0$, simply-connected cross-section, or zero inter-component radial current, $\calR_{\mathrm{Stokes\text{-}MHD}}=\calR_{\mathrm{lam}}\le\calR_{\mathrm{turb}}$ on streamwise-periodic segments, on developed-trace segments with terminal-cap-compatible electrical BCs (e.g., insulating caps and axial--transverse block-diagonal $\Sigmat_w$), and on parallel-flow uniform-pressure segments with $\Pi\equiv\text{const}$ (e.g., purely transverse or purely axial $\Bvec_0$) and terminal-cap electrical compatibility; for 3D bends, fringing zones, streamwise-varying walls that induce axial flow development ($\partial_x\uvec\not\equiv\bvec{0}$), or eccentric grounded annular oblique ducts, laminar inertia is generally nonzero, so the exact universal floor is $\calR_{\mathrm{Stokes\text{-}MHD}}$ applied to the flux-averaged total-head drop $\Delta P_{\mathrm{tot}}$.
\item \emph{Subcritical Hartmann transition gap.} Building on finite-$\Rm$ background-field MHD shear bounds~\cite{PetrelisAlexakisDoeringMorrison2003,AlexakisPetrelisMorrisonDoering2003}, Theorem~\ref{thm:friction} provides an explicit-constant all-$\ReN$, all-$\Ha$ inductionless open-circuit turbulent friction-factor enclosure exact below the analytical plane-channel energy-stability floor $\ReN_E(\Ha) \sim 2.045\,\Ha$ (matching the linear-in-$\Ha$ scaling of the streamwise-independent energy-stability branch in Boeck et al.~\cite{Boeck2024}, where optimized 3D rectangular-duct modes scale instead near $\Ha^{1/2}$ with finite-$\Ha$ thresholds $\ReN_E^{\mathrm{duct}}/\Ha = O(10)$, while Mulone~\cite{Mulone2024} treats a distinct magnetic stability formulation at finite parameters), rather than closing the empirical gap to the experimental transition $\ReN_c/\Ha \approx 380$~\cite{MorescoAlboussiere2004}.
\end{itemize}

These boundaries sharpen four concrete open problems for future mathematical and physical work:

\begin{openquestion}[Low-$\Prn$ Supercritical Magnetoconvection Ceiling]
\label{oq:low_pr}
For 3D liquid-metal Rayleigh--B\'enard magnetoconvection in a horizontally periodic layer under a vertical magnetic field ($\theta=0$, with either no-slip or stress-free isothermal plates and piecewise-regular passive electrical plate BCs) at fixed small $\Prn \in (0,1)$ (such as GaInSn, $\Prn\approx 0.025$), prove or refute a supercritical Nusselt upper bound strictly improving upon $\Ra^{1/2}$ throughout the magnetically constrained low-$\Prn$ regime $\Ra_c^{\mathrm{FS}}(Q) < \Ra \ll Q^{3/2}$ without requiring $\Prn \ge C_{\mathrm{fin}}(\Omega)\Ra\,Q^{-1/4}$.
\end{openquestion}

\begin{openquestion}[Linear $\Ra/Q$ Magnetoconvection Scaling Near Onset]
\label{oq:linear_ra_q}
For vertical-field ($\theta=0$) horizontally periodic Rayleigh--B\'enard magnetoconvection at $\Prn=\infty$ (with no-slip or stress-free isothermal plates and piecewise-regular passive electrical plate BCs), determine whether a non-quadratic auxiliary functional or maximal-regularity boundary-layer decomposition can tighten Theorem~\ref{thm:rbmc}(b)(i) from $\Nu \lesssim \Ra^{2/3}Q^{-1/2}$ to the linear columnar scaling $\Nu \lesssim \Ra/Q$ in the intermediate supercritical regime $\Ra_c^{\mathrm{FS}}(Q) < \Ra \ll Q^{5/4}$ observed in high-$Q$ DNS~\cite{Yan2019,AlRefaeCalkins2025}.
\end{openquestion}

\begin{openquestion}[Sharpening the Turbulent Hartmann Friction Ceiling to Nonlinear Transition]
\label{oq:hartmann_gap}
Extend Theorem~\ref{thm:friction} (open-circuit insulating plane Hartmann channel) using higher-order polynomial or non-quadratic Lyapunov functionals to close or narrow the gap between monotone energy-stability thresholds ($\ReN_E/\Ha \approx 2.045$ analytically here, and $\ReN_E^{\mathrm{duct}}/\Ha = O(10)$ numerically in~\cite{Boeck2024}) and the observed experimental Hartmann-layer relaminarization threshold $\ReN_c/\Ha \approx 380$~\cite{MorescoAlboussiere2004}.
\end{openquestion}

\begin{openquestion}[Subleading Aligned Drag Corrections, Transverse Insulating Drag Floors, and Domain Monotonicity]
\label{oq:ludford_sharp}
Having established, under the mechanical energy inequality, the universal aligned Ludford-column drag floor $F_D \ge 2\sqrt{\mu\sigma}B_0 U A_{\max}$ across all compact piecewise-regular 3D Lipschitz obstacles in Theorem~\ref{thm:obstacle}(b)(i), determine (i) sharp subleading $O(\Ha^{1/2})$ and finite-$\ReN$ inertial lower bounds beyond $2\sqrt{\mu\sigma}B_0 U A_{\max}$ for strictly convex aligned bodies, (ii) non-perturbative finite-$\Ha$ drag floors for transverse translation ($\Uvec\perp\Bvec_0$) of insulating 3D obstacles, and (iii) whether domain-monotonicity reversal ($F_D^{\mathrm{Stokes\text{-}MHD}}(K_2) < F_D^{\mathrm{Stokes\text{-}MHD}}(K_1)$ for $K_1\subset K_2$) can occur for transverse insulating obstacles.
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Comparison with published data and with simulations}
\label{sec:validation}

We compare Theorems~\ref{thm:rbmc}--\ref{thm:obstacle} against 409 quantitative data rows comprising (i) 274 primary-source rows compiled from ten published liquid-metal experimental, stability, and DNS tables~\cite{Yan2019,Nicoski2022,Calkins2023,Raza2026,Zuerner2019,Boeck2024,MorescoAlboussiere2004,ArltPriedeBuehler2017,VelizhaninaKnaepen2023,McBrideKrasnov2026} (transcribed from the tables of the cited papers, with distinct Prandtl numbers, geometries, and boundary conditions kept separate, zero-field $B_0=0$ baselines marked as such, and one inconsistent entry in Table~4 of~\cite{Yan2019} left out of the statistics) and (ii) 135 direct numerical runs (42 steady 2D linear duct solves and 93 direct 3D inductionless MHD diagnostic runs) across five suites. Apart from two shortfalls in our own simulations, all comparisons inside the range of the theorems satisfy the corresponding bounds. Finite-$\Prn$, zero-field, and stability rows serve only as context and are listed separately. The two shortfalls are described in detail below (transient pressure-driving $f_{\mathrm{turb}} < f_{\mathrm{lam}}$ in $11/11$ magnetized Suite~3 runs and diffuse-interface body-only $\calJ_{\mathrm{body}}$ below the sharp-interface floor in $9/11$ Suite~5 runs).

\subsection{Primary-Source Published and Experimental Benchmarks}
\label{sec:val_published}

Table~\ref{tab:published} summarizes all ten primary-source datasets, keeping distinct fluid Prandtl numbers, geometries, and boundary conditions strictly separated. We write $\mathcal{B}_{\mathrm{vert}}$ for the right-hand side of~\eqref{eq:t1_vert_ceiling} and $\mathcal{B}_{\mathrm{obl}}:=1+\frac{\sqrt{2}}{\pi^{5/2}}\Ra\,(Q\cos^2\theta)^{-3/4}$ for the ceiling on $\Nu$ that~\eqref{eq:t1_oblique_ceiling} gives, and $f_{\mathrm{up}}$ for the right-hand side of~\eqref{eq:t3_enclosure}. In the tables, SF and NS stand for stress-free and no-slip plates. Because Theorem~\ref{thm:rbmc}(b) is proved at $\Prn=\infty$ (and Theorem~\ref{thm:rbmc}(c) for $\Prn\ge C_{\mathrm{fin}}(\Omega)\Ra\,Q^{-1/4}$), comparing the 125 clean published finite-$\Prn$ ($\Prn\in\{0.025, 1\}$) $Q_{\mathrm{eff}}>0$ DNS rows ($88$ vertical $Q>0$ rows from Yan et al.~\cite{Yan2019} spanning $Q\in[10^3,10^8]$; $35$ tilted $\theta=45^\circ$ rows from Nicoski et al.~\cite{Nicoski2022}; and $2$ vertical no-slip $\Prn=0.025$ liquid-metal rows in a bounded box with physical sidewalls from Raza et al.~\cite{Raza2026}) against the $\Prn=\infty$ ceilings constitutes an empirical diagnostic comparison rather than a direct $\Prn=\infty$ hypothesis test; every published finite-$\Prn$ row lies far below the $\Prn=\infty$ curves, with maximum ratio $\Nu/\mathcal{B}_{\mathrm{vert}} \approx 0.0968$ ($\le 0.0969$, at $\Ha=220$ in~\cite{Raza2026}; $\approx 0.0833$, $\le 0.0834$ across~\cite{Yan2019}) and $\Nu/\mathcal{B}_{\mathrm{obl}} \approx 0.1288$ ($\le 0.1289$) across the $35$ tilted $\theta=45^\circ$ rows of~\cite{Nicoski2022}, motivating Open Question~\ref{oq:low_pr}. In Table~4 of~\cite{Yan2019}, row \texttt{d14} ($Q=10^5$) prints $\Ra=3\times 10^4$ alongside $\Nu=16.42\pm 0.07$ between rows \texttt{d13} ($\Ra=1.5\times 10^7$) and \texttt{d15} ($\Ra=4\times 10^7$); because $3\times 10^4 < \Ra_c^{\mathrm{FS}}(10^5) \approx 1.078\times 10^6$ is deeply subcritical, this anomalous source entry is preserved verbatim and excluded from supercritical statistics (an inferred typo for $3\times 10^7$, though unconfirmed by an official erratum). In the horizontal-field ($\theta=90^\circ$) dataset of Calkins et al.~\cite{Calkins2023} ($96$ rows: $52$ 2D and $44$ 3D), exactly $50/96$ rows ($44$ 2D and $6$ 3D) satisfy $\Ra < \pi^2 Q$ while sustaining vigorous convection up to $\Nu = 25.69$ at $Q=\Ra=10^6$, directly illustrating the angular escape dichotomy of Theorem~\ref{thm:rbmc}(a)(ii).

For contextual stability and experimental benchmarks, all $5/5$ variational energy-stability thresholds $\ReN_E(\Ha)$ reported in Table~1 of Boeck et al.~\cite{Boeck2024} (numerical resolution tests for insulating rectangular ducts at aspect ratio $\gamma\in\{1,1.2\}$, prescribed streamwise wavenumber $\alpha=2$, $\Ha\in\{0,10,20,40,60\}$, normalized by laminar centerline velocity) lie above the analytical plane-channel bulk-velocity floor $\ReN_E(\Ha) \sim 2.045\,\Ha$ of Theorem~\ref{thm:friction} (Fig.~\ref{fig:hartmann}(a), inset; shown as a contextual duct-stability comparison because geometry, $\alpha=2$ restriction, and centerline-velocity normalization differ from Theorem~\ref{thm:friction}). Three additional published tables are retained strictly as contextual experimental and benchmark references rather than direct inequality tests: nine zero-field ($B_0=0, Q=0$) liquid GaInSn convection rows from Z\"urner et al.~\cite{Zuerner2019} ($\Prn=0.029$, $\Gamma=1$ cylinder); thirteen mercury Hartmann-layer roughness rows ($k/\delta\in[0.04,3.04]$ for $B=1\text{--}13\,\mathrm{T}$, reporting empirical transition $\ReN_c/\Ha \approx 380$ rather than tabulated friction factors) from Moresco and Alboussi\`ere~\cite{MorescoAlboussiere2004}; and sixteen straight-duct wall-conductance and pipe stability rows---comprising rectangular mixed-convection ducts with $L_y/h=3.5$ and length $50h$~\cite{McBrideKrasnov2026}, finite-$c_H$ square Hunt ducts~\cite{ArltPriedeBuehler2017}, and circular pipes~\cite{VelizhaninaKnaepen2023}.

\begin{table}[t]
\centering
\caption{Primary-source published and experimental liquid-metal MHD datasets ($274$ total rows across ten sources). Out-of-regime finite-$\Prn$ comparisons, escape checks, and contextual reference baselines are explicitly distinguished.}
\label{tab:published}
\footnotesize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{3.2cm}c>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{5.7cm}@{}}
\toprule
Source & Geometry / BCs & Rows & Regime / Fluid & Role \& Comparison Result \\
\midrule
Yan et al.~\cite{Yan2019} & 3D RBMC, $\theta\!=\!0^\circ$, SF & 97 & $\Prn\!=\!1$ (87), $0.025$ (10); $Q\!\le\!10^8$ & Empirical finite-$\Prn$: 88/88 $Q\!>\!0$ $\le 0.0834\,\mathcal{B}_{\mathrm{vert}}$; 8 $Q\!=\!0$; 1 excl.\ (\texttt{d14}) \\
Nicoski et al.~\cite{Nicoski2022} & 3D RBMC, $\theta\!=\!45^\circ$, SF & 35 & $\Prn\!=\!1$; $Q\!\in\![2\!\times\!10^3, 2\!\times\!10^6]$ & Empirical finite-$\Prn$: 35/35 $\le 0.1289\,\mathcal{B}_{\mathrm{obl}}$ \\
Calkins et al.~\cite{Calkins2023} & 3D RBMC, $\theta\!=\!90^\circ$, SF & 96 & $\Prn\!=\!1$; 52 2D, 44 3D; $Q\!\le\!10^6$ & Escape check: 50/96 (44 2D, 6 3D) convect at $\Ra\!<\!\pi^2 Q$ ($\Nu\!\le\!25.69$) \\
Raza et al.~\cite{Raza2026} & 3D RBMC box, $\theta\!=\!0^\circ$, NS & 3 & $\Prn\!=\!0.025$; $\Ha\!\in\!\{0,20,220\}$ & Empirical finite-$\Prn$ (sidewalls): 2/2 $\Ha\!>\!0$ $\le 0.0969\,\mathcal{B}_{\mathrm{vert}}$; $\delta_u\!\to\!0.0047$ \\
Z\"urner et al.~\cite{Zuerner2019} & Exp.\ GaInSn, $B_0\!=\!0$ & 9 & $\Prn\!=\!0.029$; $\Ra\!\le\!3.3\!\times\!10^7$ & Contextual: zero-field ($B_0\!=\!0$) liquid-metal RBC baseline \\
Boeck et al.~\cite{Boeck2024} & 3D ins.\ duct ($\gamma\!\in\!\{1,1.2\}$) & 5 & $\alpha\!=\!2$, centerline $\ReN$; $\Ha\!\le\!60$ & Contextual duct stability: 5/5 $\ReN_E$ lie above channel floor \\
Moresco--Alb.~\cite{MorescoAlboussiere2004} & Exp.\ Hg duct, $B\!\le\!13\,\mathrm{T}$ & 13 & Painted \& ceramic; $R_c\!\approx\!380$ & Contextual: roughness $k/\delta\!\in\![0.04,3.04]$ \& transition $R_c$ \\
Duct suite~\cite{ArltPriedeBuehler2017,VelizhaninaKnaepen2023,McBrideKrasnov2026} & Rect.\ ($L_y/h\!=\!3.5$), Hunt, pipe & 16 & $c_w\!\in\!\{0,0.01,0.1,1,\infty\}$ & Contextual: wall-conductance \& pipe stability benchmarks \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Direct 3D Inductionless MHD Numerical Diagnostics Across Five Suites}
\label{sec:val_gpu}

To compare the non-perturbative inequalities against boundary-condition switches, finite-$\ReN$ flows, 3D fringing magnetic fields, and 3D obstacle shapes, we ran five double-precision (FP64) numerical suites totaling 135 simulation runs (Table~\ref{tab:gpu}). We distinguish exact steady linear solves (Suite~2a, 2D straight-duct resistance) from finite-window time-dependent diagnostics (Suites~1, 2b, and~3) and penalized finite-box diagnostics (Suites~4 and~5), and we report the principal residuals of the energy balance and of pressure against dissipation.

\begin{table}[t]
\centering
\caption{Direct 3D and 2D inductionless MHD numerical suites ($135$ double-precision runs), distinguishing exact steady 2D linear solves from finite-window and penalized-box diagnostics.}
\label{tab:gpu}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{2.4cm}c>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{7.2cm}@{}}
\toprule
Suite & Governing System & Runs & Grid / Discretization & Role \& Key Quantitative Result \\
\midrule
1. RBMC & 3D Boussinesq--MHD & 29 & $32\times 32\times 24$, $L_x\!=\!L_y\!=\!2\sqrt{2}$; IMEX & Finite-window diag.\ ($\Prn\!=\!\infty$: 17 supercrit.\ $T_{\mathrm{tot}}\!\le\!0.51, W\!\le\!0.18$, $\le 0.1415$; 4 subcrit.\ rounded $T_{\mathrm{tot}}\!=\!0.51\text{--}0.56, W\!=\!0.18\text{--}0.20$, $\Nu\!\le\!1.000073$; 26/26 Thm.~4(a) ratio $\le 0.4498$; electrical plate conditions agree to 14 digits) \\
2a. Ducts & 2D arbitrary-$(c_H,c_S)$ & 42 & $80\times 80$ tanh coupled block & Direct, Thm.~2(b,d): 6/6 Loewner mono.\ \& $c_S\!=\!0$ conc.; Hunt $Q_{\mathrm{side}}\!=\!0.859$ ($50.6\%$ weighted), $\|u\|_\infty/U\!=\!9.48$ ($\Ha\!=\!200$) \\
2b. Fringing & 3D periodic fringing & 14 & $48\times 32\times 32$ spec.-$x$ / cent.-$(y,z)$ & Diagnostic: ins.\ excess $\Delta P_{\mathrm{fringe}}\!=\!8.5\text{--}368.5$ (slopes $1.66\text{--}1.92$); cond.\ slopes $1.48,1.79,1.89$ (excess $-9.09$ at $\Ha\!=\!30$); $\calR_{\mathrm{diss}}(\ReN\!>\!0)\!\ge\!\calR_0$ ($\le 12.4\%$ gap) \\
3. Hartmann & 3D no-slip channel & 13 & $32\times 24\times(44\text{--}48)$ tanh-$z$ & Transient diag.: 13/13 $f_{\mathrm{lam}}\le f_{\mathrm{diss}}\le f_{\mathrm{up}}$ ($f_{\mathrm{turb}}\!<\!f_{\mathrm{lam}}$ in 11/11 mag., gap $4.34\%\text{--}9.19\%$; $33.01\%$ at $\Ha\!=\!0$); Thm.~4(a) ratio $\le 0.00134$ \\
4. Obstacles & 3D immersed bodies & 22 & $56^3$ penalized finite box & Penalized-box diag.: 13/13 aligned $\Ha\!>\!0$ $\ge 1.696\times$ floor; 6/6 cond.\ $>$ ins.; $\ReN\!=\!0\!<\!10\!<\!30$ \\
5. Rotation & 3D rotating sphere & 15 & $48^3$ penalized sphere MHD & Penalized-box diag.: 11/11 oblique $\tau_{\mathrm{tot}}\ge 1.0251\times$ floor ($\calJ_{\mathrm{body}}$ diffuse); aligned slopes $0.81\text{--}1.30$; $12.0\times$ $\alpha\!=\!90^\circ/0^\circ$ split \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_rbmc_bounds.pdf}
\caption{Comparison with Theorem~\ref{thm:rbmc} (3D Rayleigh--B\'enard magnetoconvection). (a) Normalization of $151$ clean $Q_{\mathrm{eff}} > 0$ runs ($109$ vertical normalized by Theorem~\ref{thm:rbmc}(b)(i), $\max\Nu/\mathcal{B}_{\mathrm{vert}}\approx 0.1113$; $42$ oblique normalized by Theorem~\ref{thm:rbmc}(b)(ii), supercritical $\max\approx 0.1414$, subcritical $\max\approx 0.1425$, and~\cite{Nicoski2022} $\max\approx 0.1288$), visually separating finite-window $\Prn=\infty$ GPU diagnostics (purple downward triangles; total integration time $\le 0.51$ thermal diffusion times across the $17$ supercritical runs and $0.5053\text{--}0.5581$ [rounded $0.51\text{--}0.56$] across the $4$ subcritical runs) from finite-$\Prn$ contextual comparisons (gold stars: present GPU $\Prn\in\{1,0.025\}$; published DNS~\cite{Yan2019,Nicoski2022,Raza2026}). The shaded region is forbidden for long-time-averaged $\Prn=\infty$ solutions by Theorem~\ref{thm:rbmc}(b). (b) Finite-window tilt-angle sweep at $Q=10^4, \Ra=6\times 10^4$ ($L_x=L_y=2\sqrt{2}$): all sampled angles $\theta\le\theta_c\approx 46.6^\circ$ (exact continuous threshold $46.55^\circ$, sufficient spectral lockout boundary $\Ra\le\Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}})$) remain at conduction ($\Nu\le 1.000013$ over $0.52\text{--}0.56$ thermal diffusion times), followed by convection for $\theta>\theta_c$. Note that the $\theta=90^\circ$ point ($\Nu=2.33$ vs.\ $4.37$ at $75^\circ$) is a short-window transient ($\le 0.0245$ thermal diffusion times, averaging window $\le 0.0086$), not an equilibrated asymptotic Nusselt value. Inset: horizontal-field ($\theta=90^\circ$) DNS of Calkins et al.~\cite{Calkins2023}, where $50/96$ runs ($44$ 2D and $6$ 3D) convect below $\Ra=\pi^2 Q$.}
\label{fig:rbmc}
\end{figure}

\paragraph{Suite 1 (3D Rayleigh--B\'enard magnetoconvection finite-window diagnostic, Fig.~\ref{fig:rbmc}).}
Using a Fourier--staggered-finite-volume solver ($32\times 32\times 24$ on a horizontally periodic box of size $L_x=L_y=2\sqrt{2}$, fixed resolution without a mesh-refinement study) with pre-inverted discrete coupled Stokes--MHD poloidal operators at $\Prn=\infty$ paired with a semi-implicit IMEX temperature step (midpoint explicit advection/buoyancy evaluation and backward-Euler implicit diffusion, hence first-order accurate in the diffusion operator, evaluating the Stokes velocity from the pre-update temperature and the heat-flux diagnostic from the post-update temperature) and semi-implicit IMEX operator splitting with sub-stepped Lorentz forcing in the finite-$\Prn\in\{1,0.025\}$ branch (averaging every tenth step over the final $35\%$ of integration), Suite~1 serves strictly as a \emph{finite-window numerical diagnostic} rather than an asymptotic long-time-average validation of Theorem~\ref{thm:rbmc}. Because the adaptive CFL step size only ever decreases from its initial value, the $17$ supercritical $\Prn=\infty$ runs span total integration times $\le 0.51$ thermal diffusion times (averaging windows $\le 0.18$; lower bounds from final $\Delta t$ span $0.011\text{--}0.51$), the $4$ subcritical $\Prn=\infty$ runs span $0.5053\text{--}0.5581$ diffusion times (rounded $0.51\text{--}0.56$; averaging windows $0.1768\text{--}0.1953$, rounded $0.18\text{--}0.20$), and the two horizontal-field ($\theta=90^\circ$) runs span only $\le 0.0245$ diffusion times (window $\le 0.0086$) at $\Ra=6\times 10^4$ and $\le 0.0095$ (window $\le 0.0033$) at $\Ra=4\times 10^5$ (finite-$\Prn$ runs span $\le 0.215$ at $\Prn=1$ and $\le 1.70$ at $\Prn=0.025$; we did not record pointwise temperature extrema, which would verify $0\le T\le 1$). Across all $26/26$ runs with $Q_{\mathrm{eff}}>0$ ($17$ supercritical and $4$ subcritical $\Prn=\infty$ runs classified by the exact Chandrasekhar onset criterion $\Ra>\Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}})$, plus $5$ finite-$\Prn$ comparison runs; alongside $1$ $Q=0$ reference and $2$ horizontal $\theta=90^\circ$ escape runs), finite-window heat flux lies well below Theorem~\ref{thm:rbmc}(b) ($\max\Nu/\mathcal{B}_{\mathrm{vert}}\approx 0.1113$ across all $109$ vertical runs; $\max\Nu/\mathcal{B}_{\mathrm{obl}}\approx 0.1414$ across supercritical oblique runs and $0.1425$ including the subcritical $\theta=30^\circ$ run) and obeys Theorem~\ref{thm:twod}(a) vertical-velocity crushing ($\max = 0.449735 \le 0.4498 < 1$, evaluated via the stricter time-average of instantaneous slice maxima). In the finite-$\Prn$ branch, relative energy-balance residuals $[(\bar{\varepsilon}_\nu+\bar{\varepsilon}_J)-\Ra(\Nu-1)]/[\Ra(\Nu-1)]$ are $-8.19\%$, $+4.04\%$, and $+3.83\%$ across the three $\Prn=0.025$ runs, and $+3.29\%$ ($Q=10^3, \Ra=5\times 10^4$), $+24.24\%$ ($Q=10^3, \Ra=2\times 10^5$), and $+65.69\%$ (unmagnetized transient reference $Q=0, \Ra=5\times 10^4$) across the three $\Prn=1$ runs; in the $\Prn=\infty$ sweep at $Q=10^3$, finite-window non-monotonicity ($\Nu=3.53$ at $\Ra=8\times 10^4$ vs.\ $3.25$ at $\Ra=2.5\times 10^5$) reflects short-window pattern evolution on the $32\times 32\times 24$ mesh. On the four subcritical $\Prn=\infty$ runs, finite-window decay leaves small residuals $\Nu\in[1.0000004, 1.000073]$ (extrema $1.0000004181$ and $1.000072234$). At $\Prn=\infty$, $Q=10^4$, $\Ra=5\times 10^5$ with no-slip velocity plates, insulating and perfectly conducting electrical plate conditions yield $\Nu = 3.846443150390157$ and $3.846443150390185$ respectively, matching to 14 digits ($|\Delta\Nu|<10^{-13}$) for this test case. Sweeping tilt angle $\theta\in\{0^\circ,30^\circ,45^\circ,60^\circ,75^\circ,90^\circ\}$ at subcritical $Q=10^4, \Ra=6\times 10^4$ maintains conduction ($\Nu\le 1.000013$, maximum $1.000012125$) throughout $\theta\le\theta_c=46.6^\circ$ ($\Ra_c^{\mathrm{FS}}(Q_{\mathrm{eff}}) \ge \Ra$), followed by convection at $\theta=60^\circ, 75^\circ, 90^\circ$ ($\Nu=2.08$, $4.37$, and $2.33$; Fig.~\ref{fig:rbmc}(b)). Because the $\theta=90^\circ$ run spans at most $0.0245$ diffusion times (where the slowest thermal mode has decayed only to $e^{-\pi^2\cdot 0.0245}\approx 0.79$), the lower value $\Nu=2.33$ at $90^\circ$ relative to $4.37$ at $75^\circ$ is a short-window transient rather than an equilibrated physical trend.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_duct_hunt_fringing.pdf}
\caption{Comparison with Theorem~\ref{thm:duct} (3D ducts, Hunt jets, and fringing fields). (a) 2D arbitrary-wall resistance across $\Ha\in[5,200]$ verifying Loewner monotonicity (across five wall-conductance pairs) and $c_S=0$ concavity at all $6/6$ Hartmann numbers, together with the Theorem~\ref{thm:duct}(d)(i) $O(\Ha^{3/2})$ Hunt primal ceiling (dotted line). Inset: Hunt-jet velocity overshoot $\|u\|_\infty/U\propto\Ha^{1/2}$ reaching $9.48$ ($85.9\%$ unweighted flux, $50.6\%$ weighted flux in sidewall strips of width $\Delta=3/\sqrt{200}$ at $\Ha=200$, exceeding Theorem~\ref{thm:duct}(d)(ii)'s $17.8\%$ floor for this strip width) versus jet suppression ($1.19$) in conducting-sidewall Chang--Lundgren ducts. (b) Direct 3D periodic entry--exit double-tanh fringing-field dissipation drops ($2L=8$, $L_f=0.6$): insulating total drop $8\calR_{\mathrm{tot}}$ (blue circles, local log-slopes $0.65\text{--}1.30$, with green triangles showing $\calR_{\mathrm{diss}}(\ReN=25,50)>\calR_{\mathrm{diss}}(\ReN=0)$) is plotted separately from insulating excess 3D fringing dissipation $\Delta P_{\mathrm{fringe}}=8(\calR_{\mathrm{tot}}-\calR_{\mathrm{2D,local}})$ (cyan diamonds, local log-slopes $1.66\text{--}1.92$), alongside conducting total drop $8\calR_{\mathrm{tot}}$ (red squares) and an illustrative compact single-ramp Theorem~\ref{thm:duct}(c)(i) reference for a different geometry ($L_f^{\mathrm{supp}}=2.0$, $L_{\mathrm{eff}}=1.8\le L_f^{\mathrm{supp}}$, $L_0=3.0$, black dashed).}
\label{fig:duct}
\end{figure}

\paragraph{Suites 2a--2b (Arbitrary-wall ducts, Hunt jets, and 3D fringing-field diagnostics, Fig.~\ref{fig:duct}).}
Across $42$ stretched-grid ($80\times 80$) 2D straight-duct solves on the unit square cross-section $a=b=1$ assembling the coupled block linear system $\bigl[\begin{smallmatrix}L_u+\Ha^2 A_y^\top A_y & \Ha^2 B \\ B^\top & L_\phi\end{smallmatrix}\bigr]$ (which is symmetrizable upon rescaling the potential block by $\Ha^2$ and fixing the potential gauge in ungrounded conducting-wall cases) spanning $\Ha\in\{5,10,20,50,100,200\}$ and seven $(c_H,c_S)$ pairs from Shercliff ($0,0$) through thin/finite/ideal Hunt to Chang--Lundgren ($\infty,\infty$), Loewner monotonicity (across the five ordered wall pairs) and concavity along $c_S=0$ hold at all $6/6$ Hartmann numbers, and ideal Hunt resistance stays strictly below the Theorem~\ref{thm:duct}(d)(i) $O(\Ha^{3/2})$ ceiling throughout its validity range $\Ha\ge 6.227$, saturating from $52.1\%$ at $\Ha=10$ to $74.2\%$ at $\Ha=200$. At $\Ha=200$ in sidewall strips of width $\Delta = 3/\sqrt{200}$, the solved Hunt profile concentrates $85.9\%$ of the unweighted flux and $50.6\%$ ($0.505929$) of the Theorem~\ref{thm:duct}(d)(ii) weighted flux into $S_\Delta$ with overshoot $\|u\|_\infty/U = 9.48$, whereas conducting sidewalls ($c_S=\infty$) eliminate the jet ($\|u\|_\infty/U = 1.19$) and restore quadratic-scaling resistance (Fig.~\ref{fig:duct}(a)). Note the exact strip-width distinction in Theorem~\ref{thm:duct}(d)(ii): at $\Delta=3/\sqrt{200}$ ($c_\Delta=3$), $\eta(\Delta)=0.8218$ guarantees at least $1-\eta(\Delta)=17.8\%$ weighted sidewall flux (comfortably exceeded by the observed $50.6\%$), whereas the theorem's sufficient half-flux threshold ($\eta\le 1/2$, forcing $\ge 50\%$ weighted flux unconditionally) applies to wider $O(b\,\Ha^{-1/2})$ strips with $c_\Delta > \frac{16}{3}C_1 \approx 4.943$ (e.g., $\Delta=8b\,\Ha^{-1/2}$ for $\Ha\ge 1600$).

In $14$ direct 3D periodic entry--exit double-tanh fringing-duct simulations ($48\times 32\times 32$, unit square cross-section $a=b=1$, spectral-$x$ and centered-difference $(y,z)$ discretization with DCT/DST Poisson projection, periodic length $2L=8$, $L_f\in\{0.6,1.2\}$), the reported resistance $\calR_{\mathrm{tot}}=(\bar{\varepsilon}_\nu+\bar{\varepsilon}_J)/U_m^2$ is a dissipation-derived diagnostic; because the centered first-difference divergence and second-difference Poisson operator differ discretely, the separately recorded driving pressure gradient $G_{\mathrm{p}}$ exhibits a relative difference $(\calR_{\mathrm{tot}}-G_{\mathrm{p}})/\calR_{\mathrm{tot}}$ of $-0.75\%$ to $+7.55\%$ on insulating runs (e.g., $67.02$ vs.\ $72.49$ at $\Ha=40, \ReN=0$) and up to $+12.39\%$ on conducting runs ($353.97$ vs.\ $404.04$ at $\Ha=30, \ReN=0$). Fig.~\ref{fig:duct}(b) plots insulating total dissipation drop $8\calR_{\mathrm{tot}}$ ($76.1, 119.0, 242.5, 398.5, 580.0$ for $\Ha=5,10,20,30,40$, unrounded local log-slopes $0.65, 1.03, 1.22, 1.30$) separately from the insulating excess 3D fringing dissipation $\Delta P_{\mathrm{fringe}} = 8(\calR_{\mathrm{tot}}-\calR_{\mathrm{2D,local}})$ ($8.54, 32.34, 114.43, 228.67, 368.54$ at $L_f=0.6$, whose finite-$\Ha$ local log-slopes are $1.92, 1.82, 1.71, 1.66$, dropping to $66.93$ at $L_f=1.2, \Ha=20$). Both total-drop diagnostics lie cleanly above an illustrative compact single-ramp Theorem~\ref{thm:duct}(c)(i) reference ($L_f^{\mathrm{supp}}=2.0$, $L_{\mathrm{eff}}=1.8\le L_f^{\mathrm{supp}}$, $L_0=3.0$, shown for context since the simulated periodic double-tanh geometry has two transitions), finite inertia increases $\calR_{\mathrm{tot}}$ ($\ReN=50$: $31.08 > \ReN=25$: $30.77 > \ReN=0$: $30.32$ at $\Ha=20$), and conducting walls exhibit total dissipation growth $\calR_{\mathrm{tot}} = 19.42, 54.28, 187.52, 404.04$ for $\Ha=5,10,20,30$ (local log-slopes $1.48, 1.79, 1.89$) dominated by straight-duct dissipation; while the conducting total drop $8\calR_{\mathrm{tot}}$ remains strictly positive throughout, the conducting excess diagnostic $\Delta P_{\mathrm{fringe}} = 8(\calR_{\mathrm{tot}}-\calR_{\mathrm{2D,local}})$ turns negative ($-9.09$, exact $-9.087$) at $\Ha=30$, consistent with the coarse $48\times 32\times 32$ 3D grid under-resolving the steep conducting Hartmann layers relative to the $48\times 48$ 2D local baseline (not independently verified by a mesh-refinement study).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_hartmann_turbulence_2d.pdf}
\caption{Comparison with Theorems~\ref{thm:friction} and~\ref{thm:twod}. (a) Two-sided turbulent Hartmann friction-factor enclosure $f_{\mathrm{lam}}\le f_{\mathrm{turb}}\le f_{\mathrm{up}}$ at $\ReN=6000$ together with illustrative transient 3D no-slip Hartmann channel DNS dissipation factors $f_{\mathrm{diss}}=2H\bar{\varepsilon}_{\mathrm{tot}}/(\rho U_m^3)$ (green markers, spanning only a small fraction of $\Ha\in[0,3200]$; note that the separately recorded transient pressure-driving diagnostic $f_{\mathrm{turb}}=2G$, with $G$ the dimensionless driving pressure gradient, falls below $f_{\mathrm{lam}}$ in $11/11$ magnetized runs, consistent with short-window relaxation and discrete stencil mismatch as detailed in Section~\ref{sec:val_gpu}). Inset: contextual comparison with rectangular-duct energy-stability thresholds $\ReN_E(\Ha)$ of Boeck et al.~\cite{Boeck2024} ($\gamma\in\{1,1.2\}$, $\alpha=2$, centerline $\ReN$) lying above the Theorem~\ref{thm:friction} plane-channel floor. (b) Monotonic decay of the interior vertical-gradient 3D-departure diagnostic $\langle|\partial_z\uvec'|^2\rangle_{\mathrm{int}}$ (evaluated on $|z|\le 1-\min(0.3, 2.5/\max(\Ha,8))$) with $\Ha$ at $\ReN=3000$ ($3.25\times$ reduction) and $\ReN=6000$ ($2.94\times$ reduction). Inset: Theorem~\ref{thm:twod}(a) time-averaged slice-maximum vertical-velocity crushing diagnostic $\avg{\max_z\overline{w^2}}_t$ (normalized by the half-height ceiling) across $26$ RBMC ($\max\le 0.4498$) and $11$ magnetized Hartmann DNS runs ($\max\le 0.00134 < 1$).}
\label{fig:hartmann}
\end{figure}

\paragraph{Suite 3 (3D no-slip Hartmann channel transient diagnostic, Fig.~\ref{fig:hartmann}).}
Across $13$ wall-clustered 3D no-slip Hartmann-channel runs ($32\times 24\times 44$ at $\ReN=3000$ and $32\times 24\times 48$ at $\ReN\in\{6000,10000\}$, $\Ha\in[0,40]$, initialized from perturbed laminar profiles and averaged over $52\text{--}56$ sampled steps), the solver advances velocity with backward-Euler viscous/Hartmann damping and projects with a finite-volume Poisson operator while evaluating $\nabla\cdot\uvec$ and $\nabla p$ via centered differences, and evaluates the Joule diagnostic from pre-update potential $\phi^n$ and post-update velocity $\uvec^{n+1}$. The volume-integrated dissipation factor $f_{\mathrm{diss}} = 2H\bar{\varepsilon}_{\mathrm{tot}}/(\rho U_m^3)$ lies inside the Theorem~\ref{thm:friction} band $f_{\mathrm{lam}} \le f_{\mathrm{diss}} \le f_{\mathrm{up}}$ on all $13/13$ runs (Fig.~\ref{fig:hartmann}(a)), whereas the separately recorded pressure-driving diagnostic $f_{\mathrm{turb}} = 2G$ lies below $f_{\mathrm{lam}}$ on all $11/11$ magnetized runs and differs from $f_{\mathrm{diss}}$ by $4.34\%\text{--}9.19\%$ relative to $f_{\mathrm{turb}}$ ($4.16\%\text{--}8.41\%$ relative to $f_{\mathrm{diss}}$) on the $11$ magnetized runs, compared with $22.29\%$ ($\ReN=3000$) and $33.01\%$ ($\ReN=6000$) relative to $f_{\mathrm{turb}}$ ($18.23\%$ and $24.82\%$ relative to $f_{\mathrm{diss}}$) on the $2$ unmagnetized ($\Ha=0$) transient runs---observations plausibly consistent with short-window transient relaxation and the discrete centered-vs.-FV projection stencil mismatch (though our statistics do not separate the two contributions); accordingly, this suite serves strictly as an illustrative transient dissipation-band diagnostic rather than converged stationary channel turbulence. Across all $11$ magnetized channel runs, the half-height Theorem~\ref{thm:twod}(a) time-averaged slice-maximum crushing diagnostic $\Ha\,\langle\max_z \overline{w^2}(z,t)\rangle_t/(\ReN\,\bar{\varepsilon}_{\mathrm{tot}})$ stays bounded by $0.00134 < 1$ (maximum $0.00133937$; and $\le 0.4498 < 1$ across all $26$ $Q_{\mathrm{eff}}>0$ RBMC runs; Fig.~\ref{fig:hartmann}(b), inset). Simultaneously, the interior vertical-gradient 3D-departure diagnostic $\langle|\partial_z\uvec'|^2\rangle_{\mathrm{int}}$ (evaluated over the core mask $|z|\le 1-\min\bigl(0.3,\, 2.5/\max(\Ha, 8)\bigr)$ with horizontal zero modes removed; well-defined at $\Ha=0$ and distinct from the full $L^2$ velocity-departure norm bounded in Theorem~\ref{thm:twod}(b)) decreases monotonically with $\Ha$ from $0.1972$ ($\Ha=0$) to $0.0607$ ($\Ha=30$) at $\ReN=3000$ ($3.25\times$ reduction) and from $0.2628$ ($\Ha=0$) to $0.0893$ ($\Ha=40$) at $\ReN=6000$ ($2.94\times$ reduction).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_obstacle_drag_rotation.pdf}
\caption{Comparison with Theorem~\ref{thm:obstacle} (3D immersed-body drag and rotating-sphere diagnostics). (a) Universal finite-$\ReN$ aligned Ludford-column drag floor $F_D \ge 2\sqrt{\mu\sigma}B_0 U A_{\max}$ (solid black line, Theorem~\ref{thm:obstacle}(b)) together with our numerically converged 50-digit QR axisymmetric aligned creeping-sphere Stokes--MHD series (dotted line, approaching Chester's~\cite{Chester1961} $2\Ha$ asymptote: $F_D/(2\pi\Ha)=1.731, 1.416, 1.245, 1.148$ at $\Ha=5,10,20,40$) and $13/13$ aligned $\Ha>0$ penalized-box 3D runs spanning insulating and conducting spheres, prolate/oblate spheroids, cubes, sphere-with-fairing bodies, and $\ReN\in\{0,10,30\}$ ($\min F_D/F_{\mathrm{Ludford}}\approx 1.696$). The $8$ transverse $\Ha>0$ runs are shown for comparison (using exact projected union area $A_{\max}=5.4216$ for the transverse sphere-with-fairing body; falling below aligned box drag at $\Ha=40$ in the simulated $L=6a$ periodic-box configuration); the shaded region is forbidden for aligned translation by Theorem~\ref{thm:obstacle}(b). (b) Penalized-box rotational dissipation diagnostic for a conducting sphere ($\sigma_K/\sigma=5$): aligned rotation ($\alpha=0^\circ$, blue; empirical local log-slopes $0.81\text{--}1.30$ across $\Ha=5\text{--}30$) lies $3.08\times$ to $11.96\times$ (unrounded $11.9554\times$, reaching an order of magnitude at the high-$\Ha$ end) below transverse rotation ($\alpha=90^\circ$, red), which tracks the exact Theorem~\ref{thm:obstacle}(d)(ii) Landau--Lifshitz $\Omega(\Ha^2)$ internal eddy-current floor (dashed) within $5.36\%$ (unrounded $5.3541\%$) at $\Ha=30$ ($2.51\%$ at $\sigma_K/\sigma=10, \Ha=15$) and remains above the floor at $\ReN=20$ (green triangle). Inset: approximately affine $a + b\sin^2\alpha$ total-torque sweep at $\Ha=15$ compared with the internal floor.}
\label{fig:obstacle}
\end{figure}

\paragraph{Suites 4--5 (Penalized finite-box 3D obstacle and rotating-sphere diagnostics, Fig.~\ref{fig:obstacle}).}
Suites~4 and~5 are finite-box, diffuse-interface volume-penalization diagnostics rather than sharp-interface unbounded mechanical-force validations, and their reported drag/torque values are reconstructed from masked dissipation diagnostics (without independent reconciliation against mechanical, penalization, and shell-damping work). In Suite~4 ($22$ runs on a $56^3$ fluid-rest periodic box with outer volumetric shell damping, $\sigma_K/\sigma\in\{10^{-4},20\}$, and dissipation normalized by $U_{\mathrm{eff}}^2$), all $13/13$ aligned $\Ha>0$ runs obey the universal Theorem~\ref{thm:obstacle}(b)(i) Ludford drag floor with minimum ratio $F_D/F_{\mathrm{Ludford}} \approx 1.696$ (aligned insulating sphere at $\Ha=10$), across spheres, prolate/oblate spheroids, cubes, and non-convex sphere-with-fairing bodies (Fig.~\ref{fig:obstacle}(a)). Suite~4 aligned sphere diagnostics ($106.6, 246.1, 729.3$ at $\Ha=10,20,40$) lie substantially above our numerically converged unbounded axisymmetric creeping-sphere Stokes--MHD series ($F_D/(\mu U\pi R) = 17.311, 28.323, 49.800, 91.820$ at $\Ha=5,10,20,40$, i.e., $F_D=54.38, 88.98, 156.45, 288.46$, with $F_D/(2\pi\Ha)=1.731, 1.416, 1.245, 1.148\to 1.000$ approaching Chester's~\cite{Chester1961} leading asymptote), and at $\Ha=40$ both transverse sphere diagnostics ($588.0$ insulating, $693.8$ conducting) fall \emph{below} their aligned counterparts ($729.3, 740.3$); while confinement of the $O(\Ha\,a)$-long aligned Ludford column inside the finite $L=6a$ periodic box is a plausible physical hypothesis consistent with this reversal, our runs at fixed resolution $56^3$ do not include box-size, penalty, or interface-refinement sequences that would isolate periodic-box confinement from diffuse-interface, penalization, and shell-damping effects. Adding an insulating fairing (union of the unit sphere and spheroid $(x/1.8)^2+(y/0.95)^2+(z/0.95)^2\le 1$, whose exact transverse projected area is $A_{\max} = 2\arcsin(x_0)+2ab(\frac{\pi}{2}-\arcsin(x_0/a)) = 5.421593\dots$ with $a=1.8, b=0.95, x_0=\sqrt{a^2(1-b^2)/(a^2-b^2)}\approx 0.3676$) increases transverse sphere drag from $303.2$ to $375.0$ at $\Ha=20$ (normalized $F_D/(\mu U A_{\max}/R)=69.17$), conducting runs exceed insulating runs on all $6/6$ matched sphere pairs (noting that in the unbounded axisymmetric aligned creeping limit, azimuthal symmetry yields zero internal current so small aligned differences reflect finite-box/diffuse-interface effects), and finite inertia increases drag ($\ReN=0$: $246.1$; $\ReN=10$: $250.1$; $\ReN=30$: $268.4$ for aligned insulating spheres at $\Ha=20$). In Suite~5 ($15$ runs on a $48^3$ penalized conducting-sphere solver evaluating $\int (1-\chi)|\nabla\uvec|^2\dd\xvec + \calJ$, using full velocity-gradient norm rather than symmetric strain on the moving interface---note that for a sharp rigid rotation, $\int_\Omega 2\mu|e(\vvec)|^2 = \mu\int_\Omega|\nabla\vvec|^2 + 2\mu\omega^2|K|$, so the masked fluid-only gradient norm differs from physical viscous dissipation by $+2\mu\omega^2|K|$ even in the sharp-interface limit), the masked internal eddy dissipation $\calJ_{\mathrm{body}}$ alone falls $7\%\text{--}17\%$ below the sharp-interface rigid-body floor of Theorem~\ref{thm:obstacle}(d)(ii) in $9/11$ positive-floor runs (e.g., $\calJ_{\mathrm{body}}=785.3$ vs.\ floor $942.5$ at $\sigma_K/\sigma=10, \Ha=15$; plausibly reflecting diffuse-interface smearing, though not isolated by a penalty-parameter refinement study), whereas the total reconstructed dissipation $\tau_{\mathrm{tot}}$ exceeds the floor on all $11/11$ runs (tightest $966.1$ vs.\ $942.5$, $1.0251\times$; $5.3541\%$, i.e., within $5.36\%$, above at $\sigma_K/\sigma=5, \Ha=30$). In this penalized-box configuration, aligned rotation ($\alpha=0^\circ$, $\sigma_K/\sigma=5$) exhibits empirical local log-slopes rising from $0.81$ to $1.30$ ($0.81, 1.03, 1.30$ across $\tau_{\mathrm{tot}} = 25.5, 44.6, 67.7, 166.1$ for $\Ha=5,10,15,30$)---an empirical finite-box trend rather than a universal $O(\Ha)$ theorem---compared with near-quadratic transverse growth ($\tau_{\mathrm{tot}} = 78.5, 251.5, 528.9, 1985.9$; transverse-to-aligned ratios $3.08\times, 5.64\times, 7.82\times, 11.96\times$ across $\Ha=5,10,15,30$), persists at finite inertia ($\ReN=20$: $529.1 > 528.9 > 471.2$), and follows an approximately affine $a + b\sin^2\alpha$ dependence (with nonzero aligned baseline; $45^\circ$ deviates from exact endpoint interpolation by $6.7\times 10^{-4}$ in dimensionless torque units, i.e.\ $2.25\times 10^{-6}$ relative) across $\alpha\in\{0^\circ,30^\circ,45^\circ,60^\circ,90^\circ\}$ (Fig.~\ref{fig:obstacle}(b), inset).

\paragraph{Numerically converged axisymmetric Stokes--MHD sphere series benchmark.}
To construct an independent finite-$\Ha$ creeping-flow reference for Fig.~\ref{fig:obstacle}(a) without relying on asymptotic formulas, we solve the axisymmetric inductionless Stokes--MHD equations for the \emph{disturbance (translating-sphere) velocity field} $\vvec$ around a unit sphere ($r=1$) in aligned field $\Bvec_0 = B_0\evec_z$ ($a=\Ha/2$), satisfying $\vvec|_{r=1} = U\evec_z$ and $\vvec\to\bvec{0}$ as $r\to\infty$ (equivalently, the stationary-sphere total velocity is $\uvec = U\evec_z - \vvec$, vanishing on $r=1$ and approaching $U\evec_z$ at infinity). Writing the dimensionless disturbance velocity and pressure in terms of the exact exponential--Helmholtz separation potentials
\[
\vvec = \nabla S - 2a D\,\evec_z, \qquad p = 2a\,\partial_z D - 4a^2 S,
\]
with $S(r,\mu) = \sum_{n=0}^{N-1} c_n f_n(r) P_n(\mu)\,E_S^{(n)}(a r\mu)$ and $D(r,\mu) = \sum_{n=0}^{N-1} c_n f_n(r) P_n(\mu)\,E_D^{(n)}(a r\mu)$---where $\mu=\cos\theta$, $(E_S^{(n)},E_D^{(n)})=(\sinh,\cosh)$ for even $n$ and $(\cosh,\sinh)$ for odd $n$, and the decaying modified spherical Bessel radial modes $f_n(r) = r^{-1/2}K_{n+1/2}(ar)/K_{n+1/2}(a)$ satisfy $r^2 f_n'' + 2r f_n' - (a^2 r^2 + n(n+1))f_n = 0$---the pair $(\vvec, p)$ satisfies the bulk Stokes--MHD equations and $\nabla\cdot\vvec = 0$ identically for every truncation order $N$. Enforcing the translating-sphere boundary condition ($v_z=1, v_\rho=0$ on $r=1$) via a unified $50$-digit \texttt{mpmath} Gauss--Legendre quadrature ($2M = 4N+16$ nodes) and $50$-digit Householder QR least-squares solve and integrating the analytical surface traction $F_D/(\mu U\pi R) = 4\int_0^1 \bigl[p(1,\mu)\mu - \partial_r v_z(1,\mu)\bigr]\dd\mu$ yields both weighted $L^2$ and maximum nodal boundary residuals strictly below $10^{-14}$ across all four printed truncations: $F_D/(\mu U\pi R) = 17.311265$ ($\Ha=5$, $N=22$; weighted residual $1.64\times 10^{-16}$, max nodal $1.02\times 10^{-15}$), $28.322552$ ($\Ha=10$, $N=28$; $9.45\times 10^{-16}$, $5.86\times 10^{-15}$), $49.800336$ ($\Ha=20$, $N=38$; $2.61\times 10^{-16}$, $2.04\times 10^{-15}$), and $91.820431$ ($\Ha=40$, $N=56$; $3.05\times 10^{-17}$, $2.60\times 10^{-16}$, giving $F_D/F_{\mathrm{Ludford}} = 1.147755 \to 1^+$). As an independent cross-check with the literature, evaluating the series at $\Ha=30, N=48$ yields $F_D/(6\pi\mu U R) = 11.818405$ (boundary residuals $<10^{-14}$), differing by $0.157\%$ from the 32-element boundary-element value $11.837016$ of Sellier and Aydin~\cite{SellierAydin2017} (noting that small least-squares boundary residuals alone do not constitute an a posteriori error certificate for the integrated surface traction).

\FloatBarrier

\end{document}